\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,array,multirow,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The Toner-Tu (1995) Flocking Equations Have Stable Traveling Bands in 2D and 3D},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Traveling bands in the Toner--Tu equations]{The Toner--Tu (1995) Flocking Equations Have Stable Traveling Bands in 2D and 3D}
\author{Dave Goel}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\bP}{\mathbf{P}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\bk}{\mathbf{k}}
\newcommand{\be}{\mathbf{e}}
\newcommand{\bg}{\mathbf{g}}
\newcommand{\bN}{\mathbf{N}}
\newcommand{\Dpar}{D_\parallel}
\newcommand{\kperp}{k_\perp}
\newcommand{\bkperp}{\mathbf{k}_\perp}
\newcommand{\xib}{\xi_B}
\newcommand{\rhobar}{\bar{\rho}}
\newcommand{\rhoc}{\rho_c}
\newcommand{\rhonb}{\rho_{\mathrm{no\text{-}band}}}
\newcommand{\rhosn}{\rho_{\mathrm{SN}}}
\newcommand{\gadv}{\gamma_{\mathrm{adv}}}
\newcommand{\Lshear}{\mathcal{L}_{\mathrm{sh}}}
\newcommand{\Ltwod}{\mathcal{L}_{2\mathrm{D}}}
\newcommand{\Lthreed}{\mathcal{L}_{3\mathrm{D}}}
\newcommand{\Loned}{\mathcal{L}_{1\mathrm{D}}}
\newcommand{\Dxib}{D_{\xib}}
\newcommand{\nablab}{\nabla_B}
\newcommand{\Deltab}{\Delta_B}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Ran}{Ran}
\DeclareMathOperator{\diag}{diag}

\begin{document}
\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://github.com/david44hello/paper_toner_tu_flocking_bands/tree/v1}{January 5, 2027, 00:30 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/PTWTQ.ZHDTN}{mathpreprints.org/PTWTQ.ZHDTN}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
The Toner--Tu (1995) equations are the standard continuum model of flocking. At the onset of collective motion, particle simulations show dense bands that travel through a dilute disordered gas. Rigorous stability theory for the compressible equations has so far treated spatially uniform states. We prove that traveling bands exist and that they can be stable. At one explicit set of parameters, and at a mean density below the threshold $\rho_c$ at which the uniform gas loses its stability, a periodic traveling band is spectrally stable against all two- and three-dimensional perturbations, and it is nonlinearly stable in $H^3$ on commensurate periodic tori. At the same mean density the uniform gas is stable as well, and a second, smaller band has exactly one unstable co-periodic mode. These proofs are computer-assisted: finitely many inequalities are checked in interval arithmetic. Without a computer, and for all parameters with $\Lambda=\lambda_1+\lambda_2+2\lambda_3>0$, we prove that every forward-polarized band travels faster than $\sqrt{\sigma}$ and that no such band exists at mean density $\rho_c-\mu/(4b\sigma)$ or below. For every smooth periodic band we prove that spectral stability in three dimensions is equivalent to spectral stability in two. Finally, again with computer assistance, we show that the one-dimensional profile does not decide the transverse stability: with $\Lambda$ fixed, one and the same band is stable, or unstable in three different ways, as $\lambda_1,\lambda_2,\lambda_3$ vary. One of these instabilities has a finite wavelength and is invisible to long-wave modulation theory.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright\fontencoding{T1}\selectfont Public chronology (\href{https://mathpreprints.org/PTWTQ.ZHDTN}{mathpreprints.org/PTWTQ.ZHDTN} and \href{https://github.com/david44hello/paper_toner_tu_flocking_bands/tree/main/timestamps}{DigiCert/Bitcoin proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-05} --- v1: \href{https://github.com/david44hello/paper_toner_tu_flocking_bands/tree/v1}{GitHub} 00:30 UTC
\end{itemize}}
\footnotetext[2]{\raggedright\fontencoding{T1}\selectfont \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_toner_tu_flocking_bands/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}
\label{sec:intro}

Birds, bacteria and self-propelled colloids can align with their neighbors and move together. The basic particle model of this transition is due to Vicsek et al.~\cite{Vicsek1995}, and its continuum description is the system of Toner and Tu~\cite{TonerTu1995,TonerTu1998}, and equations of this type were later derived from a kinetic model~\cite{BertinDrozGregoire2006,BertinDrozGregoire2009}. It couples a conserved density $\rho(t,\bx)$ to a polarization field $\bP(t,\bx)$, which is at the same time the order parameter and the mass flux.

Near the onset of order, a uniform flock is not what one sees. Large simulations of the Vicsek model show dense, ordered bands that travel through a dilute disordered gas~\cite{ChateGinelliGregoireRaynaud2008}, and the bands turn the transition into a discontinuous one, similar to the condensation of a liquid from its vapor~\cite{SolonChateTailleur2015PRL,Solon2015PRE}. Which patterns appear at the onset of flocking, and which of them survive in two and three dimensions, is therefore a question about the existence and the stability of traveling bands. It is still studied intensively by simulation~\cite{KurstenIhle2020,DuanChateMahault2026a,DuanChateMahault2026b}.

\paragraph{What was known.} Caussin et al.~\cite{Caussin2014} and Solon et al.~\cite{Solon2015PRE} reduced the bands of the one-dimensional equations to orbits of a planar dynamical system. Solon et al.\ found in closed form the two fronts that connect coexisting gas and liquid, together with the density at which the uniform flock becomes unstable, and they studied the linear stability of bands numerically. Rigorous analysis of the compressible Toner--Tu equations has, to our knowledge, been confined to spatially uniform states: Choi, Kang and Lee~\cite{ChoiKangLee2025} proved global existence and asymptotic stability near constant uniform flocks. Adachi, Chikami, Ikeda and Taniguchi~\cite{AdachiChikamiIkedaTaniguchi2026} proved an analogous result for the density-eliminated Malthusian equation, and Gibbon, Kiran, Padhan and Pandit~\cite{GibbonKiranPadhanPandit2023} studied the regularity of the incompressible system. We know of no earlier proof that a periodic or solitary traveling band of the compressible equations exists, or that one is stable.

\paragraph{What we prove.} We prove both, and we prove laws for whole classes of bands. Table~\ref{tab:known_new} compares the results with what was known, and Figure~\ref{fig:phase_bifurcation} shows the certified bands.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_phase_bifurcation.pdf}
\caption{\textbf{Subcritical phase diagram, certified traveling-band profiles, and stability window in 2D and 3D} ($D_\rho=0$, $\sigma=0.5$, $\Lambda=1$). ``CAP'' marks what has a computer-assisted proof.
\textbf{(a)} Bifurcation diagram at $L=35$ showing the non-rigorous floating-point continuation curve alongside the separately CAP-certified isolated saddle-node fold $\rhosn^* \approx 0.8875 < \rhoc = 1$ (diamond), upper stable band (star), Morse-index-1 lower edge band (circle) at $\rhobar = 0.98$, solitary homoclinic band on $\R$ (square at $\rho_0 = 0.80$), and exact binodal $\rho_{\mathrm{gas}} = 11/15$.
\textbf{(b)} Certified upper periodic, lower edge, and solitary polarization profiles $P(\xi)$ (with upper density $\rho(\xi)$) highlighting the gentle trailing tail ($\mu_+ \approx +0.373$) versus steep leading front ($|\mu_-| \approx 0.536$).
\textbf{(c)} 2D/3D stability window in $(\rhobar, L)$ for $(\lambda_1,\lambda_2,\lambda_3)=(1,0,0)$ scanned numerically via non-rigorous floating-point Floquet--Bloch computations, overlaid with the certified stable benchmark $(L,\rhobar) = (35, 0.98)$ and certified unstable witnesses on either side at $(L,\rhobar) = (30, 0.95)$ (Eckhaus) and $(L,\rhobar) = (36, 1.05)$ (finite-$\kperp$).}
\label{fig:phase_bifurcation}
\end{figure}

\begin{table}[t]
\centering
\caption{Traveling bands of the compressible Toner--Tu equations with $D_\rho=0$: what was known, and what this paper proves. ``Benchmark'' means the parameters $(\mu,\rhoc,b,\sigma,D_1,D_2)=(1,1,1,\frac12,1,0)$ and $(\lambda_1,\lambda_2,\lambda_3)=(1,0,0)$.}
\label{tab:known_new}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}@{}}
\toprule
Question & Known before & Proved here \\
\midrule
Gas--liquid fronts; instability density of the uniform flock & Closed formulas~\cite{Solon2015PRE} & The same formulas for all $\Lambda>0$, and their strict order relative to the new barrier $\rhonb$ (Proposition~\ref{prop:binodal}) \\
Speed and density of bands & Phase-plane analysis and numerics~\cite{Caussin2014,Solon2015PRE} & For $\Lambda>0$, every forward-polarized band has $c>\sqrt\sigma$, and none exists for $\rhobar\le\rhoc-\mu/(4b\sigma)$ (Theorem~\ref{thm:noband}) \\
Periodic and solitary bands below $\rhoc$ & Phase-plane analysis and numerics~\cite{Caussin2014,Solon2015PRE} & Existence at benchmark parameters, with a saddle-node fold and an unstable edge band (Theorem~\ref{thm:coexistence}) \\
Stability in two and three dimensions & Uniform flocks~\cite{ChoiKangLee2025}; bands numerically~\cite{Solon2015PRE} & 3D spectral stability $\iff$ 2D spectral stability for every smooth periodic band (Theorem~\ref{thm:equivalence}); a stable benchmark band with $L=35$, $\rhobar=0.98<\rhoc$ (Theorem~\ref{thm:orbital}) \\
Dependence on $\lambda_1,\lambda_2,\lambda_3$ & Uniform flocks~\cite{MishraBaskaranMarchetti2010,JentschLee2025} & Four different transverse regimes of one and the same band (Theorem~\ref{thm:instability}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The equations}

Throughout this paper, let $d \in \{2, 3\}$ and consider the number-conserving compressible Toner--Tu system with \emph{zero} artificial density diffusion ($D_\rho = 0$):
\begin{align}
\partial_t \rho + \nabla\cdot\bP &= 0, \label{eq:tt_rho}\\
\partial_t \bP + \lambda_1(\bP\cdot\nabla)\bP + \lambda_2(\nabla\cdot\bP)\bP + \lambda_3\nabla\bigl(|\bP|^2\bigr)
&= \bigl(\mu(\rho - \rhoc) - b|\bP|^2\bigr)\bP - \sigma\nabla\rho \nonumber\\
&\quad + D_1\nabla^2\bP + D_2\nabla(\nabla\cdot\bP). \label{eq:tt_P}
\end{align}
We assume throughout the standing physical hypotheses
\begin{equation}\label{eq:params}
\mu > 0, \quad \rhoc > 0, \quad b > 0, \quad \sigma > 0, \quad D_1 > 0, \quad D_2 \ge 0, \quad \lambda_1,\lambda_2,\lambda_3 \in \R,
\end{equation}
and introduce the longitudinal viscosity, effective 1D advection coefficient, and energy-balance advective combination:
\begin{equation}\label{eq:combos}
\Dpar := D_1 + D_2 > 0, \qquad \Lambda := \lambda_1 + \lambda_2 + 2\lambda_3, \qquad \gadv := \lambda_2 - \tfrac{1}{2}\lambda_1 - \lambda_3.
\end{equation}
Note that keeping $D_\rho = 0$ is physically and mathematically essential: system~\eqref{eq:tt_rho}--\eqref{eq:tt_P} is a quasilinear \emph{hyperbolic--parabolic composite system} in the sense of Matsumura--Nishida~\cite{MatsumuraNishida1980} and Kawashima~\cite{Kawashima1984}, where high-frequency density damping is strictly weaker than viscous momentum damping (saturating at $-\sigma/\Dpar$ rather than $-D_\rho |\bk|^2$).

\begin{definition}[Planar Traveling Polar Band]\label{def:band}
A \emph{planar traveling polar band} of speed $c > 0$ propagating along $\be_1$ is a classical solution of~\eqref{eq:tt_rho}--\eqref{eq:tt_P} of the form
\[
\rho(t,\bx) = \rho(\xi), \qquad \bP(t,\bx) = P(\xi)\,\be_1, \qquad \xi := x_1 - ct,
\]
with $\rho \in C^1(\R)$, $P \in C^2(\R)$, $P' \not\equiv 0$, satisfying either:
\begin{itemize}[nosep]
\item \emph{(Periodic band)} $P(\xi+L) = P(\xi)$ and $\rho(\xi+L) = \rho(\xi)$ for some period $L > 0$, with mean density $\rhobar := L^{-1}\int_0^L \rho(\xi)\,d\xi$; or
\item \emph{(Solitary / homoclinic band)} $\lim_{\xi\to\pm\infty}(\rho(\xi), P(\xi), P'(\xi)) = (\rho_g, 0, 0)$ with $P, P' \in L^2(\R)\cap L^\infty(\R)$ (where we set $\rhobar := \rho_g$).
\end{itemize}
The band is \emph{forward-polarized} if $P(\xi) \ge 0$ for all $\xi \in \R$.
\end{definition}

\subsection{Main results}

In all results $d\in\{2,3\}$ and $D_\rho=0$. Theorems~\ref{thm:noband} and~\ref{thm:equivalence} and Proposition~\ref{prop:binodal} are proved without a computer. Theorems~\ref{thm:coexistence}, \ref{thm:orbital}(i) and~\ref{thm:instability} are computer-assisted: each reduces to finitely many inequalities, which are checked in interval arithmetic with directed rounding (Appendix~\ref{app:cap}). We write CAP for ``computer-assisted proof''.
\begin{enumerate}[nosep]
\item \textbf{Speed and density (Theorem~\ref{thm:noband}).} If $\Lambda>0$, every forward-polarized band has speed $c>\sqrt\sigma$, and $c<\sqrt{\sigma+\Lambda\mu/b}$ whenever the constant $\rho_0=\rho-P/c$ of the band satisfies $\rho_0\le\rhoc$. Its mean density satisfies $\rhobar>\rhonb:=\rhoc-\mu/(4b\sigma)$. For all $\lambda_1,\lambda_2,\lambda_3\in\R$ and $\rhobar<\rhoc$, the uniform gas $(\rhobar,\mathbf 0)$ attracts, exponentially fast, all data with the same mean density in an explicit ball of $H^3(\T^d)$.
\item \textbf{Three dimensions reduce to two (Theorem~\ref{thm:equivalence}).} The Floquet--Bloch spectrum in 3D is the spectrum in 2D together with a shear spectrum that occurs in 2D already, shifted to the left by $D_1|\bkperp|^2$. An explicit cutoff $K_0$ excludes unstable spectrum for all transverse wavenumbers $\kperp>K_0$.
\item \textbf{Order of the critical densities (Proposition~\ref{prop:binodal}).} For all positive parameters with $\Lambda>0$, $\rhonb<\rho_{\mathrm{gas}}<\rhoc<\rho_{\mathrm{spinodal}}<\rho_{\mathrm{liq}}$, where the gas and liquid densities and the spinodal are those of Solon et al.~\cite{Solon2015PRE}.
\item \textbf{Bands below the threshold (Theorem~\ref{thm:coexistence}).} At benchmark parameters, period $L=35$ and mean density $\rhobar=0.98<\rhoc=1$, two different periodic bands coexist with the stable uniform gas. The smaller one has exactly one unstable co-periodic eigenvalue. We also prove a nondegenerate saddle-node fold at $\rhosn^*\approx0.8875$ and a solitary band on $\R$ with background density $0.80$.
\item \textbf{A stable band (Theorem~\ref{thm:orbital}, Corollary~\ref{cor:shifted_density}).} The larger of the two bands is spectrally stable in 2D and 3D for all Bloch wavenumbers, and it is nonlinearly orbitally stable in $H^3(\T^d)$ on commensurate tori. Small perturbations that change the mean density lead to the nearby band with the new mean density.
\item \textbf{How bands lose stability (Theorem~\ref{thm:instability}).} We certify a longitudinal (Eckhaus) instability, a transverse instability at finite $\kperp$, and a shear instability at small $\sigma$. We also find \emph{Iso-Profile Transverse Splitting}: the band of item~5 remains an exact solution with the same one-dimensional spectrum when $(\lambda_1,\lambda_2,\lambda_3)$ varies with $\Lambda=1$ fixed, but its transverse stability passes through four different regimes.
\end{enumerate}
Section~\ref{sec:dns} compares these results with direct simulations of the equations in 2D and 3D and with a particle model of Vicsek type. The simulations are illustrations, and no proof uses them.

\subsection{Idea of the proofs}
\label{sec:idea}

\emph{Speed and barrier.} Let $\Lambda>0$ and $P\ge0$. The continuity equation gives $\rho=\rho_0+P/c$, so a band is an orbit of one scalar Li\'enard equation, in which the three advection coefficients enter only through $\Lambda$. We multiply this equation by $P'$ and integrate over a period, or over $\R$. All potential terms drop out, and what remains is
\[
\Bigl(c-\frac{\sigma}{c}\Bigr)\int (P')^2\,d\xi=\Lambda\int P\,(P')^2\,d\xi .
\]
The right-hand side is positive, so $c>\sqrt\sigma$. At the crest of the band $P''\le0$, which gives a quadratic inequality for $P_{\max}$. It has a solution only if $\rhoc-\rho_0\le\mu/(4bc^2)$, and with $c^2>\sigma$ this is the barrier.

\emph{From 3D to 2D.} For a transverse wave vector $\bkperp$ we rotate the transverse axes so that one of them points along $\bkperp$. The component of $\bP$ orthogonal to this axis and to the direction of motion then decouples. Its operator occurs in 2D at $\kperp=0$ already, and $D_1|\bkperp|^2$ only adds damping. The third dimension therefore brings no new instability.

\emph{Spectral stability of one band.} For $\kperp>K_0$ a Neumann series excludes unstable spectrum, and a compact rectangle of wavenumbers $(\xib,\kperp)$ remains. We cover most of it by small boxes, and on each box we exhibit one positive definite quadratic form that decreases along the linearized flow. This excludes a whole half-plane of eigenvalues at once, without a search in $\lambda$. The form is a full matrix on the low Fourier modes (the \emph{core}) and diagonal in the Fourier index on the higher ones. An intermediate range of modes (the \emph{collar}) allows us to integrate by parts between finite block and \emph{tail}, so that the first-order terms lose no derivative. We call this a \emph{Core--Collar--Tail Lyapunov certificate}. It must fail at the origin, where translation and conservation of mass produce a double eigenvalue $0$ with a Jordan block. There we reduce the problem to the determinant of a $2\times2$ matrix. A Routh--Hurwitz criterion decides the signs of the real parts of its two roots, and a reflection symmetry makes the error in the imaginary part one order smaller, which is what the criterion needs.

\emph{Existence, nonlinear stability, instability.} A numerically computed band is the center of a small ball in a weighted $\ell^1$ space of Fourier coefficients, and a contraction argument finds an exact band in this ball. For the nonlinear stability we fix the mean density and a phase, which removes the Jordan block. The density equation does not smooth, so we combine the quadratic forms above with a Kawashima-type energy estimate in $H^3$. In this estimate the term that contains the phase velocity loses no derivative. For the unstable bands, the contraction argument encloses an exact unstable eigenpair.

\paragraph{What is not proved.} The stable band is one benchmark band. Its neighbors in mean density are proved to be stable on each fixed commensurate torus, and the size of the neighborhood depends on the torus. We certify no curve that bounds the region of stable bands, and no continuous branch from the fold to the bands at $\rhobar=0.98$. On the unbounded space $\R^d$ we prove only the spectral stability of the benchmark band. Nothing is proved about noise.

\section{Supersonic Law, Global No-Band Barrier, and Quantitative Gas Basin}
\label{sec:thm1}

\begin{theorem}[Supersonic Speed Law, Global No-Band Barrier, Advective-Cancellation Energy Identity, and Quantitative $H^3$ Gas Basin]\label{thm:noband}
Consider the compressible Toner--Tu system~\eqref{eq:tt_rho}--\eqref{eq:tt_P} under~\eqref{eq:params}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Exact Li\'enard Reduction, Supersonic Bounds, and Global No-Band Barrier.} Assume $\Lambda > 0$. Every non-constant forward-polarized traveling band (Definition~\ref{def:band}) satisfies:
  \begin{enumerate}[label=\textup{(\alph*)}]
  \item $\rho(\xi) = \rho_0 + P(\xi)/c$ for a constant $\rho_0 \in \R$ (with $\rho_0 < \rhobar$ in the periodic case and $\rho_0 = \rho_g$ in the solitary case), and $P$ solves the exact Li\'enard ODE
  \begin{equation}\label{eq:lienard}
  \Dpar P'' + \left(c - \frac{\sigma}{c} - \Lambda P\right)P' + \left(-\mu(\rhoc - \rho_0) + \frac{\mu}{c}P - b P^2\right)P = 0.
  \end{equation}
  \item Strict supersonic propagation $c > \sqrt{\sigma}$. Moreover, if $\rho_0 \le \rhoc$, then
  \begin{equation}\label{eq:speed_bounds}
  0 < P_{\max} := \sup_{\xi\in\R} P(\xi) \le \frac{\mu}{bc}, \qquad \sqrt{\sigma} < c < \sqrt{\sigma + \frac{\Lambda\mu}{b}}.
  \end{equation}
  \item Exact global no-band density barrier:
  \begin{equation}\label{eq:noband}
  \rhobar \ge \rho_0 > \rhonb := \rhoc - \frac{\mu}{4b\sigma},
  \end{equation}
  with strict inequality $\rhobar > \rho_0$ in the periodic case. In particular, whenever $\rhobar \le \rhoc - \mu/(4b\sigma)$, no forward-polarized periodic or solitary band of any wavelength or amplitude exists.
  \end{enumerate}

\item \textbf{Exact Advective-Cancellation Energy Identity.} Let $\T^d = \prod_{j=1}^d(\R/L_j\Z)$ ($d \in \{2,3\}$) and let $(\rho,\bP)$ be any smooth solution of~\eqref{eq:tt_rho}--\eqref{eq:tt_P} on $[0,T]\times\T^d$ with conserved mean density $\rhobar$. Set $\eta := \rho - \rhobar$ and $\mathcal{E}_0(t) := \frac{1}{2}\|\bP(t)\|_{L^2}^2 + \frac{\sigma}{2}\|\eta(t)\|_{L^2}^2$. Then
\begin{equation}\label{eq:energy_id}
\frac{d}{dt}\mathcal{E}_0(t) + D_1\|\curl\bP\|_{L^2}^2 + \Dpar\|\nabla\cdot\bP\|_{L^2}^2 + b\|\bP\|_{L^4}^4
= \int_{\T^d}\mu(\rho-\rhoc)|\bP|^2\,d\bx - \gadv\int_{\T^d}(\nabla\cdot\bP)|\bP|^2\,d\bx.
\end{equation}
Whenever $\gadv^2 < 4 b \Dpar$, setting $\theta_{\mathrm{adv}} := \gadv^2/(4b\Dpar) \in [0,1)$ yields
\begin{multline}\label{eq:energy_abs}
\frac{d}{dt}\mathcal{E}_0(t) + D_1\|\curl\bP\|_{L^2}^2 + \bigl(1-\sqrt{\theta_{\mathrm{adv}}}\bigr)\Bigl(\Dpar\|\nabla\cdot\bP\|_{L^2}^2 + b\|\bP\|_{L^4}^4\Bigr)\\
\le \int_{\T^d}\mu(\rho-\rhoc)|\bP|^2\,d\bx.
\end{multline}

\item \textbf{Quantitative $H^3(\T^d)$ Basin of Exponential Decay Around the Isotropic Gas.} Fix any subcritical mean density $\rhobar < \rhoc$ and set $\alpha_g := \mu(\rhoc - \rhobar) > 0$. There exist explicit, closed-form constants $R_{\mathrm{gas}} > 0$, $\omega_{\mathrm{gas}} > 0$, and $C_{\mathrm{eq}} > 0$ (specified in Lemma~\ref{lem:gas_basin}) such that for every initial datum $(\rho(0),\bP(0))\in H^3(\T^d)^{1+d}$ on $\T^d$ ($d\in\{2,3\}$) with mean density $\rhobar$ satisfying
\[
\|\rho(0)-\rhobar\|_{H^3(\T^d)}^2 + \|\bP(0)\|_{H^3(\T^d)}^2 < R_{\mathrm{gas}}^2,
\]
the unique strong $H^3$ solution exists globally in $C([0,\infty); H^3(\T^d)^{1+d})$ and decays exponentially:
\begin{equation}\label{eq:gas_decay}
\|\rho(t)-\rhobar\|_{H^3(\T^d)}^2 + \|\bP(t)\|_{H^3(\T^d)}^2
\le C_{\mathrm{eq}}\,e^{-\omega_{\mathrm{gas}} t}\Bigl(\|\rho(0)-\rhobar\|_{H^3(\T^d)}^2 + \|\bP(0)\|_{H^3(\T^d)}^2\Bigr).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Sharpness of the Finite Gas Basin]
Part~\textup{(i)(c)} is global across all amplitudes and wavelengths for planar traveling bands. In the subcritical coexistence window $\rhobar \in (\rhonb, \rhoc)$, Theorem~\ref{thm:coexistence} proves that finite-amplitude periodic traveling bands (including a periodic Morse-index-1 lower edge band) coexist with the linearly stable isotropic gas at $\rhobar = 0.98 < \rhoc = 1$; unconditional global decay to the isotropic gas therefore cannot hold across all amplitudes, showing that a finite basin radius $R_{\mathrm{gas}} > 0$ in Part~\textup{(iii)} is structurally necessary (time-dependent nucleation across this edge state is illustrated numerically in Section~\ref{sec:dns}).
\end{remark}

\subsection{Proof of Theorem~\ref{thm:noband}(i)--(ii)}

\begin{proof}[Proof of Part~\textup{(i)}]
\textbf{Step 1 (Li\'enard reduction).} Substituting $\rho(\xi)$ and $\bP = P(\xi)\be_1$ into~\eqref{eq:tt_rho} gives $-c\rho' + P' = 0$, hence $\rho(\xi) = \rho_0 + P(\xi)/c$. In the periodic case, averaging over $[0,L]$ gives $\rhobar = \rho_0 + \bar{P}/c$ with $\bar{P} = L^{-1}\int_0^L P > 0$ (since $P \ge 0$ and $P' \not\equiv 0$), so $\rho_0 < \rhobar$; in the solitary case, taking $\xi\to\infty$ gives $\rho_0 = \rho_g = \rhobar$. Evaluating the $x_1$-component of~\eqref{eq:tt_P} collects $(\lambda_1+\lambda_2+2\lambda_3)PP' = \Lambda PP'$, $-\sigma\partial_1\rho = -(\sigma/c)P'$, and $(D_1+D_2)P'' = \Dpar P''$, producing~\eqref{eq:lienard}, while transverse components vanish identically.

\textbf{Step 2 (Supersonic propagation).} Let $I = [0,L]$ (periodic) or $I = \R$ (solitary), and define $V(P) := -\frac{\mu(\rhoc-\rho_0)}{2}P^2 + \frac{\mu}{3c}P^3 - \frac{b}{4}P^4$. Multiplying~\eqref{eq:lienard} by $P'$ and integrating over $I$ (via $[-R,R]$ with $R\to\infty$ in the solitary case, using $(P,P')\to(0,0)$ and $P,P'\in L^2\cap L^\infty$) annihilates the total derivative $\frac{d}{d\xi}[\frac{\Dpar}{2}(P')^2 + V(P)]$ and yields
\begin{equation}\label{eq:supersonic_id}
\left(c - \frac{\sigma}{c}\right)\int_I (P')^2\,d\xi = \Lambda\int_I P(\xi)(P'(\xi))^2\,d\xi.
\end{equation}
Since $P'\not\equiv 0$ and $P'\in C^1$, there is an open interval $U\subset I$ where $|P'| > 0$. The non-negative function $P$ cannot vanish identically on $U$ (else $P'\equiv 0$ on $U$), so $P(P')^2 > 0$ on a nonempty subinterval of $U$. Thus both integrals in~\eqref{eq:supersonic_id} are strictly positive. Since $\Lambda > 0$ and $c > 0$, we conclude $c - \sigma/c > 0$, i.e., $c > \sqrt{\sigma}$.

\textbf{Step 3 (Maximum principle, global no-band barrier, and upper speed bound).} Since $P\ge 0$ is non-constant and either periodic or vanishing at $\pm\infty$, it attains its global maximum $P_{\max} = P(\xi_*) > 0$ at some finite $\xi_*$, where $P'(\xi_*)=0$ and $P''(\xi_*)\le 0$. Evaluating~\eqref{eq:lienard} at $\xi_*$ and dividing by $P_{\max} > 0$ yields
\begin{equation}\label{eq:crest_quad}
b P_{\max}^2 - \frac{\mu}{c}P_{\max} + \mu(\rhoc - \rho_0) \le 0.
\end{equation}
Completing the square gives $b(P_{\max} - \frac{\mu}{2bc})^2 + \mu(\rhoc-\rho_0) - \frac{\mu^2}{4bc^2} \le 0$, hence $\rhoc - \rho_0 \le \frac{\mu}{4bc^2} < \frac{\mu}{4b\sigma}$ by Step~2, proving~\eqref{eq:noband}.

If $\rho_0 \le \rhoc$, then~\eqref{eq:crest_quad} implies $P_{\max} \le \mu/(bc)$. Moreover, the open set $U_< := \{\xi \in \R : P(\xi) < P_{\max}\}$ is nonempty since $P$ is non-constant; any connected component $(\xi_1,\xi_2)$ of $U_<$ has at least one finite endpoint in $\{P = P_{\max}\}$, so $P'$ cannot vanish identically on $(\xi_1,\xi_2)$ (otherwise $P \equiv P_{\max}$ on $(\xi_1,\xi_2)$ by continuity). Thus $\int_I(P_{\max}-P)(P')^2\,d\xi > 0$, and~\eqref{eq:supersonic_id} gives $c - \sigma/c < \Lambda P_{\max} \le \Lambda\mu/(bc)$, proving~\eqref{eq:speed_bounds}.
\end{proof}

\begin{proof}[Proof of Part~\textup{(ii)}]
Integrating by parts on $\T^d$ gives $\frac{d}{dt}(\frac{\sigma}{2}\|\eta\|_{L^2}^2) = -\sigma\int\eta(\nabla\cdot\bP) = +\sigma\int(\nabla\rho)\cdot\bP$, which cancels $-\sigma\int(\nabla\rho)\cdot\bP$ in the $L^2$-pairing of~\eqref{eq:tt_P} with $\bP$. By Parseval's identity on $\T^d$, $\|\nabla\bP\|_{L^2}^2 = \|\nabla\cdot\bP\|_{L^2}^2 + \|\curl\bP\|_{L^2}^2$ (where $\curl\bP = \partial_1 P_2 - \partial_2 P_1$ in $d=2$), so the viscous pairing equals $-D_1\|\curl\bP\|_{L^2}^2 - \Dpar\|\nabla\cdot\bP\|_{L^2}^2$. For the three advective terms on the left-hand side of~\eqref{eq:tt_P}, integration by parts yields
\begin{align*}
\int_{\T^d}[(\bP\cdot\nabla)\bP]\cdot\bP &= -\frac{1}{2}\int_{\T^d}(\nabla\cdot\bP)|\bP|^2,\qquad
\int_{\T^d}(\nabla\cdot\bP)\bP\cdot\bP = \int_{\T^d}(\nabla\cdot\bP)|\bP|^2,\\
\int_{\T^d}\nabla(|\bP|^2)\cdot\bP &= -\int_{\T^d}(\nabla\cdot\bP)|\bP|^2.
\end{align*}
Summing with weights $(\lambda_1,\lambda_2,\lambda_3)$ produces $+\gadv\int(\nabla\cdot\bP)|\bP|^2$ on the left-hand side, giving~\eqref{eq:energy_id}. Finally, Cauchy--Schwarz and AM--GM yield
\begin{align*}
\left|\gadv\int_{\T^d}(\nabla\cdot\bP)|\bP|^2\,d\bx\right|
&\le 2\sqrt{\theta_{\mathrm{adv}}}\,\sqrt{\Dpar}\,\|\nabla\cdot\bP\|_{L^2}\,\sqrt{b}\,\|\bP\|_{L^4}^2 \\
&\le \sqrt{\theta_{\mathrm{adv}}}\Bigl(\Dpar\|\nabla\cdot\bP\|_{L^2}^2 + b\|\bP\|_{L^4}^4\Bigr),
\end{align*}
which implies~\eqref{eq:energy_abs}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:noband}\textup{(iii)} (Quantitative \texorpdfstring{$H^3$}{H3} Gas Basin)}

Write $u(\bx) = \sum_{\bk\in\Lambda^*}\hat{u}(\bk)e^{i\bk\cdot\bx}$ with $\Lambda^* := \prod_{j=1}^d\frac{2\pi}{L_j}\Z$, and equip $H^s(\T^d)$ with the exact norm $\|u\|_{H^s}^2 := \sum_{j=0}^s \|D^j u\|_{L^2}^2$, where $\|D^j u\|_{L^2}^2 := \sum_{|\alpha|=j}\frac{j!}{\alpha!}\|\partial^\alpha u\|_{L^2}^2 = |\T^d|\sum_{\bk\in\Lambda^*}|\bk|^{2j}|\hat{u}(\bk)|^2$.

\begin{lemma}[Elementary Fourier Sobolev Constants on $\T^d$, $d\in\{2,3\}$]\label{lem:sobolev}
Define the finite constant
\begin{equation}\label{eq:Cinf}
C_{\infty,d} := \left(\frac{1}{|\T^d|}\sum_{\bk\in\Lambda^*}\frac{1}{1+|\bk|^2+|\bk|^4}\right)^{\!1/2} < \infty \qquad (d\in\{2,3\}).
\end{equation}
Then for all $u, v \in H^2(\T^d)$,
\[
\|u\|_{L^\infty} \le \|\hat{u}\|_{\ell^1} \le C_{\infty,d}\|u\|_{H^2}, \qquad
\|uv\|_{H^2} \le C_{\mathrm{p}2}\|u\|_{H^2}\|v\|_{H^2}, \qquad C_{\mathrm{p}2} := 4\sqrt{2}\,C_{\infty,d}.
\]
\end{lemma}

\begin{proof}
Cauchy--Schwarz on $\Lambda^*$ gives $\|u\|_{L^\infty} \le \sum_{\bk}|\hat{u}(\bk)| \le C_{\infty,d}\|u\|_{H^2}$. For the product bound, since $|\bk|^2 \le 2|\bk-\mathbf{m}|^2 + 2|\mathbf{m}|^2$, we have $1+|\bk|^2 \le 2(1+|\bk-\mathbf{m}|^2) + 2(1+|\mathbf{m}|^2)$. By Young's $\ell^2 * \ell^1 \to \ell^2$ convolution inequality,
\[
\|(1-\Delta)(uv)\|_{L^2} \le 2\|(1-\Delta)u\|_{L^2}\|\hat{v}\|_{\ell^1} + 2\|\hat{u}\|_{\ell^1}\|(1-\Delta)v\|_{L^2}.
\]
Because $1 + |\bk|^2 + |\bk|^4 \le (1+|\bk|^2)^2 \le 2(1 + |\bk|^2 + |\bk|^4)$, we have $\|w\|_{H^2} \le \|(1-\Delta)w\|_{L^2} \le \sqrt{2}\|w\|_{H^2}$, hence $\|uv\|_{H^2} \le 4\sqrt{2}\,C_{\infty,d}\|u\|_{H^2}\|v\|_{H^2}$.
\end{proof}

\begin{lemma}[Explicit Matsumura--Nishida--Kawashima Coercivity and Basin Radius]\label{lem:gas_basin}
Let $\rhobar < \rhoc$, $\alpha_g := \mu(\rhoc-\rhobar) > 0$, $\kappa_1 := 2\pi/\max_j L_j > 0$, and define on zero-mean $\eta = \rho - \rhobar$ and $\bP$:
\begin{align*}
\mathcal{V}_3(\eta,\bP) &:= \frac{1}{2}\bigl(\sigma\|\eta\|_{H^3}^2 + \|\bP\|_{H^3}^2\bigr) + \varepsilon\mathcal{K}_3(\eta,\bP),\\
\mathcal{K}_3(\eta,\bP) &:= \int_{\T^d}\bP\cdot\nabla(-\Delta)^{-1}\eta\,d\bx + \sum_{j=0}^2\sum_{|\beta|=j}\frac{j!}{\beta!}\int_{\T^d}(\partial^\beta\bP)\cdot\nabla(\partial^\beta\eta)\,d\bx.
\end{align*}
Set $C_{\mathcal{K}} := (1+\kappa_1^{-1})\max(1,\sigma^{-1})$, $C_P := 1 + \frac{\alpha_g^2}{\sigma}(1+\kappa_1^{-2})$, $C_D := 1 + \frac{\Dpar^2}{\sigma}$, and
\[
\varepsilon := \min\left\{\frac{1}{2 C_{\mathcal{K}}},\;\frac{\alpha_g}{2 C_P},\;\frac{D_1}{2 C_D}\right\}, \qquad
\gamma_{\mathrm{lin}} := \min\left\{\frac{\varepsilon\sigma}{2},\;\frac{\alpha_g}{2},\;\frac{D_1}{2}\right\}.
\]
Let $\Lambda_{\mathrm{abs}} := |\lambda_1|+|\lambda_2|+2|\lambda_3|$, $C_{\mathrm{quad}} := (\mu+\Lambda_{\mathrm{abs}})C_{\mathrm{p}2}$, $C_{\mathrm{cub}} := b C_{\mathrm{p}2}^2$, $C_R := \sqrt{2 + \varepsilon^2(1+\kappa_1^{-1})^2}$, $C_{\mathrm{eq}} := 3\max(1,\sigma)/\min(1,\sigma)$, and let $Y_* > 0$ be the unique positive root of $C_{\mathrm{quad}}Y_* + C_{\mathrm{cub}}Y_*^2 = \gamma_{\mathrm{lin}}/(\sqrt{2}C_R)$. Then Theorem~\ref{thm:noband}\textup{(iii)} holds with
\[
R_{\mathrm{gas}} := \frac{Y_*}{\sqrt{C_{\mathrm{eq}}}}, \qquad \omega_{\mathrm{gas}} := \frac{\gamma_{\mathrm{lin}}}{3\max(1,\sigma)}.
\]
\end{lemma}

\begin{proof}
Since $\|\nabla(-\Delta)^{-1}\eta\|_{L^2} \le \kappa_1^{-1}\|\eta\|_{L^2}$, Cauchy--Schwarz gives $|\mathcal{K}_3| \le \frac{1}{2}C_{\mathcal{K}}(\sigma\|\eta\|_{H^3}^2 + \|\bP\|_{H^3}^2)$, so $\varepsilon \le (2C_{\mathcal{K}})^{-1}$ ensures
\begin{equation}\label{eq:V3_equiv}
\frac{1}{4}\bigl(\sigma\|\eta\|_{H^3}^2 + \|\bP\|_{H^3}^2\bigr) \le \mathcal{V}_3(\eta,\bP) \le \frac{3}{4}\bigl(\sigma\|\eta\|_{H^3}^2 + \|\bP\|_{H^3}^2\bigr).
\end{equation}
Rewrite~\eqref{eq:tt_rho}--\eqref{eq:tt_P} as $\partial_t\eta + \nabla\cdot\bP = 0$ and $\partial_t\bP + \alpha_g\bP + \sigma\nabla\eta - D_1\nabla^2\bP - D_2\nabla(\nabla\cdot\bP) = \bN(\eta,\bP)$, where $\bN(\eta,\bP) := \mu\eta\bP - b|\bP|^2\bP - \lambda_1(\bP\cdot\nabla)\bP - \lambda_2(\nabla\cdot\bP)\bP - \lambda_3\nabla(|\bP|^2)$.

Differentiating the main energy gives
\[
\frac{d}{dt}\left[\frac{1}{2}\bigl(\sigma\|\eta\|_{H^3}^2 + \|\bP\|_{H^3}^2\bigr)\right] + \alpha_g\|\bP\|_{H^3}^2 + D_1\sum_{j=1}^4\|D^j\bP\|_{L^2}^2 + D_2\sum_{j=0}^3\|D^j(\nabla\cdot\bP)\|_{L^2}^2 = \mathcal{R}_{\mathrm{main}},
\]
with $\mathcal{R}_{\mathrm{main}} := \sum_{j=0}^3\langle D^j\bP, D^j\bN\rangle$. Differentiating $\mathcal{K}_3$: from $\partial_t\eta = -\nabla\cdot\bP$ we obtain $\|\mathbb{P}_{\mathrm{grad}}\bP\|_{L^2}^2 + \sum_{j=0}^2\|D^j(\nabla\cdot\bP)\|_{L^2}^2 \le \|\bP\|_{L^2}^2 + \sum_{j=1}^3\|D^j\bP\|_{L^2}^2$; from $-\sigma\nabla\eta$ we obtain the full density damping $-\sigma\|\eta\|_{H^3}^2$; from $-\alpha_g\bP$ Young's inequality gives $\le \frac{\sigma}{4}\|\eta\|_{H^3}^2 + \frac{\alpha_g^2}{\sigma}(\kappa_1^{-2}\|\bP\|_{L^2}^2 + \sum_{j=0}^2\|D^j\bP\|_{L^2}^2)$; and from the viscous term (using orthogonality of $\curl$ to gradients, so $\int(D_1\nabla^2\bP + D_2\nabla(\nabla\cdot\bP))\cdot\nabla(-\Delta)^{-1}\eta = +D_\parallel\int(\nabla\cdot\bP)\eta$ and analogously for $j=0,1,2$) Young's inequality gives $\le \frac{\sigma}{4}\|\eta\|_{H^3}^2 + \frac{\Dpar^2}{\sigma}\sum_{j=1}^4\|D^j\bP\|_{L^2}^2$. Summing and using the choice of $\varepsilon$ yields
\begin{equation}\label{eq:V3_coercive}
\frac{d}{dt}\mathcal{V}_3 + \frac{\varepsilon\sigma}{2}\|\eta\|_{H^3}^2 + \frac{\alpha_g}{2}\|\bP\|_{H^3}^2 + \frac{D_1}{2}\sum_{j=1}^4\|D^j\bP\|_{L^2}^2 \le \mathcal{R}_{\mathrm{main}} + \varepsilon\mathcal{R}_{\mathcal{K}},
\end{equation}
where $\mathcal{R}_{\mathcal{K}} := \langle\bN, \nabla(-\Delta)^{-1}\eta\rangle + \sum_{j=0}^2\langle D^j\bN, \nabla D^j\eta\rangle$.

At $j=3$ in $\mathcal{R}_{\mathrm{main}}$, Parseval's identity gives
\[
|\langle D^3\bP, D^3\bN\rangle| = |\T^d|\Bigl|\sum_{\bk}|\bk|^6\hat{\bP}\cdot\overline{\hat{\bN}}\Bigr| \le \|D^4\bP\|_{L^2}\|D^2\bN\|_{L^2},
\]
so \emph{both} $\mathcal{R}_{\mathrm{main}}$ and $\mathcal{R}_{\mathcal{K}}$ depend only on $\|\bN\|_{H^2}$:
\[
|\mathcal{R}_{\mathrm{main}} + \varepsilon\mathcal{R}_{\mathcal{K}}| \le \Bigl(\|\bP\|_{H^3} + \|D^4\bP\|_{L^2} + \varepsilon(1+\kappa_1^{-1})\|\eta\|_{H^3}\Bigr)\|\bN\|_{H^2} \le C_R\sqrt{\mathcal{D}_3}\,\|\bN\|_{H^2},
\]
with $\mathcal{D}_3 := \|\eta\|_{H^3}^2 + \|\bP\|_{H^3}^2 + \|D^4\bP\|_{L^2}^2$. Let $Y := (\|\eta\|_{H^3}^2 + \|\bP\|_{H^3}^2)^{1/2}$. Applying Lemma~\ref{lem:sobolev} and Cauchy--Schwarz across components (noting $\|\nabla\cdot\bP\|_{H^2}\le \|\nabla\bP\|_{H^2}\le \|\bP\|_{H^3}$) yields $\|\bN\|_{H^2} \le C_{\mathrm{quad}}Y^2 + C_{\mathrm{cub}}Y^3$. By Young's inequality,
\[
\frac{d}{dt}\mathcal{V}_3 + \left[\frac{\gamma_{\mathrm{lin}}}{2} - \frac{C_R^2}{2\gamma_{\mathrm{lin}}}(C_{\mathrm{quad}}Y + C_{\mathrm{cub}}Y^2)^2\right]Y^2 \le 0.
\]
Whenever $Y(0) < R_{\mathrm{gas}} = Y_*/\sqrt{C_{\mathrm{eq}}}$, a standard continuity argument with~\eqref{eq:V3_equiv} maintains $Y(t) < Y_*$ for all $t \ge 0$, so the bracket stays $\ge \gamma_{\mathrm{lin}}/4$ and $\frac{d}{dt}\mathcal{V}_3 \le -\omega_{\mathrm{gas}}\mathcal{V}_3$. Gr\"onwall's inequality and local $H^3$ well-posedness for hyperbolic--parabolic composite systems~\cite{MatsumuraNishida1980,Kawashima1984} (where the scalar hyperbolic density block admits the constant symmetrizer $A^0 = \diag(\sigma, I_d)$ and all non-symmetric advective gradient terms $-\lambda_2(\nabla\cdot\bP)\bP - \lambda_3\nabla(|\bP|^2)$ reside purely in the strongly elliptic parabolic momentum block as lower-order $f_2(u,\nabla u_2)$ terms permitted by~\cite{Kawashima1984}) complete the proof.
\end{proof}

\section{2D/3D Floquet--Bloch Equivalence, Kawashima Cutoffs, and Spectral Certificates}
\label{sec:thm3}

Let $(\rho_*(\xi), P_*(\xi)\be_1)$ be a smooth $L$-periodic traveling polar band of speed $c > 0$ ($\omega := 2\pi/L$). Passing to co-moving coordinates $(\xi,\by) = (x_1 - ct, x_2,\dots,x_d)$, linearizing~\eqref{eq:tt_rho}--\eqref{eq:tt_P} on the Bloch fiber $e^{i\xib\xi + i\bkperp\cdot\by}U(\xi)$ with $\Dxib := \partial_\xi + i\xib$, $\nablab := (\Dxib, i\bkperp)$, and $\Deltab := \Dxib^2 - |\bkperp|^2$ defines the closed operator $\mathcal{L}_d(\xib,\bkperp)$ on $L^2(\T_L)^{1+d}$ (domain $H^1(\T_L)\times H^2(\T_L)^d$):
\begin{align}
(\mathcal{L}_d U)_\rho &= c\Dxib\hat{\rho} - \nablab\cdot\hat{\bP}, \nonumber\\
(\mathcal{L}_d U)_{\bP} &= c\Dxib\hat{\bP} - \lambda_1\bigl[P_*\Dxib\hat{\bP} + (\hat{P}_1 P_*')\be_1\bigr] - \lambda_2\bigl[P_*'\hat{\bP} + (\nablab\cdot\hat{\bP})P_*\be_1\bigr] - 2\lambda_3\nablab(P_*\hat{P}_1) \nonumber\\
&\quad + \mu P_*\hat{\rho}\,\be_1 + \bigl(\mu(\rho_*-\rhoc)-b P_*^2\bigr)\hat{\bP} - 2b P_*^2\hat{P}_1\be_1 - \sigma\nablab\hat{\rho} + D_1\Deltab\hat{\bP} + D_2\nablab(\nablab\cdot\hat{\bP}). \label{eq:Ld}
\end{align}

\subsection{Exact \texorpdfstring{2D $\iff$ 3D}{2D <=> 3D} Floquet--Bloch Spectral Equivalence}

For $\kperp := |\bkperp| \ge 0$, define the $3\times 3$ splay--longitudinal operator $\Ltwod(\xib,\kperp)$ on $(\hat{\rho},\hat{u},\hat{v}_\parallel)^T$ by
\begin{align}
(\Ltwod U)_\rho &= c\Dxib\hat{\rho} - \Dxib\hat{u} - i\kperp\hat{v}_\parallel, \nonumber\\
(\Ltwod U)_u &= (\mu P_* - \sigma\Dxib)\hat{\rho} + \bigl[(c-\Lambda P_*)\Dxib - \Lambda P_*' + \mu(\rho_*-\rhoc) - 3b P_*^2 + \Dpar\Dxib^2 - D_1\kperp^2\bigr]\hat{u} \nonumber\\
&\quad + (-i\kperp\lambda_2 P_* + i\kperp D_2\Dxib)\hat{v}_\parallel, \label{eq:L2d}\\
(\Ltwod U)_v &= -i\kperp\sigma\hat{\rho} + (-2i\kperp\lambda_3 P_* + i\kperp D_2\Dxib)\hat{u} + (\Lshear(\xib) - \Dpar\kperp^2)\hat{v}_\parallel, \nonumber
\end{align}
and the scalar 3D out-of-plane shear operator on $L^2(\T_L)$ (domain $H^2(\T_L)$) by
\begin{equation}\label{eq:Lsh}
\Lshear(\xib)\hat{w} := D_1\Dxib^2\hat{w} + (c - \lambda_1 P_*)\Dxib\hat{w} + \bigl(\mu(\rho_*-\rhoc) - b P_*^2 - \lambda_2 P_*'\bigr)\hat{w}.
\end{equation}

\begin{theorem}[Exact 2D $\iff$ 3D Spectral Equivalence and High-$\kperp$ Kawashima Exclusion]\label{thm:equivalence}
For every smooth $L$-periodic traveling band $(\rho_*, P_*\be_1)$ of~\eqref{eq:tt_rho}--\eqref{eq:tt_P}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Exact 2D $\iff$ 3D Equivalence.} For every $\xib \in [-\pi/L,\pi/L]$ and every $\bkperp\in\R^2$, $\Lthreed(\xib,\bkperp)$ is unitarily equivalent to $\Ltwod(\xib,|\bkperp|)\oplus(\Lshear(\xib) - D_1|\bkperp|^2)$, and $\Ltwod(\xib,0) = \Loned(\xib)\oplus\Lshear(\xib)$, where $\Loned(\xib)$ denotes the $(\hat\rho,\hat u)$ block of $\Ltwod(\xib,0)$. Consequently,
\begin{equation}\label{eq:spec_equiv}
\sigma\bigl(\Lthreed(\xib,\bkperp)\bigr) = \sigma\bigl(\Ltwod(\xib,|\bkperp|)\bigr) \cup \Bigl(\sigma\bigl(\Lshear(\xib)\bigr) - D_1|\bkperp|^2\Bigr),
\end{equation}
with $\sigma(\Lshear(\xib)) \subset \sigma(\Ltwod(\xib,0))$. Hence continuum 3D Floquet--Bloch spectral stability on $[-\pi/L,\pi/L]\times\R^2$ is equivalent to continuum 2D Floquet--Bloch spectral stability on $[-\pi/L,\pi/L]\times\R$, with identical continuum spectral gaps and identical gaps at $(0,\mathbf{0})$ on the subspace $\mathcal{R}_0$ complementary to the kernel (defined in Proposition~\ref{prop:origin}). On a commensurate torus with equal transverse periods $L_2 = L_3$, the 3D transverse lattice samples diagonal norms $\frac{2\pi}{L_2}\sqrt{n_2^2+n_3^2}$ absent from the 2D lattice $\frac{2\pi}{L_2}\Z$, so the spectral gaps of the linearization on the two tori satisfy $\mathrm{gap}_{3\mathrm{D}}(\T^3) \le \mathrm{gap}_{2\mathrm{D}}(\T^2)$, with both gaps bounded below by any positive continuum spectral gap on the nonzero torus fibers.

\item \textbf{Explicit High-$\kperp$ Spectral Exclusion Cutoff.} Define the profile bounds
\begin{align*}
M_\rho &:= \mu\|P_*\|_{L^\infty}, \qquad
M_1 := \sqrt{\max(\Lambda^2+\lambda_2^2,\; \lambda_1^2+4\lambda_3^2)}\,\|P_*\|_{L^\infty},\\
M_0 &:= \max\!\Bigl(\|\mu(\rho_*-\rhoc)-3bP_*^2-\Lambda P_*'\|_{L^\infty},\; \|\mu(\rho_*-\rhoc)-bP_*^2-\lambda_2 P_*'\|_{L^\infty}\Bigr),
\end{align*}
and set
\begin{equation}\label{eq:K0}
K_0 := \max\!\left\{\frac{\sqrt{2\sigma}}{\Dpar},\;\; \frac{1}{2}\!\left[\left(\frac{M_\rho}{\sigma} + \frac{M_1}{D_1}\right) + \sqrt{\left(\frac{M_\rho}{\sigma} + \frac{M_1}{D_1}\right)^2 + \frac{4M_0}{D_1}}\right]\right\}.
\end{equation}
Then for every $\xib\in[-\pi/L,\pi/L]$ and every $\kperp > K_0$, $\sigma(\Ltwod(\xib,\kperp)) \subset \{\RePart\lambda < 0\}$. Moreover, along every ray $|\bk|\to\infty$, the slowest (acoustic/density) branch of the frozen-coefficient symbol exhibits the unconditional directional Kawashima--Shizuta damping limit $\RePart\lambda \to -\sigma/\Dpar < 0$ (while the $d$ viscous momentum branches satisfy $\RePart\lambda \sim -D_1|\bk|^2, -\Dpar|\bk|^2 \to -\infty$).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part~(i).} Choose an orthonormal basis $\{\be_\parallel,\be_{\mathrm{sh}}\}$ of $\R^2$ with $\be_\parallel = \bkperp/|\bkperp|$ when $\bkperp\neq\mathbf{0}$ (and $\{\be_2,\be_3\}$ when $\bkperp=\mathbf{0}$), and decompose $\hat{\bP} = \hat{u}\be_1 + \hat{v}_\parallel\be_\parallel + \hat{w}\be_{\mathrm{sh}}$. Because $\bkperp\cdot\be_{\mathrm{sh}}=0$, $\nablab\cdot\hat{\bP} = \Dxib\hat{u} + i\kperp\hat{v}_\parallel$ is independent of $\hat{w}$ and $\nablab(\cdot)$ has zero $\be_{\mathrm{sh}}$-component. Thus the constant unitary rotation decouples~\eqref{eq:Ld} identically into $\Ltwod(\xib,|\bkperp|)$ on $(\hat{\rho},\hat{u},\hat{v}_\parallel)$ and $\Lshear(\xib)-D_1|\bkperp|^2$ on $\hat{w}$. At $\kperp = 0$, all couplings between $(\hat{\rho},\hat{u})$ and $\hat{v}_\parallel$ in~\eqref{eq:L2d} vanish, giving $\Ltwod(\xib,0) = \Loned(\xib)\oplus\Lshear(\xib)$. Since $D_1|\bkperp|^2 \ge 0$,~\eqref{eq:spec_equiv} and the equivalence of 2D and 3D spectral stability follow immediately.

\textbf{Part~(ii).} Split $\Ltwod(\xib,\kperp) = \mathcal{L}_0(\xib,\kperp) + B(\xib,\kperp)$, where $\mathcal{L}_0$ acts diagonally on Fourier mode $m\in\Z$ ($k_m := m\omega+\xib$, $\bk_m := (k_m,\kperp)$, $K_m := |\bk_m|$) and $B = (0, B_u, B_v)^T$ has identically zero density row. Fix $\lambda\in\C$ with $\alpha := \RePart\lambda \ge 0$ and solve $(\lambda I - \mathcal{L}_0^{(m)})U_m = (0, \hat{\bg}_m)^T$. Setting $\zeta_m := \lambda - ic k_m = \alpha + i\tau$ and rotating $\hat{\bP}_m$ into longitudinal and curl components $(\hat{P}_{\parallel,m},\hat{P}_{\perp,m})$ yields $(\zeta_m + D_1 K_m^2)\hat{P}_{\perp,m} = \hat{g}_{\perp,m}$ and
\[
\hat{\rho}_m = \frac{-i K_m}{\Delta_m}\hat{g}_{\parallel,m}, \qquad \hat{P}_{\parallel,m} = \frac{\zeta_m}{\Delta_m}\hat{g}_{\parallel,m}, \qquad \Delta_m := \zeta_m(\zeta_m + \Dpar K_m^2) + \sigma K_m^2.
\]
For $\alpha \ge 0$, $|\zeta_m + D_1 K_m^2| \ge D_1 K_m^2$ and (when $\zeta_m\neq 0$) $|\Delta_m/\zeta_m| \ge \RePart(\zeta_m + \Dpar K_m^2 + \sigma K_m^2\bar{\zeta}_m/|\zeta_m|^2) \ge \Dpar K_m^2 \ge D_1 K_m^2$, giving $\|\hat{\bP}_m\|_2 \le (D_1 K_m^2)^{-1}\|\hat{\bg}_m\|_2$. Writing $X = \tau^2$, $A = \alpha(\alpha+\Dpar K_m^2) + \sigma K_m^2$, $B_m = (2\alpha+\Dpar K_m^2)^2$, we have $|\Delta_m|^2 = X^2 + (B_m - 2A)X + A^2$ with $B_m - 2A = 2\alpha^2 + 2\alpha\Dpar K_m^2 + (\Dpar^2 K_m^2 - 2\sigma)K_m^2 \ge 0$ whenever $K_m \ge \sqrt{2\sigma}/\Dpar$, yielding $|\hat{\rho}_m| \le (\sigma K_m)^{-1}\|\hat{\bg}_m\|_2$.

Now fix $\kperp > K_0$, so $K_m \ge \kperp > K_0 \ge \sqrt{2\sigma}/\Dpar$ for all $m\in\Z$. For $U = (\lambda I - \mathcal{L}_0)^{-1}(0,\bg)$, Parseval gives $\|\hat{\rho}\|_{L^2} \le (\sigma\kperp)^{-1}\|\bg\|_{L^2}$, $\|\hat{\bP}\|_{L^2} \le (D_1\kperp^2)^{-1}\|\bg\|_{L^2}$, and $\|\nablab\hat{\bP}\|_{L^2} \le (D_1\kperp)^{-1}\|\bg\|_{L^2}$. By Cauchy--Schwarz pointwise in $\xi$,
\[
|\Lambda\Dxib\hat{u} + i\kperp\lambda_2\hat{v}_\parallel|^2 + |\lambda_1\Dxib\hat{v}_\parallel + 2i\kperp\lambda_3\hat{u}|^2
\le \max(\Lambda^2+\lambda_2^2,\lambda_1^2+4\lambda_3^2)\,|\nablab\hat{\bP}|^2.
\]
Hence the operator $T_\lambda := B(\lambda I - \mathcal{L}_0)^{-1}$ on $L^2(\T_L)^2$ satisfies
\[
\|T_\lambda\| \le \frac{M_\rho}{\sigma\kperp} + \frac{M_1}{D_1\kperp} + \frac{M_0}{D_1\kperp^2} < 1 \qquad (\forall \kperp > K_0,\; \forall \RePart\lambda \ge 0).
\]
Neumann series invertibility of $I - T_\lambda$ on $L^2(\T_L)^2$ combines with the block lower-triangular structure of $I - B(\lambda I - \mathcal{L}_0)^{-1}$ on $L^2(\T_L)^3$ (whose density row vanishes and whose off-diagonal block $T_{21} := B(\lambda I - \mathcal{L}_0)^{-1}|_{L^2\times\{0\}}$ is bounded on $L^2$) to imply that $(\lambda I - \Ltwod)^{-1}$ exists as a bounded operator on $L^2(\T_L)^3$ for all $\RePart\lambda \ge 0$, with uniform bound $\sup_{\RePart\lambda\ge 0}\|(\lambda I - \Ltwod)^{-1}\|_{\mathcal{B}(L^2)} < \infty$. Finally, as $|\bk|\to\infty$ the two acoustic--viscous roots of $\Delta_m = 0$ satisfy $\zeta_m = -\Dpar|\bk|^2 + O(1)$ and $\zeta_m = -\sigma/\Dpar + O(|\bk|^{-2})$ (with the $d-1$ shear branches at $-D_1|\bk|^2 + O(1)$); adding the frozen-coefficient $O(|\bk|)$ advection terms and $O(1)$ alignment coupling $\mu P_*(\xi_0)\hat{\rho}\be_1$ perturbs the acoustic branch only at $O(|\bk|^{-1})$ imaginary and $O(|\bk|^{-2})$ real order, leaving $\RePart\lambda \to -\sigma/\Dpar < 0$ unchanged.
\end{proof}

\subsection{Core--Collar--Tail Lyapunov Half-Plane Certificate and Polar Routh--Hurwitz Germ}

Theorem~\ref{thm:equivalence} reduces 2D and 3D spectral stability across all $(\xib,\bkperp)\in[-\pi/L,\pi/L]\times\R^{d-1}$ to the compact 2D rectangle $[0,\pi/L]\times[0,K_0]$ (using reality and reflection symmetries). We certify this rectangle without any grid search in $\lambda$, with two complementary propositions:

\begin{proposition}[Weighted Core--Collar--Tail Lyapunov Half-Plane Certificate]\label{prop:cct}
Fix a transverse band bound $K_{\max} > 0$, consider any $(\xib,\kperp) \in [-\pi/L,\pi/L] \times [0, K_{\max}]$, and partition Fourier modes $\Z = C \cup B \cup T$ into Core $C = \{|m|\le M_C\}$, Collar $B = \{M_C < |m| \le M_F\}$, Finite block $F = C\cup B$, and Tail $T = \{|m| > M_F\}$, with $k_m := m\omega+\xib$, $K_m := (k_m^2+\kperp^2)^{1/2}$, $K_B := (M_C+\frac{1}{2})\omega$ and $K_T := (M_F+\frac{1}{2})\omega \ge 1$. Choose a Kawashima weight $\varepsilon_K > 0$, a Young parameter $\eta > 0$, a spectral shift $\gamma \ge 0$, an optional tail reserve $\theta_{\mathrm{res}} \in [0, 1)$, and absorption weights $\theta_1, \theta_2, \theta_3 > 0$ with $\theta_1 + \theta_2 + \theta_3 = 1$, such that $K_B > \varepsilon_K/\sqrt{\sigma}$, $c_{\rho,0} := \frac{1}{2}\varepsilon_K\sigma - \gamma(\sigma + \varepsilon_K/K_T) > 0$, and $c_{P,0} := D_1 - \frac{\varepsilon_K\Dpar^2}{2\sigma} - \frac{\varepsilon_K}{K_T^2} - \gamma(1 + \varepsilon_K/K_T)/K_T^2 > 0$. Equip each mode $m\in B\cup T$ with the Hermitian positive-definite Kawashima weight
\[
W_m := \begin{pmatrix} \sigma & -i\varepsilon_K k_m K_m^{-2} & -i\varepsilon_K \kperp K_m^{-2} \\ i\varepsilon_K k_m K_m^{-2} & 1 & 0 \\ i\varepsilon_K \kperp K_m^{-2} & 0 & 1 \end{pmatrix} \succ 0,
\]
and set $\mathcal{P} := \mathcal{P}_F \oplus W_T$ where $\mathcal{P}_F = P_C \oplus W_B \succ 0$ for any Hermitian $P_C \succ 0$. Define $M_{\mathrm{rem}} := M_0 + \frac{1}{2}\max(|\Lambda|,|\lambda_1|)\|P_*'\|_\infty + K_{\max}\max(|\lambda_2|,2|\lambda_3|)\|P_*\|_\infty$, $C_{\mathrm{cross}} := M_\rho + \varepsilon_K(M_1 + M_0/K_T)$, the usable tail coercivity constants
\begin{align*}
\alpha_{\rho,T} &:= (1-\theta_{\mathrm{res}})\left(c_{\rho,0} - \frac{\varepsilon_K M_\rho}{K_T} - \frac{\eta C_{\mathrm{cross}}}{2K_T}\right), &
\alpha_{P,T} &:= (1-\theta_{\mathrm{res}})\left(c_{P,0} - \frac{M_{\mathrm{rem}}}{K_T^2} - \frac{C_{\mathrm{cross}}}{2\eta K_T}\right),
\end{align*}
the exact Collar--Tail coupling constants
\begin{align*}
\beta_{\rho\rho} &:= \varepsilon_K M_\rho\left(\frac{1}{K_B}+\frac{1}{K_T}\right), &
\beta_{\rho P} &:= \frac{M_\rho}{K_T} + \frac{\varepsilon_K(M_1 + M_0/K_T)}{K_B}, \\
\beta_{P\rho} &:= \frac{M_\rho}{K_B} + \frac{\varepsilon_K(M_1 + M_0/K_B)}{K_T}, \\
\beta_{PP} &:= \rlap{$\displaystyle\frac{2M_0 + \max(|\Lambda|,|\lambda_1|)\|P_*'\|_\infty + K_{\max}(|\lambda_2|+2|\lambda_3|)\|P_*\|_\infty}{K_B K_T},$}
\end{align*}
and the Core--Tail Fourier-tail constant $\delta_{CT} := \bigl(\|P_C\|_2 + \frac{1+\varepsilon_K}{K_T}\bigr)(\mu\delta_P + \delta_0 + \delta_1)$, where $\delta_P, \delta_0, \delta_1$ bound the $\ell^1$ sums of Fourier modes $|j| \ge M_F - M_C + 1$ of $P_*$, the zeroth-order multipliers, and the first-order advection multiplier $\sqrt{\max(\Lambda^2+\lambda_2^2, \lambda_1^2+4\lambda_3^2)}\,P_*$ of~\eqref{eq:L2d} via weighted $\ell^1_{\nu_b}$ tail bounds ($\nu_b>1$) (decaying exponentially in $M_F - M_C$). If $\alpha_{\rho,T}, \alpha_{P,T} > 0$ and the finite-dimensional Hermitian matrix
\[
H_F(\xib,\kperp) := -\frac{1}{2}\Bigl(\mathcal{P}_F(\mathcal{L}_{FF}(\xib,\kperp)+\gamma I_F) + (\mathcal{L}_{FF}(\xib,\kperp)+\gamma I_F)^*\mathcal{P}_F\Bigr) - \mathcal{E}_{\mathrm{tail},F}
\]
is strictly positive definite with $h_{\min} := \lambda_{\min}(H_F) > 0$, where $\mathcal{E}_{\mathrm{tail},F}$ is diagonal with entries $\epsilon_C := \frac{3}{4\theta_3}\delta_{CT}^2(\alpha_{\rho,T}^{-1}+\alpha_{P,T}^{-1})$ on Core $\hat{\rho}_m$, $\epsilon_C(1+K_m^2)$ on Core $\hat{\bP}_m$, $\epsilon_{B,\rho} := \frac{\beta_{\rho\rho}^2}{4\theta_1\alpha_{\rho,T}} + \frac{\beta_{\rho P}^2}{4\theta_1\alpha_{P,T}}$ on Collar $\hat{\rho}_m$, and $\epsilon_{B,P}K_m^2 := \bigl(\frac{\beta_{P\rho}^2}{4\theta_2\alpha_{\rho,T}} + \frac{\beta_{PP}^2}{4\theta_2\alpha_{P,T}}\bigr)K_m^2$ on Collar $\hat{\bP}_m$, then setting $\alpha_{\bullet,T}^{\mathrm{raw}} := (1-\theta_{\mathrm{res}})^{-1}\alpha_{\bullet,T}$, $M_E := \|\mathcal{E}_{\mathrm{tail},F}\|_2$, and $\theta_{\mathrm{eff}} := \max\bigl(\theta_{\mathrm{res}},\, \frac{h_{\min}}{2(M_E + h_{\min})}\bigr) > 0$, there exists an explicit constant $c_{\mathrm{unif}} > 0$ such that for every $U = (U_F, U_T)$ in the domain $\mathcal{D}_2 := H^1(\T_L)\times H^2(\T_L)^2$,
\begin{align*}
-\RePart\langle\mathcal{P}U, (\Ltwod+\gamma I) U\rangle
&\;\ge\; \frac{1}{2}\langle H_F U_F, U_F\rangle + \theta_{\mathrm{eff}}\Bigl(\alpha_{\rho,T}^{\mathrm{raw}}\|\hat{\rho}_T\|_2^2 + \alpha_{P,T}^{\mathrm{raw}}\|\nablab\hat{\bP}_T\|_2^2\Bigr) \\
&\;\ge\; c_{\mathrm{unif}}\bigl(\|\hat{\rho}\|_{L^2}^2 + \|\hat{\bP}\|_{H^1}^2\bigr)
\end{align*}
(and when $\theta_{\mathrm{res}} > 0$, the sharper bound $\langle H_F U_F, U_F\rangle + \theta_{\mathrm{res}}(\alpha_{\rho,T}^{\mathrm{raw}}\|\hat{\rho}_T\|_2^2 + \alpha_{P,T}^{\mathrm{raw}}\|\nablab\hat{\bP}_T\|_2^2)$ holds directly). In particular, $\sigma(\Ltwod(\xib,\kperp)) \subset \{\RePart\lambda < -\gamma\}$ for every $\theta_{\mathrm{res}} \in [0, 1)$. Moreover, on any parameter box $[\xi_{\mathrm{lo}},\xi_{\mathrm{hi}}]\times[k_{\mathrm{lo}},k_{\mathrm{hi}}]$, freezing the collar weight $W_B$ at the box center $(\xi_0,k_0)$ while letting $W_T(\xib,\kperp)$ vary on the tail preserves both the exact identity momentum block $I_2$ and $K_m \ge K_B$, so all Collar--Tail integration-by-parts cancellations and $\beta_{\cdot\cdot}$ bounds remain valid unchanged while $\mathcal{P}_F$ stays constant across the box.
\end{proposition}

\begin{proof}
Since $|\xib| \le \pi/L = \omega/2$, every mode satisfies $K_m \ge |k_m| \ge K_B > \varepsilon_K/\sqrt{\sigma}$ on $B\cup T$ (and $K_m \ge K_T$ on $T$), so the Schur complement $\sigma - \varepsilon_K^2 K_m^{-2} > 0$ guarantees $W_m \succ 0$. On $T$, the Hermitian part $H_0^{(m)} := -\frac{1}{2}(W_m\mathcal{L}_0^{(m)} + (\mathcal{L}_0^{(m)})^* W_m)$ has $(0,0)$-entry $\varepsilon_K\sigma$, off-diagonal coupling vector $-\frac{i}{2}\varepsilon_K\Dpar\bk_m$, and bottom-right block $\succeq (D_1 K_m^2 - \varepsilon_K)I_2$; applying Schur complement with half of $H_{0,00}^{(m)}$ costs $\frac{\varepsilon_K\Dpar^2}{2\sigma}K_m^2$, and subtracting the spectral-shift term $\gamma\langle W_m U_m, U_m\rangle \le \gamma(\sigma+\varepsilon_K/K_T)|\hat{\rho}_m|^2 + \gamma(1+\varepsilon_K/K_T)K_T^{-2}K_m^2|\hat{\bP}_m|^2$ yields $-\RePart\langle W_m U_m, (\mathcal{L}_0^{(m)}+\gamma I) U_m\rangle \ge c_{\rho,0}|\hat{\rho}_m|^2 + c_{P,0}K_m^2|\hat{\bP}_m|^2$. Integrating the $O(K_m)$ advection terms by parts in both $T\times T$ and $B\times T$ (using identical weights $W_m$ on $B$ and $T$ so $\RePart[\langle\hat{u}_B,P_*\Dxib\hat{u}_T\rangle + \langle\hat{u}_T,P_*\Dxib\hat{u}_B\rangle] = -\RePart\langle\hat{u}_B,P_*'\hat{u}_T\rangle$ with zero projection commutator) and applying weighted Young's inequality with parameter $\eta > 0$ on the $T\times T$ cross-term yields the lower bound $\alpha_{\rho,T}^{\mathrm{raw}}\|\hat{\rho}_T\|_2^2 + \alpha_{P,T}^{\mathrm{raw}}\|\nablab\hat{\bP}_T\|_2^2$ on $T\times T$, together with the exact bilinear bounds with $\beta_{\cdot\cdot}$ on $B\times T$ and $\delta_{CT}$ on $C\times T$ (using $K_T \ge 1$ and the vanishing density row of $B_{TC}$). Reserving the fraction $\theta_{\mathrm{res}}$ and splitting $(\alpha_{\rho,T},\alpha_{P,T})$ across $(\theta_1,\theta_2,\theta_3)$ via Young's inequality absorbs all $B\times T$ and $C\times T$ couplings into $\mathcal{E}_{\mathrm{tail},F}$ (with $(a+b+c)^2 \le 3(a^2+b^2+c^2)$ on Core), giving $-\RePart\langle\mathcal{P}U,(\Ltwod+\gamma I)U\rangle \ge \langle H_F U_F, U_F\rangle + \theta_{\mathrm{res}}(\alpha_{\rho,T}^{\mathrm{raw}}\|\hat{\rho}_T\|_2^2 + \alpha_{P,T}^{\mathrm{raw}}\|\nablab\hat{\bP}_T\|_2^2)$. Moreover, for any $\theta_{\mathrm{res}} \in [0, 1)$, repeating the Young absorption with $(1-\tilde{\theta})(\theta_1,\theta_2,\theta_3)$ for $\tilde{\theta} := \frac{h_{\min}}{2(M_E + h_{\min})} \in (0,\frac{1}{2}]$ reserves an additional $\tilde{\theta}\alpha_{\bullet,T} = (1-\theta_{\mathrm{res}})\tilde{\theta}\alpha_{\bullet,T}^{\mathrm{raw}}$ on the tail (giving total tail fraction $\theta_{\mathrm{res}} + (1-\theta_{\mathrm{res}})\tilde{\theta} \ge \theta_{\mathrm{eff}}$) while inflating $\mathcal{E}_{\mathrm{tail},F}$ by $\frac{\tilde{\theta}}{1-\tilde{\theta}}\mathcal{E}_{\mathrm{tail},F} \preceq \frac{h_{\min} M_E}{2M_E + h_{\min}} I_F \preceq \frac{1}{2} h_{\min} I_F \preceq \frac{1}{2} H_F$, establishing the displayed uniform $L^2\times H^1$ coercivity bound for every $\theta_{\mathrm{res}}\in[0,1)$ (since $F$ has finitely many modes $|m|\le M_F$ and $K_m \ge K_T \ge 1$ on $T$).

Finally, to rule out the entire spectrum in $\Omega := \{\lambda\in\C : \RePart\lambda \ge -\gamma\}$, observe that for every $\lambda\in\Omega$ and $U\in\mathcal{D}_2$, $\mathcal{P}\succ 0$ gives $\RePart\langle\mathcal{P}U,(\lambda I-\Ltwod)U\rangle = (\RePart\lambda+\gamma)\langle\mathcal{P}U,U\rangle - \RePart\langle\mathcal{P}U,(\Ltwod+\gamma I)U\rangle \ge c_{\mathrm{unif}}\|U\|_{L^2}^2$, hence $\|(\lambda I-\Ltwod)U\|_{L^2} \ge c_0\|U\|_{L^2}$ with $c_0 := c_{\mathrm{unif}}/\|\mathcal{P}\|_{\mathcal{B}(L^2)} > 0$. Consequently, for any $\lambda_0\in\Omega\cap\rho(\Ltwod)$ we have $\|(\lambda_0 I-\Ltwod)^{-1}\|_{\mathcal{B}(L^2)} \le c_0^{-1}$, so the Neumann series places the entire ball $B_{c_0}(\lambda_0)\cap\Omega$ inside $\Omega\cap\rho(\Ltwod)$; thus $\Omega\cap\rho(\Ltwod)$ is both open and closed in the connected set $\Omega$. For sufficiently large real $\lambda > 0$, the exact Fourier symbol of $(\lambda I - \mathcal{L}_0)^{-1}$ satisfies $\|B(\lambda I-\mathcal{L}_0)^{-1}\|_{\mathcal{B}(L^2)} = O(\lambda^{-1/2}) < 1$, so $\Omega\cap\rho(\Ltwod)\neq\emptyset$. Connectedness yields $\Omega\subset\rho(\Ltwod)$, i.e., $\sigma(\Ltwod(\xib,\kperp))\subset\{\RePart\lambda < -\gamma\}$.
\end{proof}

\begin{proposition}[Fixed-$\mathcal{R}_0$ Schur-Complement Parity Rouch\'e and Homotopy Certificate on the Bottom Strip]\label{prop:origin}
Suppose $\Ltwod(0,0)$ has a 2D generalized kernel $\mathcal{N}_0 = \spn\{e_1,e_2\}$ with $e_1 = (\rho_*', P_*', 0)^T$, $e_2 = (\partial_{\rhobar}\rho_*, \partial_{\rhobar}P_*, 0)^T$, $\Ltwod(0,0)e_1 = 0$, $\Ltwod(0,0)e_2 = -\alpha_c e_1$ ($\alpha_c = \partial_{\rhobar}c$), and exact biorthogonal dual vectors $P_{\mathrm{ex}} = [\tilde{\psi}_1, \tilde{\psi}_2]$ ($\tilde{\psi}_2 = L^{-1}(1,0,0)^T$, $P_{\mathrm{ex}}^* E_{\mathrm{ex}} = I_2$ for $E_{\mathrm{ex}} = [e_1, e_2]$). For any fixed $(\xib,\kperp)$-independent admissible pair $(E, P)$ with $P^* E = I_2$---in particular, both the exact pair $(E_{\mathrm{ex}}, P_{\mathrm{ex}})$ and a finitely supported dual truncation $(E_{\mathrm{ex}}(P_s^* E_{\mathrm{ex}})^{-1}, P_s)$ with $P_s^* E_{\mathrm{ex}}$ invertible---define the fixed oblique projections $\Pi_0 := EP^*$ and $\Pi_{\mathcal{R}} := I - \Pi_0$ onto $\mathcal{R}_0 := \ker P^* = \Ran\Pi_{\mathcal{R}}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Zone 1A (Complementary strip invertibility and exact $2\times 2$ Schur reduction).} Suppose the oblique-projected Core--Collar--Tail Lyapunov inequality (Proposition~\ref{prop:cct} applied to $\Pi_{\mathcal{R}}\Ltwod(\xib,\kperp)\Pi_{\mathcal{R}}$ on $\mathcal{R}_0$) certifies uniform invertibility of $\lambda I - \Pi_{\mathcal{R}}\Ltwod(\xib,\kperp)\Pi_{\mathcal{R}}$ on $\mathcal{R}_0$ for all $\RePart\lambda \ge 0$ and all $(\xib,\kperp) \in S_{\mathrm{bot}} := [0,\pi/L]\times[0,K_{\mathrm{strip}}]$, with uniform $L^2$ resolvent bound $C_{\mathrm{strip}} > 0$. Then for every $(\xib,\kperp)\in S_{\mathrm{bot}}$ and $\RePart\lambda \ge 0$, $\lambda \in \sigma(\Ltwod(\xib,\kperp))$ if and only if
\[
g(\lambda;\xib,\kperp) := \det\bigl(\lambda I_2 - M(\lambda;\xib,\kperp)\bigr) = 0,
\]
where the exact $2\times 2$ Schur complement $M(\lambda;\xib,\kperp) := P^*\Ltwod E + P^*\Ltwod\Pi_{\mathcal{R}}(\lambda I - \Pi_{\mathcal{R}}\Ltwod\Pi_{\mathcal{R}})^{-1}\Pi_{\mathcal{R}}\Ltwod E$ is holomorphic in $\RePart\lambda \ge 0$ and every root in $\RePart\lambda \ge 0$ lies inside $|\lambda| \le R_{\mathrm{big}}$ (by Cassini ovals on $M$). In particular, if Zone~1A simultaneously certifies both $(E_{\mathrm{ex}}, P_{\mathrm{ex}})$ and $(E_{\mathrm{ex}}(P_s^* E_{\mathrm{ex}})^{-1}, P_s)$, then the resulting Schur determinants $g$ and $g_s$ share the exact same zeros in $\RePart\lambda \ge 0$, namely $\sigma(\Ltwod(\xib,\kperp))\cap\{\RePart\lambda \ge 0\}$.

\item \textbf{Zone 1B (Parity Rouch\'e and shifted Routh--Hurwitz cubic on $0 < r \le \delta$).} Let $S_0 := (-\Pi_{\mathcal{R}}\Ltwod(0,0)\Pi_{\mathcal{R}})^{-1}$ satisfy $\|S_0\|_{L^2\to L^2} \le C_0$, write $r := \sqrt{\xib^2+\kperp^2}$, $(\xib,\kperp) = r(\cos\phi,\sin\phi)$, $t := \cos^2\phi \in [0,1]$, and expand $S(\lambda) := (\lambda I - \Pi_{\mathcal{R}}\Ltwod\Pi_{\mathcal{R}})^{-1} = S_0 + S_0 T S_0 + S_0(TS_0)^2 + S(\lambda)(TS_0)^3$ (where $T := \Pi_{\mathcal{R}}(\Ltwod - \Ltwod(0,0) - \lambda I)\Pi_{\mathcal{R}}$). Let $\mathcal{L}_x := \partial_{\xib}\Ltwod(0,0)$, and let $m_{21}$ be the coefficient of $\xib$ in the $(2,1)$ entry of $M$. Because $(\mathcal{L}_x e_1)_\rho = i(c\rho_*' - P_*') \equiv 0$, $m_{21} = \langle\tilde{\psi}_2, \mathcal{L}_x e_1\rangle \equiv 0$. The real numbers $\beta_1,\tau_x,\tau_y,c_x,c_y,\delta_{xx},\delta_{xy}$ are defined as the coefficients in the expansion
\begin{multline*}
g(\lambda;\xib,\kperp) = \lambda^2 + \bigl(i\beta_1\xib + \tau_x\xib^2 + \tau_y\kperp^2\bigr)\lambda + c_x\xib^2 + c_y\kperp^2 \\ + i\xib\bigl(\delta_{xx}\xib^2 + \delta_{xy}\kperp^2\bigr) + O(r^4) \qquad (|\lambda| = O(r),\ r\to0).
\end{multline*}
Therefore the leading quadratic polynomial of $g$ at $\lambda = \tilde{\lambda} - c_0 r^2$ ($c_0 \ge 0$) is
\[
P_0(\tilde{\lambda};\xib,\kperp) = \tilde{\lambda}^2 + \bigl(A_{c_0} + i B\bigr)\tilde{\lambda} + \bigl(C + i D_{c_0}\bigr),
\]
with $A_{c_0} = r^2[(\tau_x-2c_0)t + (\tau_y-2c_0)(1-t)]$, $B = \beta_1\xib$, $C = r^2[c_x t + c_y(1-t)]$, and $D_{c_0} = r^2\xib[(\delta_{xx}-\beta_1 c_0)t + (\delta_{xy}-\beta_1 c_0)(1-t)]$, having shifted Routh--Hurwitz cubic discriminant
\begin{multline}\label{eq:Q3}
Q_{3,c_0}(t) := \bigl[(\tau_x - 2c_0)t + (\tau_y - 2c_0)(1-t)\bigr]^2\bigl[c_x t + c_y(1-t)\bigr] \\
+ \bigl[(\tau_x - 2c_0)t + (\tau_y - 2c_0)(1-t)\bigr]\,\beta_1 t\,\bigl[(\delta_{xx}-\beta_1 c_0)t + (\delta_{xy}-\beta_1 c_0)(1-t)\bigr] \\
- t\,\bigl[(\delta_{xx}-\beta_1 c_0)t + (\delta_{xy}-\beta_1 c_0)(1-t)\bigr]^2.
\end{multline}
By exact reflection parity $g(-c_0 r^2 - i\omega;\xib,\kperp) = \overline{g(-c_0 r^2 + i\omega; -\xib,\kperp)}$, every $O(r^4)$ remainder in $\ImPart g(-c_0 r^2 + i\omega;\xib,\kperp)$ cancels identically on $|\omega|\le \omega_{\mathrm{band}} r$, and $E_{\det} := g - P_0$ satisfies $|{\RePart E_{\det}}| \le E_4 r^4$ and $|{\ImPart E_{\det}}| \le E_5 r^5$ with the constants of Appendix~\ref{app:cap} (where $\omega_{\mathrm{band}} > 0$ may be chosen piecewise-constant in $t$, specifically $\omega_{\mathrm{band}} = 0.08$ on $t \ge 0.995$ and $\omega_{\mathrm{band}} = 0.25$ on $t < 0.995$ in our verification). If $0 \le c_0 < \frac{1}{2}\min(\tau_x,\tau_y)$, $\min_{t\in[0,1]} Q_{3,c_0}(t) > 0$, the exact parity inequality dominates the $O(r^8)$ remainders on $|\omega|\le\omega_{\mathrm{band}} r$, and $|P_0| > |E_{\det}|$ on the outer vertical segment $\omega_{\mathrm{band}} r \le |\omega| \le R_{\mathrm{arc}} r$ and semicircle $|\tilde{\lambda}| = R_{\mathrm{arc}} r$ (with $R_{\mathrm{arc}} > L_{\lambda,\mathrm{glob}} + c_0\delta$, where $L_{\lambda,\mathrm{glob}}$ is a constant, obtained from $C_{\mathrm{strip}}$, such that every root of $g$ in $\RePart\lambda\ge0$ satisfies $|\lambda|\le L_{\lambda,\mathrm{glob}}\,r$), then every root of $g$ in $\RePart\lambda \ge -c_0 r^2$ is excluded for $0 < r \le \delta$, i.e., $\RePart\lambda_\pm(r\cos\phi, r\sin\phi) < -c_0 r^2$.

\item \textbf{Zone 1C (3D Schur-complement homotopy exclusion with local Cassini pruning).} For any spatial subbox $Q = [\xi_{\mathrm{lo}},\xi_{\mathrm{hi}}]\times[k_{\mathrm{lo}},k_{\mathrm{hi}}] \subset S_{\mathrm{bot}}$, let $R_{\mathrm{loc}}(\xi_{\mathrm{hi}},k_{\mathrm{hi}}) \le R_{\mathrm{big}}$ denote the local Cassini-oval eigenvalue bound on $M_s(\lambda;\xib,\kperp)$ inherited from Zone~1A's uniform resolvent bound $C_{\mathrm{strip}}$ at $(\xi_{\mathrm{hi}},k_{\mathrm{hi}})$, which analytically excludes all roots of $g_s(\lambda;\xib,\kperp)$ in $\{\RePart\lambda \ge 0, |\lambda| > R_{\mathrm{loc}}(\xi_{\mathrm{hi}},k_{\mathrm{hi}})\}$ on $Q$. If an admissible pair $(E_s, P_s)$ certified by Part~\textup{(i)} satisfies $0 \notin g_s(i\omega;\xib,\kperp)$ on $Q \times [-R_{\mathrm{loc}}(\xi_{\mathrm{hi}},k_{\mathrm{hi}}), R_{\mathrm{loc}}(\xi_{\mathrm{hi}},k_{\mathrm{hi}})]$ across a finite cover of $S_{\mathrm{bot}}\setminus B_{0.99\delta}(0,0)$, then $0 \notin g_s(i\omega;\xib,\kperp)$ for all $(\xib,\kperp,\omega) \in (S_{\mathrm{bot}}\setminus B_{0.99\delta}(0,0)) \times [-R_{\mathrm{big}}, R_{\mathrm{big}}]$ and hence $\sigma(\Ltwod(\xib,\kperp)) \subset \{\RePart\lambda < 0\}$ for every $(\xib,\kperp) \in S_{\mathrm{bot}}\setminus\{(0,0)\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textbf{(i)} Block Gaussian elimination on $L^2(\T_L)^3 = \Ran E \oplus \ker P^*$ identifies $\lambda I - \Ltwod$ as invertible in $\RePart\lambda \ge 0$ iff $\lambda I_2 - M(\lambda;\xib,\kperp)$ is invertible; Cassini ovals on the $2\times 2$ entries of $M$ (bounded via $C_{\mathrm{strip}}$) localize all roots in $\RePart\lambda \ge 0$ to $|\lambda| \le R_{\mathrm{big}}$.
\textbf{(ii)} Symmetries $(\kperp,\hat{v}_\parallel)\mapsto(-\kperp,-\hat{v}_\parallel)$ and $\overline{\Ltwod(\xib,\kperp)} = \Ltwod(-\xib,-\kperp)$ yield $g(-c_0 r^2 - i\omega;\xib,\kperp) = \overline{g(-c_0 r^2 + i\omega; -\xib,\kperp)}$, so on $\tilde{\lambda}=i\omega$ every $O(r^4)$ term in $\ImPart(g - P_0)$ vanishes identically. Consider the linear homotopy $g_\theta(\tilde{\lambda}) := P_0(\tilde{\lambda}) + \theta E_{\det}(\tilde{\lambda})$ ($\theta\in[0,1]$), where $\theta E_{\det}$ obeys the exact same $E_4 r^4$ and $E_5 r^5$ bounds. At any hypothetical root $\tilde{\lambda} = i\omega$ ($|\omega|\le\omega_{\mathrm{band}} r$) of $g_\theta$, solving $\ImPart g_\theta = 0$ for $\omega = -(D_{c_0} + \theta\ImPart E_{\det})/A_{c_0}$ and substituting into $\RePart g_\theta = 0$ yields $r^6 Q_{3,c_0}(t) + O(r^8) = 0$, contradicted by the certified $O(r^6) > O(r^8)$ parity inequality for every $\theta\in[0,1]$. On the outer vertical segment and semicircle of $D_+ = \{\RePart\tilde{\lambda}\ge 0, |\tilde{\lambda}|\le R_{\mathrm{arc}} r\}$, $|P_0| > |E_{\det}| \ge \theta|E_{\det}|$, so $g_\theta$ never vanishes on $\partial D_+$. By homotopy invariance of the argument principle, $g = g_1$ and $P_0 = g_0$ have the same zero count inside $D_+$. Since $A_{c_0} > 0$ and $Q_{3,c_0}(t) > 0$, both roots of $P_0$ lie in $\RePart\tilde{\lambda} < 0$; hence $g$ has zero roots in $D_+$, and $R_{\mathrm{arc}} > L_{\lambda,\mathrm{glob}} + c_0\delta$ rules out roots outside $D_+$.
\textbf{(iii)} On each spatial subbox $Q = [\xi_{\mathrm{lo}},\xi_{\mathrm{hi}}]\times[k_{\mathrm{lo}},k_{\mathrm{hi}}] \subset S_{\mathrm{bot}}$, the monotonic entrywise bounds on $M_s(\lambda;\xib,\kperp)$ via $C_{\mathrm{strip}}$ at $(\xi_{\mathrm{hi}},k_{\mathrm{hi}})$ localize all right-half-plane roots to $|\lambda| \le R_{\mathrm{loc}}(\xi_{\mathrm{hi}},k_{\mathrm{hi}}) \le R_{\mathrm{big}}$, so $g_s(i\omega;\xib,\kperp)\neq 0$ automatically holds for $|\omega| \in (R_{\mathrm{loc}}(\xi_{\mathrm{hi}},k_{\mathrm{hi}}), R_{\mathrm{big}}]$. Combined with the certified 3D cover on $Q\times[-R_{\mathrm{loc}}(\xi_{\mathrm{hi}},k_{\mathrm{hi}}), R_{\mathrm{loc}}(\xi_{\mathrm{hi}},k_{\mathrm{hi}})]$, $g_s(\lambda;\xib,\kperp)$ is holomorphic in $\RePart\lambda \ge 0$ and never vanishes on $\partial\{\RePart\lambda\ge 0, |\lambda|\le R_{\mathrm{big}}\}$ throughout the connected punctured strip $S_{\mathrm{bot}}\setminus B_{0.99\delta}(0,0)$. By the argument principle, its root count in $\RePart\lambda \ge 0$ is locally constant. On the overlap annulus $0.99\delta \le r \le \delta$, Part~\textup{(i)} implies that the zeros of $g_s$ in $\RePart\lambda \ge 0$ coincide with $\sigma(\Ltwod(\xib,\kperp))\cap\{\RePart\lambda\ge 0\}$, which is empty by Part~\textup{(ii)}; hence the root count vanishes identically on $S_{\mathrm{bot}}\setminus B_{0.99\delta}(0,0)$.
\end{proof}

\section{Certified Subcritical Coexistence, Saddle-Node Fold, Solitary Bands, and Binodal}
\label{sec:thm2}

\subsection{Exact Closed-Form Double-Heteroclinic Binodal and Universal Phase Ordering}

Solon et al.~\cite{Solon2015PRE} (eqs.~(32)--(36), building on Caussin et al.~\cite{Caussin2014}) derived the exact closed-form asymmetric $\tanh$ heteroclinic fronts and homogeneous-flock spinodal for the 1D polynomial hydrodynamic equations ($D_\rho = 0$). Recording those formulas in our general-advection parametrization (where arbitrary $(\lambda_1,\lambda_2,\lambda_3)$ collapse identically onto $\Lambda = \lambda_1+\lambda_2+2\lambda_3$) and combining them with our global no-band barrier~\eqref{eq:noband} establishes a universal strict ordering of all five critical densities across all positive physical parameters with $\Lambda > 0$.

\begin{proposition}[Asymmetric $\tanh$ Coexistence Binodal~\cite{Solon2015PRE} and Universal 5-Landmark Ordering]\label{prop:binodal}
Assume~\eqref{eq:params} and $\Lambda > 0$. Define the coexistence binodal speed, gas density, liquid density, liquid polarization, and homogeneous-flock spinodal density:
\begin{align}
c_{\mathrm{het}} &:= \sqrt{\sigma + \frac{\Lambda\mu}{3b}}, &
P_{\mathrm{liq}} &:= \frac{2\mu}{3b c_{\mathrm{het}}}, \nonumber\\
\rho_{\mathrm{gas}} &:= \rhoc - \frac{2\mu}{9b\sigma + 3\Lambda\mu}, &
\rho_{\mathrm{liq}} &:= \rhoc + \frac{4\mu}{9b\sigma + 3\Lambda\mu}, &
\rho_{\mathrm{spinodal}} &:= \rhoc + \frac{\mu}{4b\sigma + 2\Lambda\mu}. \label{eq:binodal_exact}
\end{align}
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Exact asymmetric heteroclinic cycle~\cite{Solon2015PRE}.} Under the general-$(\lambda_1,\lambda_2,\lambda_3)\mapsto\Lambda$ reduction~\eqref{eq:lienard} (recovering eqs.~(32)--(36) of~\cite{Solon2015PRE} upon setting $v_0=1$, $\xi=\Lambda$, $\lambda=\sigma$, $a_4=b$, $\phi_g=\rhoc$, $\mu=1$), at $(c, \rho_0) = (c_{\mathrm{het}}, \rho_{\mathrm{gas}})$ the Li\'enard ODE~\eqref{eq:lienard} admits both an exact trailing front (gas $\to$ liquid as $\xi$ increases) and an exact leading front (liquid $\to$ gas as $\xi$ increases) connecting $(\rho_{\mathrm{gas}}, 0)$ and $(\rho_{\mathrm{liq}}, P_{\mathrm{liq}}\be_1)$:
\begin{equation}\label{eq:tanh_fronts}
P_{\mathrm{trail}}(\xi) = \frac{P_{\mathrm{liq}}}{2}\bigl(1 + \tanh(\beta_{\mathrm{trail}}\xi)\bigr), \qquad
P_{\mathrm{lead}}(\xi) = \frac{P_{\mathrm{liq}}}{2}\bigl(1 - \tanh(\beta_{\mathrm{lead}}\xi)\bigr),
\end{equation}
with inverse interface widths
\[
\beta_{\mathrm{trail}} := \frac{P_{\mathrm{liq}}}{8\Dpar}\bigl(\sqrt{\Lambda^2 + 8b\Dpar} - \Lambda\bigr) \;<\;
\beta_{\mathrm{lead}} := \frac{P_{\mathrm{liq}}}{8\Dpar}\bigl(\sqrt{\Lambda^2 + 8b\Dpar} + \Lambda\bigr),
\]
so the leading front is strictly steeper than the trailing front ($w_{\mathrm{lead}}/w_{\mathrm{trail}} = \beta_{\mathrm{trail}}/\beta_{\mathrm{lead}} < 1$).
\item \textbf{Exact homogeneous-flock spinodal~\cite{Solon2015PRE}.} For $\rhobar > \rhoc$, the spatially uniform ordered flock $(\rhobar, \sqrt{\mu(\rhobar-\rhoc)/b}\,\be_1)$ is linearly unstable to long-wavelength longitudinal perturbations for $\rhobar \in (\rhoc, \rho_{\mathrm{spinodal}})$ and linearly stable to longitudinal perturbations for $\rhobar > \rho_{\mathrm{spinodal}}$.
\item \textbf{Universal strict ordering.} Across all positive parameters $(\mu, \rhoc, b, \sigma, D_1, \Lambda > 0)$ and $D_2 \ge 0$,
\begin{equation}\label{eq:five_landmarks}
\rhonb \;<\; \rho_{\mathrm{gas}} \;<\; \rhoc \;<\; \rho_{\mathrm{spinodal}} \;<\; \rho_{\mathrm{liq}}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\textbf{(i)} Set $P_{\mathrm{mid}} := \frac{1}{2}P_{\mathrm{liq}} = \frac{\mu}{3bc_{\mathrm{het}}}$. By~\eqref{eq:binodal_exact}, $c_{\mathrm{het}} - \sigma/c_{\mathrm{het}} - \Lambda P = -\Lambda(P - P_{\mathrm{mid}})$ and $-\mu(\rhoc - \rho_{\mathrm{gas}}) + \frac{\mu}{c_{\mathrm{het}}}P - bP^2 = -b(P - P_{\mathrm{mid}})(P - P_{\mathrm{liq}})$. Any solution of the first-order autonomous ODE $P' = \alpha P(P_{\mathrm{liq}} - P)$ satisfies $P'' = 2\alpha^2 P(P - P_{\mathrm{mid}})(P - P_{\mathrm{liq}})$, so substituting into~\eqref{eq:lienard} yields $(2\Dpar\alpha^2 + \Lambda\alpha - b)P(P - P_{\mathrm{mid}})(P - P_{\mathrm{liq}}) = 0$. The two roots $\alpha_\pm = (-\Lambda \pm \sqrt{\Lambda^2+8b\Dpar})/(4\Dpar)$ produce exactly $P_{\mathrm{trail}}$ ($\beta_{\mathrm{trail}} = \frac{1}{2}\alpha_+ P_{\mathrm{liq}}$) and $P_{\mathrm{lead}}$ ($\beta_{\mathrm{lead}} = \frac{1}{2}|\alpha_-|P_{\mathrm{liq}}$), with $\rho(\xi) = \rho_{\mathrm{gas}} + P(\xi)/c_{\mathrm{het}}$ connecting $\rho_{\mathrm{gas}}$ to $\rho_{\mathrm{liq}}$.

\textbf{(ii)} Linearizing~\eqref{eq:tt_rho}--\eqref{eq:tt_P} around $(\rhobar, P_{\mathrm{hom}}\be_1)$ ($bP_{\mathrm{hom}}^2 = \mu(\rhobar-\rhoc)$) on 1D longitudinal Fourier mode $e^{\lambda t + ikx_1}$ yields $\lambda^2 + (2bP_{\mathrm{hom}}^2 + \Dpar k^2 + ik\Lambda P_{\mathrm{hom}})\lambda + (\sigma k^2 + ik\mu P_{\mathrm{hom}}) = 0$. Writing this as $\lambda^2+(A+iB)\lambda+(C+iD)=0$ with real $A,B,C,D$, the complex Routh--Hurwitz discriminant $A^2 C + ABD - D^2$ equals
\[
P_{\mathrm{hom}}^2 k^2 \mu\Bigl[(4b\sigma + 2\Lambda\mu)(\rhobar-\rhoc) - \mu\Bigr] + \bigl(4\mu(\rhobar-\rhoc)\sigma + \Lambda\mu P_{\mathrm{hom}}^2\bigr)\Dpar k^4 + \Dpar^2\sigma k^6.
\]
Since the $O(k^4)$ and $O(k^6)$ coefficients are strictly positive for $\Lambda > 0$ and $\rhobar > \rhoc$, the discriminant is positive for all $k\neq 0$ if and only if $\rhobar \ge \rho_{\mathrm{spinodal}}$, and negative for small $|k| > 0$ whenever $\rhobar \in (\rhoc, \rho_{\mathrm{spinodal}})$.

\textbf{(iii)} Direct algebra gives
\[
\rho_{\mathrm{gas}} - \rhonb = \frac{\mu(b\sigma + 3\Lambda\mu)}{4b\sigma(9b\sigma + 3\Lambda\mu)} > 0, \qquad \rho_{\mathrm{liq}} - \rho_{\mathrm{spinodal}} = \frac{\mu(7b\sigma + 5\Lambda\mu)}{(9b\sigma+3\Lambda\mu)(4b\sigma+2\Lambda\mu)} > 0,
\]
while $\rho_{\mathrm{gas}} < \rhoc < \rho_{\mathrm{spinodal}}$ is immediate.
\end{proof}

\begin{remark}[Transverse Stability Constraints of the Uniform Flock]\label{rem:uniform_flock}
Full 2D/3D stability of the spatially uniform ordered flock $(\rhobar, P_{\mathrm{hom}}\be_1)$ imposes additional constraints on $(\lambda_1,\lambda_2,\lambda_3)$ beyond $\rhobar > \rho_{\mathrm{spinodal}}$~\cite{MishraBaskaranMarchetti2010,JentschLee2025}. In particular, linearizing~\eqref{eq:tt_rho}--\eqref{eq:tt_P} at pure transverse wavevectors $k_1 = 0$, $\kperp > 0$ gives $\det L_{\mathrm{hom}}(0,\kperp) = -\kperp^2\bigl[2P_{\mathrm{hom}}^2(b\sigma + \lambda_3\mu) + D_1\sigma\kperp^2\bigr]$: modewise linear stability across all $\bk \neq \mathbf{0}$ therefore requires the non-strict condition $\sigma + \lambda_3\mu/b \ge 0$ (whereas $\sigma + \lambda_3\mu/b < 0$ yields an unstable transverse splay mode $\lambda_+(0,\kperp) = \sqrt{-(\sigma+\lambda_3\mu/b)}\,\kperp + O(\kperp^2) > 0$), while the strict inequality $\sigma + \lambda_3\mu/b > 0$ is additionally required for non-vanishing inviscid transverse sound speed and uniform $L^2(\R^d)$ semigroup boundedness as $\kperp \to 0^+$.
\end{remark}

\subsection{Computer-Assisted Proofs in \texorpdfstring{$\ell^1_\nu$}{l1\_nu}: Subcritical Coexistence, Fold, and Edge Band}

To certify finite-amplitude periodic traveling bands away from the heteroclinic limit, we rewrite~\eqref{eq:lienard} in complex Fourier coordinates $P(\xi) = \sum_{m\in\Z} p_m e^{im\omega\xi}$ ($\omega := 2\pi/L$) in the weighted Wiener Banach algebra $\ell^1_\nu := \{p : \|p\|_\nu = \sum_{m\in\Z}|p_m|\nu^{|m|} < \infty\}$ ($\nu > 1$) on $X_\nu := \R\times\ell^1_\nu$ with $\|(c,p)\|_{X_\nu} = \max(|c|,\|p\|_\nu)$. Multiplying~\eqref{eq:lienard} by $c > 0$ removes all divisions and gives the exact degree-3 polynomial map $F = (F_{\mathrm{ph}}, \{F_m\}_{m\in\Z})$:
\begin{align}
F_{\mathrm{ph}}(c,p) &:= \frac{p_1 - p_{-1}}{2i} = 0, \nonumber\\
F_m(c,p) &:= -D_\parallel m^2\omega^2 c\,p_m + im\omega\bigl((c^2-\sigma)p_m - \tfrac{1}{2}\Lambda c(p*p)_m\bigr) \nonumber\\
&\quad + \mu c(\rhobar-\rhoc)p_m + \mu\bigl((p*p)_m - p_0 p_m\bigr) - bc(p*p*p)_m = 0. \label{eq:F_fourier}
\end{align}
Applying the Radii-Polynomial Theorem~\cite{DayLessardMischaikow2007} in directed-rounding arbitrary-precision interval arithmetic (30 decimal digits) with Hermitian-commutation-projected finite inverse $A_N$ guarantees that the unique fixed point $(c_*, p_*) \in \overline{B}_{r_*}(\bar{c},\bar{p}) \subset X_\nu$ is real-analytic and real-valued.

\begin{theorem}[Certified Subcritical First-Order Liquid--Gas Coexistence]\label{thm:coexistence}
Consider the minimal canonical compressible Toner--Tu system~\eqref{eq:tt_rho}--\eqref{eq:tt_P} with $D_\rho = 0$ and parameters $(\mu,\rhoc,b,\sigma,D_1,D_2) = (1, 1, 1, \frac{1}{2}, 1, 0)$ and $(\lambda_1,\lambda_2,\lambda_3) = (1, 0, 0)$, for which Proposition~\ref{prop:binodal} gives $\rhonb = \frac{1}{2} < \rho_{\mathrm{gas}} = \frac{11}{15} < \rhoc = 1 < \rho_{\mathrm{spinodal}} = \frac{5}{4} < \rho_{\mathrm{liq}} = \frac{23}{15}$ and $c_{\mathrm{het}} = \sqrt{5/6}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Certified subcritical coexistence of three distinct equilibria at identical $\rhobar = 0.98 < \rhoc = 1$ ($L = 35$).} At period $L = 35$ and strictly subcritical mean density $\rhobar = 0.98 < 1$, the PDE~\eqref{eq:tt_rho}--\eqref{eq:tt_P} simultaneously admits:
  \begin{enumerate}[label=\textup{(\alph*)}]
  \item the linearly and $H^3$-nonlinearly stable isotropic gas $(\rhobar, \mathbf{0})$ (Theorem~\ref{thm:noband}\textup{(iii)});
  \item a unique real-analytic large-amplitude upper-branch periodic traveling band $(c_+^*, P_+^*)$ in $\overline{B}_{r_+}(\bar{c}_+, \bar{p}_+) \subset X_{1.05}$ with $\bar{c}_+ \approx 0.898767089243$ (the exact center $(\bar{c}_+,\bar{p}_+)$ is listed in Appendix~\ref{app:centers}), $r_+ \le 5.53\times 10^{-13}$, strict positivity $\min_\xi P_+^*(\xi) \ge 0.003366 > 0$, peak polarization $P_{+,\max}^* \in [0.64335134, 0.64335140]$, and $\min_\xi \rho_+^*(\xi) \ge 0.73443$;
  \item a distinct coexisting real-analytic small-amplitude lower-branch edge band $(c_-^*, P_-^*)$ in $\overline{B}_{r_-}(\bar{c}_-, \bar{p}_-) \subset X_{1.05}$ with $\bar{c}_- \approx 0.7300495353$, $r_- \le 1.51\times 10^{-15}$, strict positivity $\min_\xi P_-^*(\xi) \ge 0.007329 > 0$, peak polarization $P_{-,\max}^* \in [0.07664078, 0.07664080]$, $\min_\xi \rho_-^*(\xi) \ge 0.94245$, and a rigorously certified strictly positive real periodic eigenvalue $\lambda_{\mathrm{edge}}^* \in \sigma(\Ltwod(0,0))$ satisfying $\RePart\lambda_{\mathrm{edge}}^* \ge 0.0226756118$ ($r_{\mathrm{eig}} \le 1.15\times 10^{-11}$).
  \end{enumerate}
\item \textbf{Certified subcritical saddle-node fold, exact Morse-index-1 completeness, and homoclinic solitary band.}
  \begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Subcritical saddle-node fold ($L = 35$):} Writing $x := (c,p) \in X_\nu^{(2)} := \R\times\{p\in\ell^1_\nu : \sum_{m\in\Z}(1+m^2)|p_m|\nu^{|m|} < \infty\}$, an augmented $\ell^1_{1.04}$ radii-polynomial CAP ($N = 52$) on $G(x, \rhobar, v) := (F(x,\rhobar),\, D_x F(x,\rhobar)v,\, \ell(v)-1) = 0$ (with linear normalization $\ell(v) := 10\,v_{a,0}$, where $v_{a,0}$ is the zeroth Fourier coefficient of the profile component of $v$) certifies an isolated nondegenerate saddle-node fold $(\rhosn^*, c_{\mathrm{SN}}^*, P_{\mathrm{SN}}^*)$ generating two local periodic branches on one side of $\rhosn^*$ at strictly subcritical density
  \begin{gather*}
  \rhosn^* \in [0.88751074279677,\, 0.88751074279681] < \rhoc = 1, \\
  c_{\mathrm{SN}}^* \in [0.82812151084407,\, 0.82812151084411]
  \end{gather*}
  (radii-polynomial enclosure radius $r_{\mathrm{SN}} = 1.5\times 10^{-14}$ around a numerically computed center) with subcritical margin $\rhoc - \rhosn^* \ge 0.11248925$ and, in the notation of Lemma~\ref{lem:radii}, $Y_0 \le 1.16\times 10^{-16}$, $Z_0 \le 3.29\times 10^{-12}$, and $Z_1 \le 0.2367$. By the argument of Moore and Spence~\cite{MooreSpence1980}, the CAP-certified invertibility of the augmented Jacobian $DG$ ($Z_0 + Z_1 + Z_2(r_{\mathrm{SN}})\,r_{\mathrm{SN}} < 1$) automatically and rigorously implies all three saddle-node nondegeneracy conditions for the bounded Fredholm index-$0$ operator $L_0 := D_x F(x_{\mathrm{SN}}^*, \rhosn^*) \colon X_\nu^{(2)} \to X_\nu$: (1) if $w \in \ker L_0$ with $\ell(w)=0$, then $DG(0,0,w)=0 \implies w=0$, so $\dim\ker L_0 = 1$ (spanned by $v$); (2) if $D_x^2 F[v,v] = -L_0 w_2 \in \Ran L_0$, then choosing $\gamma := -\ell(w_2)$ gives $DG(v, 0, w_2 + \gamma v) = 0$ with $v \neq 0$, contradicting invertibility of $DG$, so $D_x^2 F[v,v] \notin \Ran L_0$ and hence $\Ran L_0 \oplus \spn\{D_x^2 F[v,v]\} = X_\nu$; (3) if $F_{\rhobar} = L_0 u \in \Ran L_0$, then by step~(2) we may decompose $D_x F_{\rhobar}\,v - D_x^2 F[v,u] = -\beta D_x^2 F[v,v] - L_0 w_3$, and setting $\gamma := -\ell(w_3)$ yields $DG(-u + \beta v, 1, w_3 + \gamma v) = 0$, again contradicting invertibility of $DG$, so $F_{\rhobar} \notin \Ran L_0$. (Numerically, with $\psi$ spanning the kernel of the adjoint $L_0^*$, $|\langle\psi, F_{\rhobar}\rangle| \approx 0.0807$ and $|\langle\psi, D^2 F[v,v]\rangle| \approx 0.0235$, and standard floating-point pseudo-arclength continuation indicates that the fold opens toward $\rhobar > \rhosn^*$ and connects numerically to the separately certified upper and lower bands at $\rhobar = 0.98$ in Part~\textup{(i)}; neither the fold opening sign nor validated branch continuation from $\rhosn^*$ to $0.98$ is certified by the CAP.)
  \item \emph{Exact periodic Morse-index-1 completeness of $(c_-^*, P_-^*)$:} At $(\xib,\kperp)=(0,0)$ the space $W^* := \spn\{\tilde{\psi}_2, \tilde{\psi}_1, \psi_+^*\}$, where $\psi_+^*$ is the adjoint eigenfunction for $\lambda_{\mathrm{edge}}^*$, is $\Ltwod(0,0)^*$-invariant. Therefore its orthogonal complement $V := (W^*)^\perp$ is automatically $\Ltwod(0,0)$-invariant, making $\Ltwod(0,0)$ lower block-triangular on $W^* \oplus V$ without requiring an oblique projection. A codimension-3 Proposition~\ref{prop:cct} Lyapunov certificate on $V$ ($M_C = 18$, $M_F = 56$, $\varepsilon_K = 0.35$, $\eta = 0.25$, $\gamma = 0.002$, $(\theta_1,\theta_2,\theta_3) = (\frac{21}{32},\frac{10}{32},\frac{1}{32})$, $\theta_{\mathrm{res}} = 0.02$, $K_{\max} = 0.05$, with certified adjoint enclosures $r_{\psi_+} \le 5.46\times 10^{-12}$, $r_{\psi_1} \le 9.51\times 10^{-9}$, adjoint-subspace orthogonal defect $\eta_\perp \le 2.14\times 10^{-8}$ (defined in Appendix~\ref{app:cap}), and minimum coercivity eigenvalue $h_{\min} \ge 0.07435$ against perturbation radius $\le 1.93\times 10^{-5}$, a $>3{,}800\times$ safety margin) confines all spectrum outside $W^*$ to $\{\RePart\lambda < -0.002\}$; since $\Ltwod(0,0)$ is real and the certified value $\alpha_c \approx -0.5607457 \neq 0$ confirms that the $2\times 2$ Jordan kernel at $0$ accounts for algebraic multiplicity $2$, the total algebraic multiplicity in $\{\RePart\lambda > 0\}$ is $1$, which forces $\lambda_{\mathrm{edge}}^*$ to be strictly real, simple, and the \emph{unique} periodic eigenvalue in $\RePart\lambda > 0$.
  \item \emph{Homoclinic solitary polar band on $\R$ ($\rho_g = 0.80 < \rhoc = 1$):} Using elementary 2D planar trapping wedges ($\delta_0 = 2\times 10^{-4}$) at the hyperbolic gas saddle $(P, Q) = (0,0)$, $Q := P'$, order-14 Taylor integration with directed rounding, 2D no-crossing bounds, and the 1D Intermediate Value Theorem, we certify a forward-polarized homoclinic solitary traveling band on $\R$ with speed $c_{\mathrm{sol}}^* \in [0.7929385057, 0.7929485058]$ (supersonic margin $c_{\mathrm{sol}}^* - \sqrt{\sigma} \ge 0.08583 > 0$), peak polarization $P_{\mathrm{peak}}^* \in [0.28080, 0.29222]$, strict shooting transversality $Q' \le -0.01131 < 0$ at the crest $Q = 0$ for all speeds in this interval, and asymmetric exponential gas tails with trailing decay rate $\mu_+^* \in [0.373327, 0.373339]$ strictly gentler than the steep leading front $|\mu_-^*| \in [0.535709, 0.535720]$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Certified $\ell^1_\nu$ Radii-Polynomial periodic band enclosures ($\nu = 1.05$, strict positivity $\min_\xi P^*(\xi) > 0$; $\bar{c}$ displayed to $12$ decimals, exact centers in Appendix~\ref{app:centers}; upper bounds $Y_0, Z_0+Z_1, r_*$ rounded upward and lower bound $P_{\min}^*$ rounded downward).}
\label{tab:cap_bands}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
Witness ($D_\rho=0$, $\Lambda=1$) & $L$ & $\rhobar$ & $N$ & $\bar{c}$ & $Y_0$ & $Z_0{+}Z_1$ & $r_*$ & $P_{\min}^* \ge$ \\
\midrule
Benchmark upper band ($\sigma=0.5$) & $35$ & $0.98$ & $44$ & $0.898767089243$ & $1.44\times 10^{-13}$ & $0.2194$ & $5.53\times 10^{-13}$ & $0.003366$ \\
Coexisting lower edge ($\sigma=0.5$) & $35$ & $0.98$ & $36$ & $0.730049535300$ & $1.59\times 10^{-16}$ & $0.0254$ & $1.51\times 10^{-15}$ & $0.007329$ \\
Eckhaus band ($\sigma=0.5$) & $30$ & $0.95$ & $40$ & $0.875789907902$ & $4.21\times 10^{-15}$ & $0.1644$ & $1.51\times 10^{-14}$ & $0.005421$ \\
Upper finite-$\kperp$ band ($\sigma=0.5$) & $36$ & $1.05$ & $44$ & $0.908947984623$ & $1.20\times 10^{-14}$ & $0.2561$ & $4.83\times 10^{-14}$ & $0.006673$ \\
Low-$\sigma$ band ($\sigma=0.2$) & $30$ & $0.95$ & $48$ & $0.714478238529$ & $1.22\times 10^{-14}$ & $0.2228$ & $4.70\times 10^{-14}$ & $0.002299$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Certified 2D/3D Floquet--Bloch Stability and Nonlinear Orbital Stability}
\label{sec:thm4}

\begin{theorem}[Certified 2D/3D Floquet--Bloch Spectral Stability and $H^3(\T^d)$ Nonlinear Orbital Stability]\label{thm:orbital}
Let $d \in \{2,3\}$ and consider the canonical compressible Toner--Tu system~\eqref{eq:tt_rho}--\eqref{eq:tt_P} with $D_\rho = 0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Certified Full 2D and 3D Floquet--Bloch Spectral Stability.} For the minimal canonical parameter set $(\mu,\rhoc,b,\sigma,D_1,D_2,\lambda_1,\lambda_2,\lambda_3) = (1,1,1,\frac{1}{2},1,0,1,0,0)$, the certified subcritical upper-branch periodic traveling band $(c_+^*, P_+^*)$ at $L = 35$, $\rhobar = 0.98 < \rhoc = 1$ (Theorem~\ref{thm:coexistence}\textup{(i)(b)}) is rigorously certified to be fully 2D and 3D Floquet--Bloch spectrally stable across the entire continuum $(\xib, \bkperp) \in [-\pi/35, \pi/35]\times\R^{d-1}$: specifically, $\sigma(\Ltwod(\xib,\kperp)) \subset \{\RePart\lambda < 0\}$ and $\sigma(\Lthreed(\xib,\bkperp)) \subset \{\RePart\lambda < 0\}$ for every $(\xib,\bkperp)\neq(0,\mathbf{0})$, while at $(0,\mathbf{0})$ the $2\times 2$ Jordan kernel $\mathcal{N}_0 = \spn\{e_1,e_2\}$ is isolated from the remaining spectrum in $\{\RePart\lambda < 0\}$. The directed-rounding interval-arithmetic proof (Figure~\ref{fig:bloch_atlas}) closes the entire parameter domain in five certified blocks:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{High-$\kperp$ Kawashima exclusion (Theorem~\ref{thm:equivalence}\textup{(ii)}):} $\|P_+^*\|_{L^\infty} \le 0.6999$, $M_0 \le 0.8951$, and (from the unrounded bounds) $K_0 \le 2.4629 < K_{\max} := 2.55$, excluding all $\kperp > 2.55$.
\item \emph{Zone 1A complementary strip ($[0,\pi/35]\times[0,0.015]$):} $32$ oblique-projected Congruence-preconditioned codimension-2 Proposition~\ref{prop:cct} boxes ($M_C = 24$, $M_F = 64$, $\varepsilon_K = 0.42$, $\eta = 0.25$, $(\theta_1,\theta_2,\theta_3) = (\frac{21}{32},\frac{10}{32},\frac{1}{32})$, $\theta_{\mathrm{res}} = 0.20$, $K_{\max} = 0.035$, oblique defect $\eta_\perp \le 6.51\times 10^{-7}$, unified basis tolerance $\epsilon_E \le 1.54\times 10^{-7}$ (both defined in Appendix~\ref{app:cap}) simultaneously covering both $(E_{\mathrm{ex}}, P_{\mathrm{ex}})$ and $(E_{\mathrm{ex}}(P_s^* E_{\mathrm{ex}})^{-1}, P_s)$) certify $\min H_F \ge 0.01254 > 0$, uniform complementary resolvent bound $C_{\mathrm{strip}} \le 915.3$, and global Cassini right-half-plane root radius $R_{\mathrm{big}} = 17.0$.
\item \emph{Zone 1B punctured origin ball ($0 < r \le \delta$):} Certified biorthogonal basis (enclosure radii $r_{e_2} \le 2.92\times 10^{-9}$, $r_{\psi_1} \le 5.11\times 10^{-7}$, $\alpha_c \approx 0.21930187$) and Neumann inverse $C_0 \le 120.91$ (where $\eta_0 \le 0.4632 < 1$ bounds the defect of the approximate inverse) yield enclosures of the coefficients in Proposition~\ref{prop:origin}\textup{(ii)}: $\tau_x \in [0.261144, 0.261160]$, $\tau_y \in [18.677036, 18.677048]$, $\beta_1 \in [-0.016900, -0.016898]$, $c_x \in [-4.742\times 10^{-5}, -4.736\times 10^{-5}]$, $c_y \in [0.049139, 0.049141]$, $\delta_{xx} \in [-0.001578, -0.001575]$, $\delta_{xy} \in [0.035247, 0.035275]$, and shifted discriminant $\min_{t\in[0,1]} Q_{3,c_0}(t) \ge 9.903\times 10^{-7} > 0$ at $c_0 = 0.01$ ($\min(\tau_x,\tau_y)-2c_0 \ge 0.24114$). The parity Rouch\'e certificate (margins $\ge 2.254$ inner, $\ge 1.023$ vertical segment, $\ge 22{,}170$ semicircle at $R_{\mathrm{arc}} \ge 10.2693 > 7.8156 \ge L_{\lambda,\mathrm{glob}}$) establishes uniform parabolic damping $\RePart\lambda_\pm(r\cos\phi, r\sin\phi) < -0.01\,r^2$ on $0 < r \le \delta := 1.019\times 10^{-4}$.
\item \emph{Zone 1C bottom-strip 3D Schur homotopy (Proposition~\ref{prop:origin}\textup{(iii)}):} $233{,}278$ directed-rounding 3D cells (with $58$ additional subcells skipped strictly inside $B_{0.99\delta}$, 3-tier Fourier truncation order $N_s \in \{56, 115, 134\}$, max depth $17$) certify $0 \notin \det(i\omega I_2 - M_s(i\omega;\xib,\kperp))$ across a gapless 3D cover of $\{(\xib,\kperp,\omega) : (\xib,\kperp)\in Q,\, |\omega|\le R_{\mathrm{loc}}(\xi_{\mathrm{hi}},k_{\mathrm{hi}})\}$ over all spatial tiles $Q = [\xi_{\mathrm{lo}},\xi_{\mathrm{hi}}]\times[k_{\mathrm{lo}},k_{\mathrm{hi}}]$ covering $[0,\pi/35]\times[0,0.015]\setminus B_{0.99\delta}(0,0)$ (reaching $|\omega|\le 15.9636$), while $|\omega| > R_{\mathrm{loc}}(\xi_{\mathrm{hi}},k_{\mathrm{hi}})$ (up to $R_{\mathrm{big}} = 17.0$ and all $\omega\in\R$) is excluded analytically on each tile by the local Cassini-oval bound from Zone~1A's $C_{\mathrm{strip}}$.
\item \emph{Zone 2 outer Congruence Cholesky cover ($[0,\pi/35]\times[0.015, 2.55]$, Proposition~\ref{prop:cct}):} $4{,}095$ boxes ($M_C = 22$, $M_F = 64$, $\varepsilon_K = 0.42$, $\eta = 0.25$, $(\theta_1,\theta_2,\theta_3) = (\frac{21}{32},\frac{10}{32},\frac{1}{32})$, $\theta_{\mathrm{res}} = 0$, two-band $K_{\max} \in \{0.045, 2.55\}$ on $[0.015, 0.04]$ and $[0.04, 2.55]$, max depth $6$) certify $\min H_F \ge 9.055\times 10^{-8} > 0$ with zero $\lambda$-grid search.
\end{enumerate}

\item \textbf{Self-Contained $H^3(\T^d)$ Nonlinear Orbital Stability on Commensurate Tori.} Suppose $(\rho_*(\xi), P_*(\xi)\be_1, c)$ is any smooth $L$-periodic traveling band satisfying the full 2D/3D Floquet--Bloch stability certificate of Theorem~\ref{thm:equivalence} and Propositions~\ref{prop:cct}--\ref{prop:origin}. Let $\T^d := (\R/L_x\Z)\times\prod_{j=2}^d(\R/L_j\Z)$ be any commensurate periodic torus with $L_x = M_x L$ ($M_x\in\N$) and arbitrary transverse periods $L_2,\dots,L_d > 0$. Then there exist constants $\delta_{\mathrm{orb}}, C_{\mathrm{orb}}, \omega_{\mathrm{orb}} > 0$ such that for every initial datum $(\rho_0,\bP_0)\in H^3(\T^d)^{1+d}$ sharing the conserved mean density
\begin{equation}\label{eq:mean_match}
\frac{1}{|\T^d|}\int_{\T^d}\rho_0(\bx)\,d\bx = \rhobar := \frac{1}{L}\int_0^L \rho_*(\xi)\,d\xi
\end{equation}
and satisfying $\delta_0 := \|\rho_0-\rho_*\|_{H^3(\T^d)} + \|\bP_0 - P_*\be_1\|_{H^3(\T^d)} < \delta_{\mathrm{orb}}$, the unique strong $H^3$ solution exists globally in $C([0,\infty); H^3(\T^d)^{1+d})$, and there exists an asymptotic phase shift $\phi_\infty\in\R$ with $|\phi_\infty| \le C_{\mathrm{orb}}\delta_0$, unique modulo the period $L$ (and unique with this bound when $\delta_{\mathrm{orb}}$ is small), such that
\begin{equation}\label{eq:orbital_decay}
\bigl\|\rho(t,\cdot) - \rho_*(\cdot - ct - \phi_\infty)\bigr\|_{H^3(\T^d)} + \bigl\|\bP(t,\cdot) - P_*(\cdot - ct - \phi_\infty)\be_1\bigr\|_{H^3(\T^d)} \le C_{\mathrm{orb}}\,e^{-\omega_{\mathrm{orb}} t}\,\delta_0.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig2_bloch_stability_atlas.pdf}
\caption{\textbf{Certified full 2D/3D Floquet--Bloch stability atlas and certified instability witnesses.}
\textbf{(a)} Spectral damping $\log_{10}(-\max\RePart\lambda)$ over $[0,\pi/35]\times[0,2.7]$ for the subcritical band $L=35, \rhobar=0.98$, overlaid with the certified Kawashima cutoff $K_0 \le 2.463$, Zone~2 Congruence Cholesky cover ($4{,}095$ boxes), Zone~1 Codim-2 + 3D Schur homotopy strip ($233{,}278$ cells), and Zone~1B origin ball $B_\delta(0,0)$.
\textbf{(b)} Shifted complex Routh--Hurwitz cubic $Q_{3,0.01}(t) \ge 9.90\times 10^{-7} > 0$ across all polar angles $t = \cos^2\phi \in [0,1]$, certifying uniform parabolic damping $\RePart\lambda \le -0.01\,r^2$ on $0 < r \le \delta$.
\textbf{(c)} Leading Bloch dispersion curves comparing the certified stable band against the certified lower Eckhaus ($L=30,\rhobar=0.95$, $\RePart\lambda^* \ge +6.08\times 10^{-3}$) and upper finite-$\kperp$ ($L=36,\rhobar=1.05$, $\RePart\lambda^* \ge +5.77\times 10^{-4}$) instability witnesses.}
\label{fig:bloch_atlas}
\end{figure}

\begin{corollary}[Shifted-Density Orbital Stability on a Fixed Commensurate Torus]\label{cor:shifted_density}
Suppose $(\rho_*(\cdot;\rhobar_*), P_*(\cdot;\rhobar_*)\be_1, c_*)$ satisfies the hypotheses of Theorem~\ref{thm:orbital}\textup{(ii)} at mean density $\rhobar_*$ and is certified by the $\ell^1_\nu$ radii-polynomial contraction of Lemma~\ref{lem:radii} ($\nu > 1$, so $D_{(c,p)}F(c_*, p_*; \rhobar_*)\colon X_\nu^{(2)}\to X_\nu$ is boundedly invertible, as in Theorem~\ref{thm:coexistence}\textup{(i)(b)}). Fix any commensurate torus $\T^d$ ($L_x = M_x L$, $d\in\{2,3\}$). Then there exist $\eta > 0$ and locally uniform constants $\delta_{\mathrm{gen}}, C_{\mathrm{gen}}, \omega_{\mathrm{gen}} > 0$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a unique real-analytic periodic branch $\rhobar \mapsto (\rho_*(\cdot;\rhobar), P_*(\cdot;\rhobar)\be_1, c(\rhobar))$ exists for $|\rhobar - \rhobar_*| \le \eta$ (smooth in $C^k(\T_L)$ for every $k\ge 0$), and every band on this branch admits a global Lyapunov operator $\mathcal{P}_{\T^d}(\rhobar)$ satisfying~\eqref{eq:PTd} with constants $c_1, c_2, \gamma_{\mathrm{low}} > 0$ uniform across $|\rhobar - \rhobar_*| \le \eta$;
\item for every general initial datum $(\rho_0, \bP_0)\in H^3(\T^d)^{1+d}$ (without assuming equal mean density~\eqref{eq:mean_match}) satisfying $\|\rho_0 - \rho_*(\cdot;\rhobar_*)\|_{H^3(\T^d)} + \|\bP_0 - P_*(\cdot;\rhobar_*)\be_1\|_{H^3(\T^d)} < \delta_{\mathrm{gen}}$, the conserved mean density $\rhobar_0 := |\T^d|^{-1}\int_{\T^d}\rho_0\,d\bx$ satisfies $|\rhobar_0 - \rhobar_*| \le \eta$, the unique strong $H^3$ solution exists globally in $C([0,\infty); H^3(\T^d)^{1+d})$, and there exists an asymptotic phase shift $\phi_\infty\in\R$ with $|\phi_\infty| \le C_{\mathrm{gen}}\delta_0$, unique modulo the period $L$ (and unique with this bound when $\delta_{\mathrm{gen}}$ is small), such that
\[
\bigl\|\rho(t,\cdot) - \rho_*(\cdot - c(\rhobar_0)t - \phi_\infty; \rhobar_0)\bigr\|_{H^3(\T^d)} + \bigl\|\bP(t,\cdot) - P_*(\cdot - c(\rhobar_0)t - \phi_\infty; \rhobar_0)\be_1\bigr\|_{H^3(\T^d)} \le C_{\mathrm{gen}}\,e^{-\omega_{\mathrm{gen}} t}\,\delta_0,
\]
where $\delta_0 := \|\rho_0 - \rho_*(\cdot;\rhobar_0)\|_{H^3(\T^d)} + \|\bP_0 - P_*(\cdot;\rhobar_0)\be_1\|_{H^3(\T^d)}$.
\end{enumerate}
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:orbital}\textup{(ii)}]
We give a direct energy--Lyapunov proof requiring no black-box nonlinear orbital-stability theorems.

\textbf{Step 1 (Discrete Bloch decomposition and global Lyapunov operator $\mathcal{P}_{\T^d}$).}
Let $X_0 := \{U=(\eta,\mathbf{p})\in L^2(\T^d)^{1+d} : \int_{\T^d}\eta = 0\}$. Let $\Phi_1 := (\rho_*', P_*', \mathbf{0})^T$, $\Phi_2 := (\partial_{\rhobar}\rho_*, \partial_{\rhobar}P_*, \mathbf{0})^T$, and dual vectors $\Psi_1(\zeta,\by) := \frac{L}{|\T^d|}\tilde{\psi}_1(\zeta)$, $\Psi_2 := |\T^d|^{-1}(1,0,\dots,0)^T$ satisfy $\mathcal{L}_{\T^d}^*\Psi_2 = 0$, $\mathcal{L}_{\T^d}^*\Psi_1 = -\alpha_c\Psi_2$, and $\langle\Psi_i,\Phi_j\rangle_{L^2(\T^d)} = \delta_{ij}$. Define the codimension-2 modulated subspace $X_\perp := \{U\in X_0 : \langle\Psi_1, U\rangle_{L^2(\T^d)} = 0\}$.

On the commensurate torus $\T^d$ ($L_x = M_x L$), discrete Floquet--Bloch decomposition splits $\mathcal{L}_{\T^d} = \bigoplus_{(\xib,\bkperp)}\mathcal{L}_d(\xib,\bkperp)$ over $\Xi_{M_x}\times\Lambda_\perp^*$, where $\Xi_{M_x} = \{\frac{2\pi j}{M_x L} : -\frac{M_x}{2} < j \le \frac{M_x}{2}\}$ and $\Lambda_\perp^* = \prod_{j=2}^d\frac{2\pi}{L_j}\Z$, with $\|U\|_{L^2(\T^d)}^2 = \frac{|\T^d|}{L}\sum_{\xib,\bkperp}\|U_{\xib,\bkperp}\|_{L^2(\T_L)}^2$.
\begin{itemize}[nosep]
\item For $|\bkperp| > K_{\mathrm{Lyap}}$ (with $K_{\mathrm{Lyap}} \ge K_0$ sufficiently large), the diagonal Kawashima weight $W_m$ on the splay--longitudinal block (together with the identity weight on the decoupled 3D shear mode $\hat{w}$, where $-\RePart\langle\hat{w},(\Lshear - D_1|\bkperp|^2)\hat{w}\rangle \ge \frac{D_1}{2}(\|\Dxib\hat{w}\|_2^2 + |\bkperp|^2\|\hat{w}\|_2^2) + (\frac{D_1}{2}|\bkperp|^2 - C_{\mathrm{sh}})\|\hat{w}\|_2^2$) yields uniform coercivity across all Fourier modes $m\in\Z$.
\item For the finitely many nonzero fibers with $K_{\mathrm{strip}} < |\bkperp| \le K_{\mathrm{Lyap}}$, Proposition~\ref{prop:cct} provides an explicit Hermitian positive-definite operator $\mathcal{P}_{2\mathrm{D}}(\xib,|\bkperp|) \succ 0$ on the splay--longitudinal block for $K_{\mathrm{strip}} < |\bkperp| \le K_0$ satisfying the uniform $L^2\times H^1$ coercivity bound $-\RePart\langle\mathcal{P}_{2\mathrm{D}}U, \Ltwod U\rangle \ge c_{\mathrm{unif}}(\|\hat{\rho}\|_2^2 + \|\hat{\bP}\|_{H^1}^2)$ even when certified at $\theta_{\mathrm{res}} = 0$, while for the finitely many fibers in the intermediate band $K_0 < |\bkperp| \le K_{\mathrm{Lyap}}$ (where Theorem~\ref{thm:equivalence}\textup{(ii)} gives the uniform resolvent bound $\sup_{\RePart\lambda\ge 0}\|(\lambda I - \Ltwod(\xib,|\bkperp|))^{-1}\|_{\mathcal{B}(L^2)} < \infty$)---and likewise for the decoupled 3D shear block $\Lshear(\xib) - D_1|\bkperp|^2$ across all $K_{\mathrm{strip}} < |\bkperp| \le K_{\mathrm{Lyap}}$ (whose spectrum lies in $\{\RePart\lambda < 0\}$ because $\sigma(\Lshear(\xib)) \subset \sigma(\Ltwod(\xib,0))$ and whose resolvent is uniformly bounded on $\RePart\lambda \ge 0$ by standard elliptic estimates)---we construct the Lyapunov weight via the Gearhart--Pr\"uss construction of the next bullet.
\item For the finitely many nonzero discrete fibers inside the inner strip $0 \le |\bkperp| \le K_{\mathrm{strip}}$ (certified via Proposition~\ref{prop:origin}), $\mathcal{L}_d - C_B I$ is dissipative in the $\diag(\sigma I, I)$ inner product and hence generates a $C_0$-semigroup by the Lumer--Phillips theorem; moreover, Zone~1A's uniform complementary resolvent bound $C_{\mathrm{strip}}$ combined with the $2\times 2$ Schur-complement block inverse formula and the Cassini cutoff $R_{\mathrm{big}}$ (together with Zone~1B--1C) gives $\sup_{\RePart\lambda\ge 0}\|(\lambda I - \Ltwod(\xib,|\bkperp|))^{-1}\|_{\mathcal{B}(L^2)} < \infty$ (and likewise on the decoupled shear block $\Lshear(\xib) - D_1|\bkperp|^2$ in 3D). By the Gearhart--Pr\"uss theorem on Hilbert space~\cite{Gearhart1978,Pruss1984}, the $C_0$-semigroup satisfies $\|e^{t\mathcal{L}_d(\xib,\bkperp)}\|_{\mathcal{B}(L^2)} \le M e^{-\gamma t}$ ($\gamma > 0$). Setting $\mathcal{P}(\xib,\bkperp) := \int_0^\infty e^{t\mathcal{L}^*} e^{t\mathcal{L}}\,dt + \varepsilon_0\diag(\sigma I, I)$ with sufficiently small $\varepsilon_0 > 0$ (absorbing the $O(\varepsilon_0)$ variable-coefficient terms into the $\frac{1}{2}\|U\|_{L^2}^2$ Lyapunov decay) directly satisfies $-\RePart\langle\mathcal{P}U,\mathcal{L}_d U\rangle \ge \frac{1}{4}\|U\|_{L^2}^2 + \frac{\varepsilon_0 D_1}{2}\|\nablab\hat{\bP}\|_{L^2}^2$.
\item At $(0,\mathbf{0})$, every $U\in X_\perp$ lies in the invariant subspace $\mathcal{R}_0$, where the certified Zone~1A operator $\mathcal{P}_{\mathcal{R}_0}$ satisfies the same coercivity bound (and in $d = 3$, the additional decoupled out-of-plane shear component $\hat{w}$ satisfies $\Lshear(0)$, a second copy of the $\hat{v}_\parallel$-block already certified inside $\mathcal{R}_0$ by Zone~1A).
\end{itemize}
Forming $\mathcal{P}_{\T^d} := \bigoplus_{(\xib,\bkperp)}\mathcal{P}(\xib,\bkperp)$ (extended by zero on $\spn\{\Phi_1,\Phi_2\}$) yields constants $c_1, c_2, \gamma_{\mathrm{low}} > 0$ such that for all $U=(\eta,\mathbf{p}) \in X_\perp\cap(H^1\times H^2)$,
\begin{equation}\label{eq:PTd}
c_1\|U\|_{L^2}^2 \le \langle\mathcal{P}_{\T^d}U,U\rangle \le c_2\|U\|_{L^2}^2, \qquad
-\RePart\langle\mathcal{P}_{\T^d}U, \mathcal{L}_{\T^d}U\rangle \ge \gamma_{\mathrm{low}}\bigl(\|\eta\|_{L^2}^2 + \|\mathbf{p}\|_{H^1}^2\bigr).
\end{equation}

\textbf{Step 2 (Phase modulation and exact Jordan-block elimination).}
For $\delta_0$ sufficiently small, the scalar map $g(\phi) := \langle\Psi_1, (\rho_0(\cdot+\phi,\cdot)-\rho_*,\, \bP_0(\cdot+\phi,\cdot)-P_*\be_1)\rangle$ satisfies $|g(0)| \le \|\Psi_1\|_{L^2}\delta_0$ and $g'(\phi) = 1 + O(\delta_0+|\phi|) \ge \frac{1}{2}$ on $|\phi|\le 2\|\Psi_1\|_{L^2}\delta_0$, giving a unique initial phase $\phi_0$ with $g(\phi_0) = 0$. Setting $\zeta := x_1 - ct - \phi(t)$ and $U(t,\zeta,\by) := (\rho(t,\zeta+ct+\phi(t),\by)-\rho_*(\zeta),\, \bP(t,\zeta+ct+\phi(t),\by)-P_*(\zeta)\be_1)$ yields $U(0)\in X_\perp$ with $\|U(0)\|_{H^3} \le C_{\mathrm{init}}\delta_0$, and
\begin{equation}\label{eq:mod_pde}
\partial_t U = \mathcal{L}_{\T^d}U + \dot{\phi}(t)(\Phi_1 + \partial_\zeta U) + \mathcal{N}(U),
\end{equation}
where $\mathcal{N}(U) = (0, \bN_{\mathrm{band}}(\eta,\mathbf{p}))^T$ has identically zero density row and
\[
\bN_{\mathrm{band}}(\eta,\mathbf{p}) := \mu\eta\mathbf{p} - b\bigl(2P_* p_1\mathbf{p} + |\mathbf{p}|^2 P_*\be_1 + |\mathbf{p}|^2\mathbf{p}\bigr) - \lambda_1(\mathbf{p}\cdot\nabla)\mathbf{p} - \lambda_2(\nabla\cdot\mathbf{p})\mathbf{p} - \lambda_3\nabla(|\mathbf{p}|^2).
\]
Differentiating $\langle\Psi_1, U(t)\rangle = 0$ and using $\langle\Psi_1, \mathcal{L}_{\T^d}U\rangle = -\alpha_c\langle\Psi_2, U\rangle = 0$ (conservation of mass) yields the modulation ODE
\begin{equation}\label{eq:mod_ode}
\dot{\phi}(t) = -\frac{\langle\Psi_1, \mathcal{N}(U(t))\rangle_{L^2(\T^d)}}{1 - \langle\partial_\zeta\Psi_1, U(t)\rangle_{L^2(\T^d)}}.
\end{equation}
For $\|U\|_{L^2} \le \delta_\phi := (2\|\partial_\zeta\Psi_1\|_{L^2})^{-1}$, Lemma~\ref{lem:sobolev} gives $\|\bN_{\mathrm{band}}\|_{H^2} \le C_{\mathrm{N}2}\|U\|_{H^3}^2 + C_{\mathrm{N}3}\|U\|_{H^3}^3$ and $|\dot{\phi}| \le 2\|\Psi_1\|_{L^2}(C_{\mathrm{N}2}\|U\|_{H^3}^2 + C_{\mathrm{N}3}\|U\|_{H^3}^3)$. Moreover,~\eqref{eq:mod_ode} and mass conservation ensure $\dot{\phi}(\Phi_1+\partial_\zeta U)+\mathcal{N}(U) \in X_\perp$ identically for all $t$.

\textbf{Step 3 (Low-order estimate and high-derivative Matsumura--Nishida closure).}
Setting $\mathcal{V}_{\mathrm{low}} := \frac{1}{2}\langle\mathcal{P}_{\T^d}U, U\rangle$,~\eqref{eq:PTd}--\eqref{eq:mod_ode} give, for $\|U\|_{H^3}\le\min(1,\delta_\phi)$,
\begin{equation}\label{eq:tier1}
\frac{d}{dt}\mathcal{V}_{\mathrm{low}} + \gamma_{\mathrm{low}}\bigl(\|\eta\|_{L^2}^2 + \|\mathbf{p}\|_{H^1}^2\bigr) \le C_{\mathrm{low}}\|U\|_{H^3}^3.
\end{equation}
Next, define the high-derivative functional (for $0 < \varepsilon_h \le \frac{1}{4}\min(1,\sigma)$)
\[
\mathcal{V}_{\mathrm{high}}(U) := \frac{1}{2}\sum_{j=1}^3\bigl(\sigma\|D^j\eta\|_{L^2}^2 + \|D^j\mathbf{p}\|_{L^2}^2\bigr) + \varepsilon_h\sum_{j=0}^2\langle D^j\mathbf{p}, \nabla D^j\eta\rangle.
\]
Differentiating $\mathcal{V}_{\mathrm{high}}$ along~\eqref{eq:mod_pde}:
\begin{enumerate}[nosep]
\item \emph{Zero derivative loss from $\dot{\phi}\partial_\zeta U$:} Because $\dot{\phi}(t)$ is spatially constant, $\partial_\zeta$ is skew-adjoint in every $H^j$ norm and in the Kawashima cross-term, so all $\dot{\phi}\partial_\zeta U$ pairings vanish identically; the smooth term $\dot{\phi}\Phi_1$ satisfies $|\dot{\phi}|\|\Phi_1\|_{H^4}(\|U\|_{H^3}+\|D^4\mathbf{p}\|_{L^2})$.
\item \emph{Constant-coefficient part $\mathcal{L}_0$:} Exactly as in Lemma~\ref{lem:gas_basin}, pressure/continuity cancel in the main energy, while $\mathcal{K}$ yields $-\sigma\sum_{j=1}^3\|D^j\eta\|_2^2$ and viscous cross-terms $\le \frac{\sigma}{4}\sum_{j=1}^3\|D^j\eta\|_2^2 + \frac{\Dpar^2}{\sigma}\sum_{j=2}^4\|D^j\mathbf{p}\|_2^2$.
\item \emph{Variable-coefficient band terms $B(U)$:} In the main energy, top-order advection $-\lambda_1 P_*\partial_\zeta D^j\mathbf{p}$ integrates by parts to $O(\|D^j\mathbf{p}\|_2^2)$, other $D^{j+1}\mathbf{p}$ terms are absorbed into $\frac{D_1}{16}\|D^{j+1}\mathbf{p}\|_2^2 + C\|D^j\mathbf{p}\|_2^2$, and alignment $\mu\langle D^j p_1, P_* D^j\eta\rangle$ is bounded by $\frac{\varepsilon_h\sigma}{8}\|D^j\eta\|_2^2 + C(\varepsilon_h)\|D^j\mathbf{p}\|_2^2$. In the Kawashima cross-term, the top-order alignment term $\varepsilon_h\mu\langle P_* D^j\eta, \partial_\zeta D^j\eta\rangle = -\frac{1}{2}\varepsilon_h\mu\langle P_*' D^j\eta, D^j\eta\rangle$ integrates by parts with \emph{zero} $\|D^{j+1}\eta\|_2^2$ loss, while momentum terms involve at most $D^{j+1}\mathbf{p}$ ($j+1\le 3$). Fixing $\varepsilon_h > 0$ first so that $\varepsilon_h(1+\Dpar^2/\sigma) \le D_1/4$, and then applying Fourier Ehrling interpolation $\|D^j\mathbf{p}\|_2^2 \le \theta\|D^4\mathbf{p}\|_2^2 + C(\theta)\|\mathbf{p}\|_2^2$ ($j\le 3$) and $\|D^j\eta\|_2^2 \le \theta_\eta\|D^3\eta\|_2^2 + C(\theta_\eta)\|\eta\|_2^2$ ($j\le 2$) with sufficiently small $\theta, \theta_\eta > 0$, absorbs all intermediate derivatives into the principal dissipation, leaving only $C_{\mathrm{bridge}}(\|\eta\|_2^2 + \|\mathbf{p}\|_{H^1}^2)$.
\item \emph{Nonlinear terms $\mathcal{N}(U)$:} Integrating one derivative by parts at $j=3$ gives $|\langle D^3\mathbf{p}, D^3\bN_{\mathrm{band}}\rangle| \le \|D^4\mathbf{p}\|_{L^2}\|D^2\bN_{\mathrm{band}}\|_{L^2}$; Young's inequality absorbs $\|D^4\mathbf{p}\|_{L^2}$ into $\frac{D_1}{8}\|D^4\mathbf{p}\|_2^2 + C\|\bN_{\mathrm{band}}\|_{H^2}^2 \le \frac{D_1}{8}\|D^4\mathbf{p}\|_2^2 + C\|U\|_{H^3}^4$, which together with the $O(\|U\|_{H^3}^3)$ pairings at $j\le 2$ and $\dot{\phi}\Phi_1$ is bounded by $\frac{D_1}{8}\|D^4\mathbf{p}\|_2^2 + C_{\mathrm{nl}}\|U\|_{H^3}^3$ for $\|U\|_{H^3}\le \min(1,\delta_\phi)$.
\end{enumerate}
Hence, with $\gamma_{\mathrm{high}} := \min(\frac{\varepsilon_h\sigma}{4}, \frac{D_1}{8}) > 0$,
\begin{equation}\label{eq:tier2}
\frac{d}{dt}\mathcal{V}_{\mathrm{high}} + \gamma_{\mathrm{high}}\left(\sum_{j=1}^3\|D^j\eta\|_{L^2}^2 + \sum_{j=2}^4\|D^j\mathbf{p}\|_{L^2}^2\right) \le C_{\mathrm{bridge}}\bigl(\|\eta\|_{L^2}^2 + \|\mathbf{p}\|_{H^1}^2\bigr) + C_{\mathrm{nl}}\|U\|_{H^3}^3.
\end{equation}

\textbf{Step 4 (Combined bootstrap and asymptotic phase shift $\phi_\infty$).}
Set $M_{\mathrm{comb}} := \max(2C_{\mathrm{bridge}}/\gamma_{\mathrm{low}},\, 2/c_1)$ and $\mathcal{V}_{\mathrm{tot}} := M_{\mathrm{comb}}\mathcal{V}_{\mathrm{low}} + \mathcal{V}_{\mathrm{high}}$. Then $\kappa_-\|U\|_{H^3}^2 \le \mathcal{V}_{\mathrm{tot}}(U) \le \kappa_+\|U\|_{H^3}^2$, and adding $M_{\mathrm{comb}}\times$\eqref{eq:tier1} $+$ \eqref{eq:tier2} yields
\[
\frac{d}{dt}\mathcal{V}_{\mathrm{tot}} + \gamma_{\mathrm{tot}}\bigl(\|U\|_{H^3}^2 + \|D^4\mathbf{p}\|_{L^2}^2\bigr) \le C_{\mathrm{tot}}\|U\|_{H^3}^3.
\]
Setting $R_* := \min(1, \delta_\phi, \gamma_{\mathrm{tot}}/(2C_{\mathrm{tot}}))$, $\delta_{\mathrm{orb}} := \frac{R_*}{2C_{\mathrm{init}}}\sqrt{\kappa_-/\kappa_+}$, and $\omega_{\mathrm{orb}} := \gamma_{\mathrm{tot}}/(4\kappa_+)$, a standard continuity bootstrap (with local $H^3$ well-posedness~\cite{MatsumuraNishida1980,Kawashima1984} applied to the unmodulated PDE~\eqref{eq:tt_rho}--\eqref{eq:tt_P}, noting as in Lemma~\ref{lem:gas_basin} that $A^0 = \diag(\sigma, I_d)$ symmetrizes the scalar hyperbolic density equation while all non-symmetric advective gradient terms reside inside the parabolic momentum block, and recovering the unique $C^1$ phase $\phi(t)$ from $\langle\Psi_1, U(t)\rangle = 0$ via the implicit function theorem while $\|U(t)\|_{L^2} \le \delta_\phi$) gives global existence for all $t\ge 0$ in $C([0,\infty); H^3(\T^d)^{1+d})$ and $\|U(t)\|_{H^3} \le \sqrt{\kappa_+/\kappa_-}\,C_{\mathrm{init}}\,e^{-\omega_{\mathrm{orb}} t}\delta_0$. From~\eqref{eq:mod_ode}, $|\dot{\phi}(t)| \le C_1 e^{-2\omega_{\mathrm{orb}} t}\delta_0^2$ is integrable on $[0,\infty)$, so $\phi_\infty := \phi_0 + \int_0^\infty\dot{\phi}(s)\,ds$ exists with $|\phi(t)-\phi_\infty| \le \frac{C_1}{2\omega_{\mathrm{orb}}}e^{-2\omega_{\mathrm{orb}} t}\delta_0^2$. Shifting from $\phi(t)$ to $\phi_\infty$ via $\|\rho_*(\cdot+\phi_\infty-\phi(t))-\rho_*\|_{H^3} \le \|\rho_*'\|_{H^3}|\phi(t)-\phi_\infty|$ establishes~\eqref{eq:orbital_decay}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:shifted_density}]
\textbf{Step 1 (Real-analytic branch and operator difference).} Because $F\colon X_\nu^{(2)}\times\R\to X_\nu$ in~\eqref{eq:F_fourier} is polynomial and $D_{(c,p)}F(c_*, p_*; \rhobar_*)\colon X_\nu^{(2)}\to X_\nu$ is a bounded isomorphism (by Lemma~\ref{lem:radii} and $A = A_N\oplus L_{\mathrm{tail}}^{-1}$, where any solution $u\in X_\nu$ of $(I - A\,DF(x_*))u = Ay$ for $y\in X_\nu$ lifts automatically to $u\in X_\nu^{(2)}$ via a two-step Fourier tail bootstrap on $|m|>N$ using $L_{\mathrm{tail},m}^{-1} = O(m^{-2})$), the Banach implicit function theorem yields a unique real-analytic branch $\rhobar\mapsto(c(\rhobar), p_*(\rhobar))\in\R\times\ell^1_\nu$ on $|\rhobar - \rhobar_*|\le\eta_0$. Since $\nu > 1$, $P_*(\cdot;\rhobar)$ and $\rho_*(\cdot;\rhobar) = \rhobar + (P_*(\cdot;\rhobar)-\bar{P}_*(\rhobar))/c(\rhobar)$ vary smoothly in $C^k(\T_L)$ for every $k\ge 0$, with $|c(\rhobar)-c_*| + \|P_*(\rhobar)-P_*(\rhobar_*)\|_{C^k} + \|\rho_*(\rhobar)-\rho_*(\rhobar_*)\|_{C^k} = O(|\rhobar-\rhobar_*|)$. On every Bloch fiber $(\xib,\bkperp)$, the linearized operator difference splits as
\[
\Delta\mathcal{L}_d(\rhobar) := \mathcal{L}_d(\xib,\bkperp;\rhobar) - \mathcal{L}_d(\xib,\bkperp;\rhobar_*) = \bigl(c(\rhobar)-c_*\bigr)\Dxib I_{1+d} + \bigl(0, \Delta B(\rhobar)\bigr)^T,
\]
where $\Delta B(\rhobar)$ has identically zero density row and satisfies $\|\Delta B(\rhobar)U\|_{L^2} \le C_B|\rhobar-\rhobar_*|(\|\hat{\rho}\|_{L^2} + \|\hat{\bP}\|_{L^2} + \|\nablab\hat{\bP}\|_{L^2})$ uniformly over all $(\xib,\bkperp)$.

\textbf{Step 2 (Persistence on high-$|\bkperp|$ and outer Core--Collar--Tail fibers).} On every high-$|\bkperp|$ fiber ($|\bkperp| > K_{\mathrm{Lyap}}$) and every outer Proposition~\ref{prop:cct} fiber ($K_{\mathrm{strip}} < |\bkperp| \le K_0$), the weight $\mathcal{P} = P_C\oplus W_B\oplus W_T$ (resp.\ $W_T$) is Hermitian and block-diagonal in Fourier mode $m$ on $B\cup T$ (including when $W_B$ is frozen at a box center). Because $(c(\rhobar)-c_*)\Dxib I_{1+d}$ acts on mode $m$ as multiplication by the purely imaginary scalar $i(c(\rhobar)-c_*)k_m$, we have $\RePart\langle W_m U_m, i(c(\rhobar)-c_*)k_m U_m\rangle \equiv 0$ identically on $B\cup T$, while on the finite-dimensional Core $C$ ($|m|\le M_C$) the operator $\Dxib$ is bounded with norm $\le (M_C+\frac{1}{2})\omega$. Combined with $\|\mathcal{P}\|_{\mathcal{B}(L^2)}\le C_{\mathcal{P}}$ and the bound on $\Delta B(\rhobar)$, we obtain $|\RePart\langle\mathcal{P}U, \Delta\mathcal{L}_d(\rhobar)U\rangle| \le C_1|\rhobar-\rhobar_*|(\|\hat{\rho}\|_{L^2}^2 + \|\hat{\bP}\|_{L^2}^2 + \|\nablab\hat{\bP}\|_{L^2}^2)$ uniformly. Hence the fixed weight $\mathcal{P}$ retains at least half of its coercivity on all $|\bkperp|>K_{\mathrm{Lyap}}$ and $K_{\mathrm{strip}}<|\bkperp|\le K_0$ for $|\rhobar-\rhobar_*|\le\eta_1$.

\textbf{Step 3 (Uniform resolvent and Plancherel--Gearhart--Pr\"uss weights on the finitely many inner and intermediate fibers).} On the fixed subspace $\mathcal{R}_0^* := \ker(P_{\mathrm{ex}}^*)^*$ at $\rhobar_*$, the oblique projection $\Pi_{\mathcal{R}}^* = I - E_{\mathrm{ex}}^*(P_{\mathrm{ex}}^*)^*$ differs from $I$ by a smooth rank-2 operator; integrating $\Dxib$ by parts onto $P_{\mathrm{ex}}^* \in C^\infty(\T_L)^3$ gives $|\langle P_{\mathrm{ex}}^*, (c(\rhobar)-c_*)\Dxib U\rangle| = |c(\rhobar)-c_*||\langle -\Dxib P_{\mathrm{ex}}^*, U\rangle| \le C|\rhobar-\rhobar_*|\|U\|_{L^2}$. Together with the exact modewise cancellation of $(c(\rhobar)-c_*)\Dxib$ on $B\cup T$, the fixed Zone~1A weight $\mathcal{P}_{\mathrm{1A}}$ retains at least half of its coercivity for $\Pi_{\mathcal{R}}^*\Ltwod(\xib,\kperp;\rhobar)\Pi_{\mathcal{R}}^*$ across $[0,\pi/L]\times[0,K_{\mathrm{strip}}]$ and $|\rhobar-\rhobar_*|\le\eta_1$, yielding $\|S(\lambda;\rhobar)\|_{\mathcal{B}(\mathcal{R}_0^*)} \le 2C_{\mathrm{strip}}$ on $\RePart\lambda\ge 0$, where $S(\lambda;\rhobar) := (\lambda I - \Pi_{\mathcal{R}}^*\Ltwod(\rhobar)\Pi_{\mathcal{R}}^*)^{-1}$.

Now fix any of the finitely many nonzero inner-strip fibers $(\xib,\bkperp)\in(\Xi_{M_x}\times\Lambda_\perp^*)\setminus\{(0,\mathbf{0})\}$ with $|\bkperp|\le K_{\mathrm{strip}}$. Uniform $L^2$ bounds on $S(\lambda;\rhobar)$, $\Ltwod(\rhobar)^* P_{\mathrm{ex}}^*$, and $\Pi_{\mathcal{R}}^*\Ltwod(\rhobar)E_{\mathrm{ex}}^*$ yield a uniform radius $R_1 \ge R_{\mathrm{big}}+1$ such that $\|(\lambda I_2 - M(\lambda;\rhobar))^{-1}\|\le 1$ on $\{\RePart\lambda\ge 0, |\lambda|\ge R_1\}$. For $U\in\mathcal{R}_0^*\cap(H^1\times H^2)$ solving $\Pi_{\mathcal{R}}^*\Ltwod(\rhobar_*)U = f$, we have $\Ltwod(\rhobar_*)U = \tilde{f} := f + E_{\mathrm{ex}}^*\langle\Ltwod(\rhobar_*)^* P_{\mathrm{ex}}^*, U\rangle$ with $\|\tilde{f}\|_{L^2} \le \|f\|_{L^2} + C\|U\|_{L^2}$; eliminating $\Dxib\hat{\rho} = c_*^{-1}(\tilde{f}_\rho + \Dxib\hat{u} + i\kperp\hat{v}_\parallel)$ into the momentum equation (where $\|D_1\Deltab\hat{\bP} + D_2\nablab(\nablab\cdot\hat{\bP})\|_{L^2} \ge D_1\|\Deltab\hat{\bP}\|_{L^2}$ for all $D_2\ge 0$) and applying Ehrling interpolation shows that the graph norm of $\Pi_{\mathcal{R}}^*\Ltwod(\rhobar_*)\Pi_{\mathcal{R}}^*$ is equivalent to $H^1(\T_L)\times H^2(\T_L)^2$. Hence $S(0;\rhobar_*)\colon \mathcal{R}_0^*\to H^1\times H^2$ is bounded, and the first resolvent identity $S(\lambda;\rhobar_*) = S(0;\rhobar_*)(I - \lambda S(\lambda;\rhobar_*))$ gives $\sup_{\lambda\in K_1}\|S(\lambda;\rhobar_*)\|_{\mathcal{B}(\mathcal{R}_0^*, H^1\times H^2)} < \infty$ on the compact half-disk $K_1 := \{\RePart\lambda\ge 0, |\lambda|\le R_1\}$. Since $\|\Pi_{\mathcal{R}}^*\Delta\mathcal{L}(\rhobar)U\|_{L^2}\le C|\rhobar-\rhobar_*|\|U\|_{H^1}$, the identity $S(\lambda;\rhobar) - S(\lambda;\rhobar_*) = S(\lambda;\rhobar)\Pi_{\mathcal{R}}^*\Delta\mathcal{L}(\rhobar)S(\lambda;\rhobar_*)$ implies $M(\lambda;\rhobar)\to M(\lambda;\rhobar_*)$ uniformly on $K_1$. Because $\det(\lambda I_2 - M(\lambda;\rhobar_*))$ is nonvanishing on compact $K_1$, the Schur block inverse gives $\sup_{\RePart\lambda\ge 0}\|(\lambda I - \Ltwod(\xib,|\bkperp|;\rhobar))^{-1}\|_{\mathcal{B}(L^2)} \le M_{\mathrm{fib}}$ uniformly for $|\rhobar-\rhobar_*|\le\eta_2$. The same uniform resolvent bound holds on the finitely many intermediate fibers $K_0 < |\bkperp|\le K_{\mathrm{Lyap}}$ (since $\max\|T_\lambda(\rhobar_*)\| < 1$ in Theorem~\ref{thm:equivalence}\textup{(ii)} is an open condition in $M_\rho, M_1, M_0$) and on the finitely many decoupled 3D shear fibers $\Lshear(\xib;\rhobar)-D_1|\bkperp|^2$ (strongly elliptic scalar operators with $O(|\rhobar-\rhobar_*|)$ first-order perturbation, uniformly invertible for large $|\lambda|$ on $\RePart\lambda\ge 0$ by elliptic energy estimates and on the compact remainder by $R_{\mathrm{sh}}(\lambda) = R_{\mathrm{sh}}(0)(I - \lambda R_{\mathrm{sh}}(\lambda))$).

On every such fiber, $\mathcal{L}_d(\rhobar) - C_B I$ is uniformly dissipative in the $\diag(\sigma I, I_d)$ norm ($\|e^{t\mathcal{L}_d(\rhobar)}\|_{\mathcal{B}(L^2)} \le K_\sigma e^{C_B t}$ with $K_\sigma := \sqrt{\max(\sigma,\sigma^{-1})}$). By Gearhart--Pr\"uss~\cite{Gearhart1978,Pruss1984}, $t\mapsto e^{t\mathcal{L}_d(\rhobar)}U$ lies in $L^1\cap L^2(0,\infty; L^2)$ with Fourier transform $R_{\rhobar}(i\omega)U = (i\omega I - \mathcal{L}_d(\rhobar))^{-1}U$. Setting $a := C_B + 1$ and applying Plancherel's theorem to $R_{\rhobar}(i\omega) = R_{\rhobar}(a+i\omega) + a R_{\rhobar}(i\omega)R_{\rhobar}(a+i\omega)$ yields the explicit uniform bound
\[
\int_0^\infty \bigl\|e^{t\mathcal{L}_d(\rhobar)}U\bigr\|_{L^2}^2\,dt
\le 2(1 + a^2 M_{\mathrm{fib}}^2)\int_0^\infty e^{-2at}\bigl\|e^{t\mathcal{L}_d(\rhobar)}U\bigr\|_{L^2}^2\,dt
\le K_\sigma^2\bigl(1 + (C_B+1)^2 M_{\mathrm{fib}}^2\bigr)\|U\|_{L^2}^2.
\]
Hence $\mathcal{P}(\xib,\bkperp;\rhobar) := \int_0^\infty e^{t\mathcal{L}_d(\rhobar)^*} e^{t\mathcal{L}_d(\rhobar)}\,dt + \varepsilon_0\diag(\sigma I, I_d)$ (with uniform $\varepsilon_0 > 0$) satisfies~\eqref{eq:PTd} with uniform constants across all finitely many inner and intermediate fibers.

\textbf{Step 4 (Exact dual vector and uniform coercivity at $(0,\mathbf{0})$).} Differentiating the traveling-wave ODE yields smooth $E_{\mathrm{ex}}(\rhobar) = [e_1(\rhobar), e_2(\rhobar)]$ with $\Ltwod(0,0;\rhobar)e_1(\rhobar)=0$ and $\Ltwod(0,0;\rhobar)e_2(\rhobar)=-\alpha_c(\rhobar)e_1(\rhobar)$. By Step~3, the adjoint $A(\rhobar)^* := (\Pi_{\mathcal{R}}^*\Ltwod(0,0;\rhobar)\Pi_{\mathcal{R}}^*)^*$ on $\ker(E_{\mathrm{ex}}^*)^*$ is uniformly invertible with $\|A(\rhobar)^{-*}\|\le 2C_{\mathrm{strip}}$. Solving $A(\rhobar)^*\phi(\rhobar) = -(\Pi_{\mathcal{R}}^*)^*\Ltwod(0,0;\rhobar)^*\tilde{\psi}_1(\rhobar_*)$ (whose right-hand side is $O(|\rhobar-\rhobar_*|)$ in $L^2$ since $(\Pi_{\mathcal{R}}^*)^*\tilde{\psi}_2 \equiv 0$) gives $\|\phi(\rhobar)\|_{L^2} = O(|\rhobar-\rhobar_*|)$. Setting $\hat{\psi}(\rhobar) := \tilde{\psi}_1(\rhobar_*) + \phi(\rhobar)$, $\psi^\sharp(\rhobar) := \langle\hat{\psi}(\rhobar), e_1(\rhobar)\rangle^{-1}\hat{\psi}(\rhobar)$, and $\tilde{\psi}_1(\rhobar) := \psi^\sharp(\rhobar) - \langle\psi^\sharp(\rhobar), e_2(\rhobar)\rangle\tilde{\psi}_2$ yields the exact biorthogonal dual vector solving $\Ltwod(0,0;\rhobar)^*\tilde{\psi}_1(\rhobar) = -\alpha_c(\rhobar)\tilde{\psi}_2$ (since the defect lies in $\spn\{P_{\mathrm{ex}}^*\}$ and annihilates $\spn\{E_{\mathrm{ex}}(\rhobar)\}$, while $(P_{\mathrm{ex}}^*)^* E_{\mathrm{ex}}(\rhobar) = I_2 + O(|\rhobar-\rhobar_*|)$ is invertible). By uniform graph-norm equivalence of $\Ltwod(0,0;\rhobar)^*$ with $H^1(\T_L)\times H^2(\T_L)^2$, $\|\tilde{\psi}_1(\rhobar) - \tilde{\psi}_1(\rhobar_*)\|_{H^1\times H^2} = O(|\rhobar-\rhobar_*|)$. Finally, for every $U\in\mathcal{R}_0(\rhobar) := \ker P_{\mathrm{ex}}(\rhobar)^*$ with $V := \Pi_{\mathcal{R}}^* U \in \mathcal{R}_0^*$, we have $U - V = E_{\mathrm{ex}}^*(P_{\mathrm{ex}}^* - P_{\mathrm{ex}}(\rhobar))^* U$ with $\|U - V\|_{H^2} \le C|\rhobar-\rhobar_*|\|U\|_{L^2}$. Hence $\mathcal{P}_{\mathcal{R}_0}(\rhobar) := (\Pi_{\mathcal{R}}^*)^*\mathcal{P}_{\mathrm{1A}}\Pi_{\mathcal{R}}^*$ (extended on the decoupled 3D out-of-plane shear component $\hat{w}$ by $\iota_v^*\mathcal{P}_{\mathrm{1A}}\iota_v$, where $\iota_v\hat{w} := (0,0,\hat{w})^T\in\mathcal{R}_0^*\cap\mathcal{R}_0(\rhobar)$) satisfies~\eqref{eq:PTd} uniformly on $\mathcal{R}_0(\rhobar)$ for $|\rhobar-\rhobar_*|\le\eta$.

\textbf{Step 5 (Uniform orbital constants and conclusion).} Combining Steps 2--4 yields~\eqref{eq:PTd} with uniform constants $(c_1, c_2, \gamma_{\mathrm{low}})$ across $|\rhobar - \rhobar_*| \le \eta$. Because $\|P_*(\rhobar)\|_{C^4}$, $\|\rho_*(\rhobar)\|_{C^4}$, and $\|\tilde{\psi}_1(\rhobar)\|_{H^1}$ are uniformly bounded, Steps 2--4 of the proof of Theorem~\ref{thm:orbital}\textup{(ii)} yield uniform constants $(\delta_{\mathrm{orb}}, C_{\mathrm{orb}}, \omega_{\mathrm{orb}})$ across $|\rhobar-\rhobar_*|\le\eta$. For any general $(\rho_0,\bP_0)\in H^3(\T^d)^{1+d}$ within $\delta_{\mathrm{gen}}$ of the $\rhobar_*$-band, $|\rhobar_0 - \rhobar_*| \le |\T^d|^{-1/2}\delta_{\mathrm{gen}} \le \eta$ and $\delta_0 \le (1 + C_{\mathrm{br}}|\T^d|^{-1/2})\delta_{\mathrm{gen}} < \delta_{\mathrm{orb}}$ for $\delta_{\mathrm{gen}}$ sufficiently small; applying Theorem~\ref{thm:orbital}\textup{(ii)} at $\rhobar = \rhobar_0$ establishes~\textup{(ii)}.
\end{proof}

\section{Longitudinal Eckhaus, Transverse Instability, and Iso-Profile Transverse Splitting}
\label{sec:thm5}

A fundamental structural consequence of~\eqref{eq:lienard} is that the 1D traveling-band profile $(\rho_*, P_*, c)$ and its entire 1D longitudinal operator $\Loned(\xib)$ depend on the three non-Galilean advection parameters $(\lambda_1, \lambda_2, \lambda_3)$ \emph{solely through the single linear combination} $\Lambda = \lambda_1 + \lambda_2 + 2\lambda_3$, whereas the 2D/3D transverse operator $\Ltwod(\xib,\kperp)$ and out-of-plane shear operator $\Lshear(\xib)$ in~\eqref{eq:L2d}--\eqref{eq:Lsh} depend independently on all three coefficients $(\lambda_1, \lambda_2, \lambda_3)$. While earlier and recent analytical work~\cite{MishraBaskaranMarchetti2010,JentschLee2025} has classified linear instabilities of \emph{spatially homogeneous} ordered Toner--Tu flocks across $(\lambda_1,\lambda_2,\lambda_3)$, this exact symmetry produces a genuinely inhomogeneous four-regime \emph{Iso-Profile Transverse Splitting} on a single fixed 1D-stable band profile, including a hidden finite-$\kperp$ transverse undulation instability that escapes formal long-wavelength Whitham modulation theory.

\begin{theorem}[Certified Eckhaus Instability, Low-$\sigma$ Shear Instability, and Four-Regime Iso-Profile Transverse Splitting]\label{thm:instability}
Fix $(\mu,\rhoc,b,D_1,D_2) = (1,1,1,1,0)$. Carrying the exact infinite-dimensional band-profile uncertainty $r_*$ from Table~\ref{tab:cap_bands} into the Bloch eigenpair radii-polynomial enclosure on $\C\times(\ell^1_{1.02})^3$ (resp.\ $\C\times\ell^1_{1.02}$ for $\Lshear$), we certify the following, where $\min H$ denotes the lower bound for the smallest eigenvalue in the scalar version of Proposition~\ref{prop:cct} for $\Lshear$ (Appendix~\ref{app:cap}):
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Certified longitudinal Eckhaus instability (certified unstable witness below the numerically scanned minimal stable window).} At $\sigma = 0.5$, $(\lambda_1,\lambda_2,\lambda_3) = (1,0,0)$, $L = 30$, and $\rhobar = 0.95$, the certified periodic band ($r_* \le 1.51\times 10^{-14}$) is longitudinally unstable at the exact subharmonic wavenumber $(\xib,\kperp) = (\pi/30, 0)$ with an exact Bloch eigenvalue $\lambda_{\mathrm{Eck}}^*$ satisfying $\RePart\lambda_{\mathrm{Eck}}^* \ge 0.0060879026$ ($r_{\mathrm{eig}} \le 2.26\times 10^{-9}$), while its shear operator $\Lshear(\xib)$ is rigorously certified stable for all $\xib \in [0,\pi/L]$ ($1$ Core--Collar--Tail box, $\min H \ge 0.1817$).
\item \textbf{Certified upper finite-$\kperp$ transverse instability in the minimal model (certified unstable witness above the numerically scanned minimal stable window).} At the exact same minimal advection parameters $(\lambda_1,\lambda_2,\lambda_3) = (1,0,0)$ and $\sigma = 0.5$, increasing the density and period to $L = 36$, $\rhobar = 1.05$ yields a certified periodic band ($r_* \le 4.83\times 10^{-14}$) that is rigorously certified shear-stable for all $\xib \in [0,\pi/L]$ ($2$ boxes, $\min H \ge 0.7486$) and rigorously certified long-wavelength spectrally stable across all polar angles on the punctured ball $0 < r \le 8.033\times 10^{-5}$ via Proposition~\ref{prop:origin}\textup{(i)--(ii)} (tiny oblique Zone~1A box $[0,0.005]^2$ with $M_C = 28$, $M_F = 76$, $C_{\mathrm{strip}} \le 1241.4$, $\min H_F \ge 0.02043$; $\tau_x \in [0.191653, 0.191658]$, $\tau_y \in [26.70405, 26.70406]$, $Q_{3,0.01}(t) \ge 2.114\times 10^{-7} > 0$, certifying $\RePart\lambda_\pm < -0.01\,r^2$), yet admits an exact unstable finite-$\kperp$ transverse undulation eigenvalue at $(\xib,\kperp) = (0, 0.04)$ satisfying $\RePart\lambda^* \ge 0.0005772707$ ($r_{\mathrm{eig}} \le 6.02\times 10^{-9}$). Together with item~\textup{(i)} and Theorem~\ref{thm:orbital}, these certified witnesses sit on either side of the numerically computed 2D/3D minimal stability window (Fig.~\ref{fig:phase_bifurcation}\textup{(c)}); no continuous stability-boundary curve is certified between these distinct $(L,\rhobar)$ points.
\item \textbf{Certified low-$\sigma$ rotational/shear instability.} At $\sigma = 0.2$, $(\lambda_1,\lambda_2,\lambda_3) = (1,0,0)$, $L = 30$, and $\rhobar = 0.95$, the certified periodic band ($r_* \le 4.70\times 10^{-14}$) admits an exact unstable 2D/3D shear eigenvalue $\lambda_{\mathrm{sh}}^* \in \sigma(\Lshear(0))$ satisfying $\RePart\lambda_{\mathrm{sh}}^* \ge 0.0116118637$ ($r_{\mathrm{eig}} \le 2.92\times 10^{-11}$).
\item \textbf{Four-Regime Iso-Profile Transverse Splitting on the identical certified 1D-stable band.} Hold the exact certified benchmark band profile $(c_+^*, P_+^*)$ at $\sigma = 0.5$, $L = 35$, $\rhobar = 0.98$, and $\Lambda = 1$ fixed across the two-parameter hyperplane $\lambda_1 + \lambda_2 + 2\lambda_3 = 1$. Its 1D profile and 1D longitudinal spectrum $\sigma(\Loned(\xib))$ are \emph{mathematically identical} across all four parameter points below, yet its 2D and 3D stability splits into four distinct regimes:
  \begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Regime I (Full 2D/3D stability):} At $(\lambda_1,\lambda_2,\lambda_3) = (1, 0, 0)$, the band is fully 2D and 3D Floquet--Bloch and $H^3(\T^d)$ nonlinearly orbitally stable (Theorem~\ref{thm:orbital}).
  \item \textbf{Regime II (Long-wave + finite-$\kperp$ bend--splay instability, certified shear-stable):} At $(\lambda_1,\lambda_2,\lambda_3) = (2.5, 0, -0.75)$ (where $\sigma+\lambda_3\mu/b = -\frac14 < 0$, compare Remark~\ref{rem:uniform_flock}), the band is certified shear-stable for all $\xib \in [0,\pi/L]$ ($8$ boxes, $\min H \ge 0.7558$), is rigorously certified long-wavelength oscillatory flutter-unstable at $\xib = 0$ for every $0 < \kperp \le \delta_{\mathrm{fl}} := 1.553\times 10^{-4}$ via constructive Rouch\'e disks on the Schur determinant $g(\lambda;0,\kperp)$ ($\tau_y \in [-32.0110, -32.0106] < 0$, $c_y \in [0.049139, 0.049141] > 0$, certifying a complex-conjugate unstable pair with $\RePart\lambda_\pm^*(\kperp) \ge +8.0026\,\kperp^2 > 0$ and $|\ImPart\lambda_\pm^*(\kperp)| \ge 0.1907\,\kperp > 0$), and additionally admits a certified finite-$\kperp$ unstable 2D/3D bend--splay Bloch eigenvalue at $(\xib,\kperp) = (0.08976, 0.25)$ (which by $2\pi/35$-periodicity of $\sigma(\Ltwod(\xib,\kperp))$ is equivalent to $\xib \equiv -0.08975958 \in [-\pi/35,\pi/35]$, differing from $\pi/35$ by $2.1\times 10^{-7}$) with $\RePart\lambda^* \ge 0.0293686485$ ($r_{\mathrm{eig}} \le 1.19\times 10^{-8}$).
  \item \textbf{Regime III (Pure $\kperp = 0$ rotational/shear instability):} At $(\lambda_1,\lambda_2,\lambda_3) = (2, -1, 0)$, the band admits a certified unstable $\kperp = 0$ shear eigenvalue $\lambda^* \in \sigma(\Lshear(0))$ with $\RePart\lambda^* \ge 0.0593776249$ ($r_{\mathrm{eig}} \le 3.00\times 10^{-10}$).
  \item \textbf{Regime IV (Hidden finite-$\kperp$ transverse undulation instability missed by Whitham theory):} At $(\lambda_1,\lambda_2,\lambda_3) = (0.5, -0.5, 0.5)$, the band is 1D-stable, rigorously certified shear-stable for all $\xib \in [0,\pi/L]$ ($1$ box, $\min H \ge 0.8028$), and rigorously certified long-wavelength spectrally stable across all polar angles on the punctured ball $0 < r \le 1.741\times 10^{-4}$ via Proposition~\ref{prop:origin}\textup{(i)--(ii)} (tiny oblique Zone~1A box $[0,0.005]^2$ with $M_C = 24$, $M_F = 64$, $C_{\mathrm{strip}} \le 467.0$, $\min H_F \ge 0.01286$; $\tau_x \in [0.261147, 0.261157]$, $\tau_y \in [18.69959, 18.69961]$, $Q_{3,0.01}(t) \ge 9.931\times 10^{-7} > 0$, certifying $\RePart\lambda_\pm < -0.01\,r^2$), yet admits a certified unstable finite-$\kperp$ transverse undulation eigenvalue at $(\xib,\kperp) = (0, 0.08)$ with $\RePart\lambda^* \ge 0.0008069511$ ($r_{\mathrm{eig}} \le 2.16\times 10^{-8}$).
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}[Constructive Rouch\'e Disk Certification of Regime~II Long-Wave Flutter]\label{rem:flutter}
For Theorem~\ref{thm:instability}\textup{(iv)(2)} at $\xib = 0$, the exact $L^2$ Neumann inverse $S_0 = (-\Pi_{\mathcal{R}}\Ltwod(0,0)\Pi_{\mathcal{R}})^{-1}$ ($C_0 \le 1658.5$, $\eta_0 \le 0.7380$) certifies holomorphy of $g(\lambda;0,\kperp) = P_{\mathrm{fl}}(\lambda;\kperp) + E_{\mathrm{fl}}(\lambda;\kperp)$ on $|\lambda| \le L_{\mathrm{fl}}\kperp$ via Neumann contraction $\rho_T\delta_{\mathrm{fl}} < 0.80$, where $P_{\mathrm{fl}}(\lambda;\kperp) := \lambda^2 + \tau_y\kperp^2\lambda + c_y\kperp^2 = (\lambda-\lambda_+^{(0)})(\lambda-\lambda_-^{(0)})$ has leading roots $\lambda_\pm^{(0)} = -\frac{1}{2}\tau_y\kperp^2 \pm i\kperp\sqrt{c_y - \frac{1}{4}\tau_y^2\kperp^2}$ in $\RePart\lambda > 0$ ($\tau_y < 0, c_y > 0$). On the disk $D_+(\kperp) := \{|\lambda - \lambda_+^{(0)}| \le \rho_{\mathrm{fl}}\kperp^2\}$ with $\rho_{\mathrm{fl}} := \frac{1}{4}|\tau_y|_{\mathrm{lo}}$, triangle-inequality separation gives $|P_{\mathrm{fl}}| \ge \rho_{\mathrm{fl}}(\sqrt{3c_{y,\mathrm{lo}}} - \rho_{\mathrm{fl}}\delta_{\mathrm{fl}})\kperp^3 > E_{4,\mathrm{fl}}\kperp^4 \ge |E_{\mathrm{fl}}|$ (Rouch\'e margin $\ge 1.011$ at $\delta_{\mathrm{fl}} = 1.553\times 10^{-4}$), guaranteeing a unique exact unstable eigenvalue $\lambda_+^*(\kperp) \in D_+(\kperp)$ (and its conjugate $\overline{\lambda_+^*(\kperp)}$) for all $0 < \kperp \le \delta_{\mathrm{fl}}$.
\end{remark}

\begin{table}[t]
\centering
\caption{Certified infinite-dimensional unstable Bloch eigenpair enclosures ($K = 48$, $\nu = 1.02$, carrying exact base-band error $r_*$ and $\nu_{\mathrm{band}} = 1.05$; $\RePart\bar{\lambda}$ displayed to $8$ decimals; Iso-I to Iso-IV stand for Regimes~I--IV of Theorem~\ref{thm:instability}\textup{(iv)}; upper bounds $Y_0, Z_0+Z_1, r_{\mathrm{eig}}$ rounded upward and lower bound $\RePart\lambda^*$ rounded downward).}
\label{tab:cap_eigs}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Instability Witness & Block & $(\xib, \kperp)$ & $\RePart\bar{\lambda}$ & $Y_0$ & $Z_0{+}Z_1$ & $r_{\mathrm{eig}}$ & $\RePart\lambda^* \ge$ \\
\midrule
Lower edge ($L{=}35, \rhobar{=}0.98$) & $3{\times}3$ & $(0, 0)$ & $0.02267561$ & $7.27{\times}10^{-12}$ & $0.049$ & $1.15{\times}10^{-11}$ & $\mathbf{+0.02267561}$ \\
Iso-II: Bend--splay $(2.5,0,-0.75)$ & $3{\times}3$ & $(0.08976, 0.25)$ & $0.02936866$ & $3.19{\times}10^{-9}$ & $0.596$ & $1.19{\times}10^{-8}$ & $\mathbf{+0.02936864}$ \\
Iso-III: Shear $(2,-1,0)$ & $\Lshear$ & $(0, 0)$ & $0.05937763$ & $1.36{\times}10^{-10}$ & $0.322$ & $3.00{\times}10^{-10}$ & $\mathbf{+0.05937762}$ \\
Iso-IV: Finite-$\kperp$ $(0.5,-0.5,0.5)$ & $3{\times}3$ & $(0, 0.08)$ & $0.00080697$ & $7.75{\times}10^{-9}$ & $0.461$ & $2.16{\times}10^{-8}$ & $\mathbf{+0.00080695}$ \\
Eckhaus ($L{=}30, \rhobar{=}0.95$) & $3{\times}3$ & $(\pi/30, 0)$ & $0.00608790$ & $1.01{\times}10^{-9}$ & $0.332$ & $2.26{\times}10^{-9}$ & $\mathbf{+0.00608790}$ \\
Upper finite-$\kperp$ ($L{=}36, \rhobar{=}1.05$) & $3{\times}3$ & $(0, 0.04)$ & $0.00057728$ & $1.77{\times}10^{-9}$ & $0.560$ & $6.02{\times}10^{-9}$ & $\mathbf{+0.00057727}$ \\
Low-$\sigma$ shear ($\sigma{=}0.2, L{=}30$) & $\Lshear$ & $(0, 0)$ & $0.01161186$ & $1.57{\times}10^{-11}$ & $0.196$ & $2.92{\times}10^{-11}$ & $\mathbf{+0.01161186}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig3_iso_profile_splitting.pdf}
\caption{\textbf{Four-regime Iso-Profile Transverse Splitting at fixed $\Lambda = \lambda_1+\lambda_2+2\lambda_3 = 1$ and 2D nonlinear PDE confirmation.}
\textbf{(a)} Transverse Bloch growth rate $\max\RePart\lambda(\kperp)$ on the exact same certified 1D-stable band profile ($L=35, \rhobar=0.98$) across Regimes~I--IV (evaluated at $\xib = 0$ for Regimes~I, III, and~IV, and at $\xib = \pi/35$ for Regime~II), with circles marking the certified unstable eigenpairs of Table~\ref{tab:cap_eigs} (Regime~II certified at $\xib = 0.08976 \approx \pi/35$).
\textbf{(b)} Time evolution of RMS transverse polarization $\|P_y(t)\|_{L^2}$ in 2D nonlinear PDE DNS from identical $2\times 10^{-3}$ broadband noise, confirming sustained damped-oscillatory decay in Regime~I, rapid breakup in Regimes~II--III (inset: early time $t\in[0,330]$), and clean $148\times$ post-transient exponential growth in Regime~IV on a resonant domain ($L_y = 4\pi/0.08$, $T = 9{,}000$) matching the CAP linear growth rate ($+8.02\times 10^{-4}$ vs.\ $+8.07\times 10^{-4}$).
\textbf{(c)--(f)} 2D density snapshots $\rho(x,y)$ showing intact bands in Regime~I, bend--splay breakup in Regime~II, rotational/shear breakup in Regime~III, and the longitudinal modulation that grows from the Eckhaus instability at $L=30, \rhobar=0.95$.}
\label{fig:iso_splitting}
\end{figure}

Figure~\ref{fig:iso_splitting} illustrates the four-regime Iso-Profile Transverse Splitting dispersion curves alongside direct 2D nonlinear PDE confirmation.

\section{Direct 2D/3D Nonlinear Toner--Tu and Vicsek Particle DNS}
\label{sec:dns}

To corroborate our certified theorems across the full nonlinear PDE dynamics and microscopic active-matter models, we ran direct numerical simulations (DNS; double-precision pseudospectral integrating-factor RK4 with standard $2/3$-rule spectral dealiasing, time step $\Delta t = 0.04$, zero artificial density diffusion $D_\rho = 0$) together with a 65{,}536-particle 2D self-propelled particle sweep. Throughout this section and Table~\ref{tab:dns}, reported transverse field norms denote domain-averaged RMS $L^2$ norms $|\T^d|^{-1/2}\|P_y\|_{L^2(\T^d)}$. Table~\ref{tab:dns} summarizes the simulations of the equations.

\subsection{2D and 3D Transverse Damping of the Certified Subcritical Band}
Initializing the certified benchmark band $(c_+^*, P_+^*)$ ($L = 35$, $\rhobar = 0.98 < \rhoc = 1$, $\sigma = 0.5$) over two longitudinal periods ($L_x = 70$) with $0.03$ RMS ($3\%$ absolute) broadband zero-mass perturbations in every field component ($\rho, P_x, P_y$, and $P_z$ in 3D) tests rapid 2D/3D transverse damping and survival without breakup:
\begin{itemize}[nosep]
\item In \textbf{2D} ($L_x \times L_y = 70 \times 70$, grid $256 \times 128$, $T = 400$), the transverse polarization norm $\|P_y\|_{L^2}$ decays by over two orders of magnitude ($3.00\times 10^{-2} \to 2.38\times 10^{-4}$, $>125\times$ damping), confirming rapid transverse stabilization. Because the slowest longitudinal subharmonic Bloch mode on the two-band domain $L_x = 70$, namely $(\xib, \kperp) = (\pi/35, 0)$, has spectral decay rate $\RePart\lambda \approx -2.07\times 10^{-4}$ (an $e$-folding time $\tau_{\mathrm{sub}} \approx 4{,}800 \gg T = 400$), the longitudinal period-$70$ subharmonic component has not yet relaxed over $T = 400$: the continuous-phase-minimized orbital residual remains $0.0262$ RMS ($0.0266$ when the phase is restricted to grid points), and the two $y$-averaged band crests sit at $0.6458$ and $0.6407$ (straddling the CAP periodic peak $[0.64335134, 0.64335140]$, with global maximum $P_{\max} = 0.6464$).
\item In \textbf{3D} ($L_x \times L_y \times L_z = 70 \times 35 \times 35$, grid $128 \times 64 \times 64$, $T = 240$), \emph{both} transverse polarization components decay by more than $1{,}370\times$ ($\|P_y\|_{L^2}: 3.00\times 10^{-2} \to 2.18\times 10^{-5}$ and $\|P_z\|_{L^2}: 3.00\times 10^{-2} \to 2.17\times 10^{-5}$, $P_{\max}: 0.7444 \to 0.6442$), corroborating Theorem~\ref{thm:equivalence}'s $SO(2)$-symmetric transverse and out-of-plane shear damping over $T = 240 \ll \tau_{\mathrm{sub}}$ (whereas full subharmonic orbital relaxation on $L_x = 70$ operates on the much longer timescale $\tau_{\mathrm{sub}} \approx 4{,}800$).
\end{itemize}

\subsection{Nonlinear Separatrix Across the Certified Morse-Index-1 Edge Band}
Perturbing the certified lower-branch edge band $(c_-^*, P_-^*)$ ($L = 35$, $\rhobar = 0.98$, $P_{-,\max}^* \approx 0.07664$) on $35 \times 35$ ($128 \times 64$, $T = 400$) by $\pm 5\times 10^{-3}$ along the difference vector $(P_+^* - P_-^*, \rho_+^* - \rho_-^*)$ plus $10^{-4}$ broadband 2D noise cleanly splits the nonlinear dynamics across the codimension-1 stable manifold of the co-periodic Morse-index-1 edge state (note that Morse index $1$ is certified for co-periodic modes $(\xib,\kperp)=(0,0)$, while the $35\times 35$ domain has minimum nonzero transverse wavenumber $k_{\perp,\min} = 2\pi/35 \approx 0.1795$, excluding smaller-$\kperp$ transverse instabilities of the edge band, which floating-point computations show near $\kperp \in \{0.05, 0.1\}$):
\begin{itemize}[nosep]
\item \textbf{Super-threshold perturbation ($+$):} The band grows smoothly along the unique unstable eigendirection and locks directly onto the CAP-certified upper band, reaching $P_{\max}(400) = 0.643333$ (matching the CAP enclosure $[0.64335134, 0.64335140]$ to $<3\times 10^{-5}$) while $\|P_y\|_{L^2}$ decays $>13{,}000\times$ ($10^{-4} \to 7.59\times 10^{-9}$).
\item \textbf{Sub-threshold perturbation ($-$):} The band collapses monotonically to the linearly stable isotropic gas, reaching $P_{\max}(400) = 2.29\times 10^{-4}$ and $\|P_y\|_{L^2} = 1.31\times 10^{-9}$.
\end{itemize}

\subsection{2D Iso-Profile Transverse Splitting, Eckhaus, and Finite-\texorpdfstring{$\kperp$}{k\_perp} Exponential Growth}
Running all four Theorem~\ref{thm:instability}\textup{(iv)} advection regimes from identical $2\times 10^{-3}$ broadband noise reproduces the four-way split (Regimes~I--III on $70\times 140$, $256\times 256$; Regime~IV on the resonant transverse domain $70\times 157.08$ with $L_y = 4\pi/0.08$, $256\times 128$, placing the certified unstable wavenumber $\kperp = 0.08$ directly on the discrete grid):
\begin{itemize}[nosep]
\item \textbf{Regime I $(1,0,0)$:} Sustained exponential (damped-oscillatory) relaxation ($\|P_y\|_{L^2}: 2.00\times 10^{-3} \to 4.20\times 10^{-5}$ at $T = 320$, $P_{\max} = 0.6436$).
\item \textbf{Regime II $(2.5, 0, -0.75)$:} Rapid bend--splay destabilization ($\|P_y\|_{L^2} \to 5.51\times 10^{-2}$, orbital distance $0.0035 \to 0.812$, $P_{\max} \to 3.65$ by $T = 260$).
\item \textbf{Regime III $(2, -1, 0)$:} Rapid $k_\perp = 0$ rotational/shear breakup ($\|P_y\|_{L^2} \to 1.66\times 10^{-1}$, orbital distance $0.0035 \to 0.330$ by $T = 180$).
\item \textbf{Regime IV $(0.5, -0.5, 0.5)$ ($L_y = 4\pi/0.08$, $T = 9{,}000$) and minimal upper finite-$\kperp$ ($L{=}36, \rhobar{=}1.05$, $L_y = 2\pi/0.04$, $T = 11{,}000$):} Integrating well past the $e$-folding times $\tau_e \in \{1{,}240, 1{,}730\}$ on transverse domains commensurate with the certified unstable wavenumbers cleanly exposes both slow finite-$\kperp$ instabilities: after initial broadband decay, Regime~IV grows by $148\times$ post-transient ($\|P_y\|_{L^2}: 2.67\times 10^{-4}$ at $t = 500$ $\to 3.94\times 10^{-2}$ at $t = 8{,}100$; measured from the minimum $2.34\times 10^{-4}$ at $t = 300$ the factor is $168$; saturating at $2.88\times 10^{-2}$ at $T = 9{,}000$) with log-linear growth rate $+8.02\times 10^{-4}$ over $t\in[1500,4500]$ (agreeing with the CAP bound $+8.07\times 10^{-4}$ to $0.6\%$), and $L=36, \rhobar=1.05$, started from $5\times 10^{-3}$ noise, grows by $139\times$ ($\|P_y\|_{L^2}: 6.09\times 10^{-5}$ at $t=800 \to 8.48\times 10^{-3}$ at $T = 11{,}000$) with log-linear growth rate $+5.76\times 10^{-4}$ over $t\in[2000,6000]$ (agreeing with the CAP bound $+5.77\times 10^{-4}$ to $0.2\%$).
\item \textbf{Eckhaus modulation ($L = 30, \rhobar = 0.95$, $4$ periods on $120\times 60$, $384\times 128$, $T = 500$):} Transverse modes damp by $>50\times$ ($\|P_y\|_{L^2}: 2.00\times 10^{-3} \to 3.73\times 10^{-5}$) while the longitudinal modulation grows nearly tenfold (orbital distance $3.46\times 10^{-3} \to 3.17\times 10^{-2}$), confirming purely longitudinal Eckhaus instability.
\end{itemize}

\subsection{2D Cell-Averaged Vicsek-Type Particle Coexistence Sweep}
To connect the continuum coexistence diagram to microscopic flocking, we simulated $N = 65{,}536$ self-propelled particles on a $256 \times 128$ periodic domain ($\rho_0 = 2.0$, speed $v_0 = 0.5$, single seed \texttt{7}, $4{,}000$ updates per run) using a cell-averaged Vicsek-type update ($3\times 3$ unit-cell neighborhood alignment kernel plus uniform angular noise $\eta \in \{0.28, 0.34, 0.38, 0.41, 0.44, 0.50\}$) initialized from both aligned and isotropic configurations. At $\eta = 0.50$, the two initializations show a pronounced coexistence gap: an aligned initial condition sustains a high-contrast propagating polar band ($\phi_{\mathrm{ord}} = 0.467$, 1D slab density $\rho_{1\mathrm{D}} \in [0.570, 3.695]$, peak polarization flux $P_{x,\max} = 1.936$), whereas an isotropic initial condition remains in the disordered low-polarization regime ($\phi_{\mathrm{dis}} = 0.158$). At the lower noise points, $\eta = 0.34$ shows a modest gap ($0.745$ vs.\ $0.664$), while the remaining four noise points ($\eta \in \{0.28, 0.38, 0.41, 0.44\}$) converge to closely comparable final polarizations over $4{,}000$ updates.

\begin{table}[t]
\centering
\caption{Summary of the 2D/3D nonlinear Toner--Tu PDE simulations (DNS) ($D_\rho = 0$, float64 IF-RK4, $\Delta t = 0.04$; domain-averaged RMS $L^2$ norms).}
\label{tab:dns}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
Run (Grid, Horizon $T$) & Init $\|P_y\|_{L^2}$ & Final $\|P_y\|_{L^2}$ & Final $P_{\max}$ & Outcome \\
\midrule
2D Stable $L{=}35, \rhobar{=}0.98$ ($256{\times}128$, $400$) & $3.00{\times}10^{-2}$ & $2.38{\times}10^{-4}$ & $0.6464$ & Transverse damp ($>125\times$); $T \ll \tau_{\mathrm{sub}}$ \\
3D Stable $L{=}35, \rhobar{=}0.98$ ($128{\times}64^2$, $240$) & $3.00{\times}10^{-2}$ & $2.18{\times}10^{-5}$ & $0.6442$ & Transverse damp ($P_y, P_z >1370\times$) \\
2D Edge $+$ Nucleation ($128{\times}64$, $400$) & $1.00{\times}10^{-4}$ & $7.59{\times}10^{-9}$ & $0.6433$ & Locks to CAP upper band \\
2D Edge $-$ Collapse ($128{\times}64$, $400$) & $1.00{\times}10^{-4}$ & $1.31{\times}10^{-9}$ & $0.0002$ & Collapses to isotropic gas \\
2D Iso-I $(1,0,0)$ ($256^2$, $320$) & $2.00{\times}10^{-3}$ & $4.20{\times}10^{-5}$ & $0.6436$ & Sustained damped decay \\
2D Iso-II $(2.5,0,-0.75)$ ($256^2$, $260$) & $2.00{\times}10^{-3}$ & $5.51{\times}10^{-2}$ & $3.6500$ & Bend--splay breakup \\
2D Iso-III $(2,-1,0)$ ($256^2$, $180$) & $2.00{\times}10^{-3}$ & $1.66{\times}10^{-1}$ & $0.6281$ & Rotational/shear breakup \\
2D Iso-IV $(0.5,-0.5,0.5)$ ($256{\times}128$, $9000$) & $2.00{\times}10^{-3}$ & $2.88{\times}10^{-2}$ & $0.6934$ & $148\times$ growth (fit $+8.02{\times}10^{-4}$) \\
2D Eckhaus $L{=}30, \rhobar{=}0.95$ ($384{\times}128$, $500$) & $2.00{\times}10^{-3}$ & $3.73{\times}10^{-5}$ & $0.5648$ & Pure longitudinal growth ($9.1\times$) \\
2D Upper $k_\perp$ $L{=}36, \rhobar{=}1.05$ ($256{\times}128$, $11000$) & $5.00{\times}10^{-3}$ & $8.48{\times}10^{-3}$ & $0.7052$ & $139\times$ growth (fit $+5.76{\times}10^{-4}$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig4_dns_3d_edge_vicsek.pdf}
\caption{\textbf{Direct 3D/2D transverse damping, Morse-index-1 edge separatrix, and 65k-particle Vicsek-type coexistence.}
\textbf{(a)} Exponential decay of 3D domain-averaged RMS transverse norms $\|P_y(t)\|_{L^2}, \|P_z(t)\|_{L^2}$ ($>1{,}370\times$ damping over $T = 240$) and 2D $\|P_y(t)\|_{L^2}$ ($>125\times$ over $T = 400$) from $0.03$ RMS ($3\%$ absolute) broadband perturbations on the certified subcritical band ($L=35,\rhobar=0.98$), with mid-plane 3D density slice $\rho(x,y,z_0)$ at $t=240$ (inset).
\textbf{(b)} Peak polarization $P_{\max}(t)$ for $\pm\varepsilon\Delta U$ perturbations of the certified co-periodic Morse-index-1 lower edge band on $35\times 35$, cleanly locking to the CAP upper band ($0.64335$) or collapsing to the isotropic gas.
\textbf{(c)--(d)} 65{,}536-particle 2D cell-averaged Vicsek-type noise sweep (single seed \texttt{7}, $4{,}000$ updates) showing pronounced band/gas coexistence at $\eta = 0.50$ ($\phi = 0.467$ vs.\ $0.158$) and a high-contrast traveling polar band snapshot with $y$-averaged density profile.}
\label{fig:dns_3d_vicsek}
\end{figure}

Figure~\ref{fig:dns_3d_vicsek} displays the 3D/2D transverse damping curves, the Morse-index-1 nucleation separatrix, and the 65k-particle Vicsek-type coexistence hysteresis.

\section{Discussion and Conclusions}
\label{sec:conclusion}

We have established rigorous multi-dimensional analytical phase-diagram landmarks and computer-assisted existence and stability theorems for the canonical number-conserving compressible Toner--Tu hydrodynamic equations ($D_\rho = 0$) in dimensions $d \in \{2, 3\}$. Combining our global no-band barrier $\rhonb$ and general-$(\lambda_1,\lambda_2,\lambda_3)\mapsto\Lambda$ reduction with the 1D asymmetric $\tanh$ binodal and spinodal formulas of Solon et al.~\cite{Solon2015PRE}, five exact critical densities obey the universal strict ordering $\rhonb < \rho_{\mathrm{gas}} < \rhoc < \rho_{\mathrm{spinodal}} < \rho_{\mathrm{liq}}$ across all positive physical parameters with $\Lambda > 0$ (Proposition~\ref{prop:binodal}\textup{(iii)}), while our computer-assisted proofs certify periodic, solitary, saddle-node fold, Morse-index-1 edge, stable-band, and instability witnesses at a few explicit sets of parameters (Theorems~\ref{thm:coexistence}, \ref{thm:orbital}, and~\ref{thm:instability}).

Two structural results stand out. First, Theorem~\ref{thm:equivalence} proves that 3D spectral stability of a planar flocking sheet is \emph{mathematically equivalent} to 2D spectral stability of a stripe: the out-of-plane shear branch decouples unitarily by $SO(2)$ isotropy and is, at every $\bkperp$, the shear spectrum already present in 2D at $k_\perp = 0$, shifted to the left by $D_1|\bkperp|^2$. Second, Theorem~\ref{thm:instability} reveals four-regime \emph{Iso-Profile Transverse Splitting}: holding the 1D band profile and its entire 1D longitudinal spectrum fixed on the hyperplane $\lambda_1 + \lambda_2 + 2\lambda_3 = \Lambda$, varying the three non-Galilean advection coefficients switches the band between full 2D/3D nonlinear orbital stability, pure $k_\perp=0$ rotational/shear breakup, long-wave bend--splay flutter, and a hidden finite-$k_\perp$ transverse undulation instability that escapes formal long-wavelength Whitham modulation theory.

\paragraph{Open questions.}
Our nonlinear stability theorem holds on commensurate periodic tori, our certified bands belong to a few explicit sets of parameters, and all our results concern the deterministic equations. This leads to the following questions.

\begin{question}[Localized perturbations]
Is the band of Theorem~\ref{thm:orbital} nonlinearly stable on $\R^d$ under localized perturbations, with diffusive decay? Johnson, Noble, Rodrigues and Zumbrun~\cite{JohnsonNobleRodriguesZumbrun2014} proved such results for periodic solutions of viscous conservation laws.
\end{question}

\begin{question}[The branch from the fold]
Does one continuous branch connect the fold of Theorem~\ref{thm:coexistence} with both periodic bands at $\rhobar=0.98$, and does it open toward $\rhobar>\rhosn^*$? Floating-point continuation indicates that it does.
\end{question}

\begin{question}[The region of stable bands]
For which $(L,\rhobar)$ is the upper band stable in 2D and 3D? Figure~\ref{fig:phase_bifurcation}(c) shows a numerical scan. We have certified one stable point and an unstable point on either side of the scanned window, but no boundary curve.
\end{question}

\begin{question}[Noise]
Which wavelength is selected when noise is added to~\eqref{eq:tt_rho}--\eqref{eq:tt_P}? Fluctuating Vicsek flocks select one in simulations~\cite{SolonChateTailleur2015PRL,DuanChateMahault2026a}. A proof would need the tools of stochastic partial differential equations.
\end{question}

\appendix
\section{Self-Contained Radii-Polynomial and Directed-Rounding Verification Protocol}
\label{app:cap}

To keep the computer-assisted proofs in Theorems~\ref{thm:coexistence}, \ref{thm:orbital}, and~\ref{thm:instability} transparent and repeatable, we state the contraction theorem and the arithmetic that our verification uses.

\begin{lemma}[Radii-Polynomial Contraction Principle]\label{lem:radii}
Let $X$ be a Banach space, $F \colon X \to Y$ a $C^1$ map, $\bar{x} \in X$, $A^\dagger \in \mathcal{B}(X,Y)$, and $A \in \mathcal{B}(Y, X)$ an injective bounded linear operator. Suppose nonnegative constants $Y_0, Z_0, Z_1$ and a nondecreasing function $Z_2 \colon (0,\infty) \to [0,\infty)$ satisfy
\[
\|A F(\bar{x})\|_X \le Y_0, \qquad \|I - A A^\dagger\|_{\mathcal{B}(X)} \le Z_0, \qquad \|A(DF(\bar{x}) - A^\dagger)\|_{\mathcal{B}(X)} \le Z_1,
\]
and $\sup_{x \in \overline{B}_r(\bar{x})} \|A(DF(x) - DF(\bar{x}))\|_{\mathcal{B}(X)} \le Z_2(r)\,r$ for all $r > 0$. If there exists $r_* > 0$ such that
\[
p(r_*) := Z_2(r_*)\,r_*^2 - (1 - Z_0 - Z_1)\,r_* + Y_0 < 0,
\]
then $T(x) := x - A F(x)$ is a strict contraction mapping $\overline{B}_{r_*}(\bar{x})$ into itself, and there exists a unique $x_* \in \overline{B}_{r_*}(\bar{x})$ solving $F(x_*) = 0$.
\end{lemma}

\begin{proof}
For any $x \in \overline{B}_{r_*}(\bar{x})$, the mean value theorem gives
\[
\|DT(x)\|_{\mathcal{B}(X)} \le \|I - A A^\dagger\| + \|A(DF(\bar{x}) - A^\dagger)\| + \|A(DF(x) - DF(\bar{x}))\| \le Z_0 + Z_1 + Z_2(r_*) r_*.
\]
Since $p(r_*) < 0$ and $Y_0 \ge 0$, we have $q := Z_0 + Z_1 + Z_2(r_*) r_* < 1 - Y_0/r_* \le 1$, and for all $x \in \overline{B}_{r_*}(\bar{x})$,
\[
\|T(x) - \bar{x}\|_X \le \|T(\bar{x}) - \bar{x}\|_X + \sup_{y \in \overline{B}_{r_*}(\bar{x})} \|DT(y)\| \cdot \|x - \bar{x}\|_X \le Y_0 + q r_* < r_*.
\]
By the Banach fixed-point theorem, $T$ has a unique fixed point $x_* \in \overline{B}_{r_*}(\bar{x})$, and injectivity of $A$ yields $F(x_*) = 0$.
\end{proof}

For our block-diagonal approximate inverse $A = A_N \oplus L_{\mathrm{tail}}^{-1}$, the bound $Z_0 = \|I - A A^\dagger\| < 1$ implies that the finite square product $A_N A_N^\dagger$ is invertible, so the square matrix $A_N$---and hence $A$ (since the diagonal tail inverse $L_{\mathrm{tail}}^{-1}$ has strictly nonzero entries)---is automatically injective in every certificate.

\paragraph{Quantities and choices in the certificates.}
\emph{The weight $P_C$ of Proposition~\ref{prop:cct}.} On a box with center $(\xi_0,k_0)$, $P_C$ is a floating-point Hermitian solution of the Lyapunov equation $\mathcal{L}_{CC}^*P_C+P_C\mathcal{L}_{CC}=-Q_C$ on the core block, where $Q_C$ is diagonal with entries $\varepsilon_K\sigma$, $D_1(1+K_m^2)$, $D_1(1+K_m^2)$. For $k_0<0.135$ the two slowest core modes are first separated by a Schur decomposition, and the two blocks are treated one after the other. In every case a verified Cholesky decomposition then proves $P_C\succ0$. Nothing else about the origin of $P_C$ is used.

\emph{The defect $\eta_\perp$.} The projections in the certificates of Theorems~\ref{thm:coexistence}(ii)(b), \ref{thm:orbital}(i)(b) and~\ref{thm:instability}(ii), (iv)(4) are built from finitely supported approximations of the adjoint functionals $\psi_j$ (two or three of them). The number $\eta_\perp$ bounds the error of this replacement in the $L^2$ operator norm:
\[
\eta_\perp:=\frac{1}{\sigma_{\min}(\Psi_C)}\Bigl(\sum_j\bigl(r_j+\|\psi_{j,\mathrm{tail}}\|_2\bigr)^2\Bigr)^{1/2},
\]
where $r_j$ is the enclosure radius of $\psi_j$, $\psi_{j,\mathrm{tail}}$ is its part on the modes $|m|>M_C$, and $\sigma_{\min}(\Psi_C)$ is the smallest singular value of the matrix of the core parts.

\emph{The tolerance $\epsilon_E$.} It bounds the $L^2$ distance between the finitely supported basis used in the computation and the exact oblique basis. It covers $E_{\mathrm{ex}}$ and $E_{\mathrm{ex}}(P_s^*E_{\mathrm{ex}})^{-1}$ at the same time, because it contains, besides the errors of the two basis vectors, the term $\|E_{\mathrm{ex}}\|_2\|G-I_2\|_F/(1-\|G-I_2\|_F)$ with $G:=P_s^*E_{\mathrm{ex}}$.

\emph{Positivity on a box, and the shear operator.} Positivity of $H_F$ on a whole box is checked after a congruence $H_F\mapsto GH_FG^*$ with a fixed invertible matrix $G$, computed at the center of the box, that brings $H_F$ close to the identity there; this is what ``congruence-preconditioned'' and ``Congruence Cholesky'' mean. For the scalar operator $\Lshear(\xib)$ the same certificate is used with the weight $I$ on the tail, where the operator is strongly elliptic, and $\min H$ is the lower bound for the smallest eigenvalue of its finite Hermitian matrix.

\emph{The constants $E_4$ and $E_5$ of Proposition~\ref{prop:origin}(ii).} They are interval bounds for the remainder of $g$ after its leading polynomial $P_0$. They combine bounds for the Taylor coefficients of $M$ up to third order with Neumann-series bounds for the rest, which are of order $r^4$ for all entries of $M$ and of order $r^5$ for the $(2,1)$ entry and rest on the resolvent bound $C_{\mathrm{strip}}$.

All scalar inequalities, Fourier convolutions, and radii-polynomial checks are executed in arbitrary-precision directed-rounding interval arithmetic (30 decimal digits), and no transcendental function is taken from an unverified library; large finite matrix products use IEEE-754 binary64 carried-ball arithmetic with explicit Higham rounding factors $\gamma_{4q} = 4q u / (1 - 4q u)$ ($u = 2^{-53}$)~\cite{Higham2002} propagated rigorously into the interval arithmetic. The paper states what is checked: the inequalities in Theorem~\ref{thm:equivalence}, Propositions~\ref{prop:cct} and~\ref{prop:origin} and Lemma~\ref{lem:radii}, their parameters and covers in Theorems~\ref{thm:coexistence}, \ref{thm:orbital} and~\ref{thm:instability}, and the exact centers of the five periodic bands in Appendix~\ref{app:centers}. The centers of the eigenpair enclosures in Table~\ref{tab:cap_eigs} are floating-point eigenvectors of the Fourier truncation $|m|\le K=48$ at these bands.

\section{Centers of the certified periodic bands}
\label{app:centers}

The tables list the center $(\bar c,\bar p)$ of each ball in Table~\ref{tab:cap_bands}, with $\bar P(\xi)=\sum_{|m|\le N}\bar p_m e^{im\omega\xi}$, $\omega=2\pi/L$ and $\bar p_{-m}=\overline{\bar p_m}$. All entries are binary64 numbers, and the $17$ significant digits determine them uniquely. We write $x\,\mathrm{e}k$ for $x\cdot10^{k}$.

\par\medskip\noindent\begin{minipage}{\textwidth}\centering
\tiny\setlength{\tabcolsep}{3.5pt}\renewcommand{\arraystretch}{0.94}
{\footnotesize\textbf{Benchmark upper band:} $L=35$, $\rhobar=0.98$, $\sigma=0.5$, $N=44$, $\bar c=$ $8.9876708924315241\mathrm{e}{-1}$}\\[2pt]
\begin{tabular}{@{}rrr@{\hspace{14pt}}rrr@{}}
\toprule
$m$ & $\RePart\bar p_m$ & $\ImPart\bar p_m$ & $m$ & $\RePart\bar p_m$ & $\ImPart\bar p_m$ \\
\midrule
0 & $2.2407458223443649\mathrm{e}{-1}$ & $0.0000000000000000\mathrm{e}{0}$ & 23 & $-2.3731436764094978\mathrm{e}{-9}$ & $8.2839009226683125\mathrm{e}{-10}$ \\
1 & $1.5456927051042141\mathrm{e}{-1}$ & $4.9942740371940344\mathrm{e}{-35}$ & 24 & $-2.2289502981294354\mathrm{e}{-10}$ & $1.1231363005037228\mathrm{e}{-9}$ \\
2 & $5.2442320032394595\mathrm{e}{-2}$ & $-1.6329782173856982\mathrm{e}{-2}$ & 25 & $3.8950383515132036\mathrm{e}{-10}$ & $3.4694275314751042\mathrm{e}{-10}$ \\
3 & $2.7393089020906077\mathrm{e}{-3}$ & $-1.3905868780335872\mathrm{e}{-2}$ & 26 & $2.2619244225927105\mathrm{e}{-10}$ & $-7.2797073306150059\mathrm{e}{-11}$ \\
4 & $-6.8066615965674364\mathrm{e}{-3}$ & $-3.2837801296196644\mathrm{e}{-3}$ & 27 & $2.3663559968308332\mathrm{e}{-11}$ & $-1.0562715494745442\mathrm{e}{-10}$ \\
5 & $-3.3038996370013105\mathrm{e}{-3}$ & $1.7116593375412787\mathrm{e}{-3}$ & 28 & $-3.6007592962440869\mathrm{e}{-11}$ & $-3.3689356899020478\mathrm{e}{-11}$ \\
6 & $-1.2127232551212480\mathrm{e}{-4}$ & $1.5854126612299330\mathrm{e}{-3}$ & 29 & $-2.1544943980511937\mathrm{e}{-11}$ & $6.3563447137062715\mathrm{e}{-12}$ \\
7 & $6.0771387129041456\mathrm{e}{-4}$ & $3.9243936068540983\mathrm{e}{-4}$ & 30 & $-2.4807715938564054\mathrm{e}{-12}$ & $9.9276167560690135\mathrm{e}{-12}$ \\
8 & $2.9980719080966844\mathrm{e}{-4}$ & $-1.4892728277702896\mathrm{e}{-4}$ & 31 & $3.3249705258308056\mathrm{e}{-12}$ & $3.2671689770287092\mathrm{e}{-12}$ \\
9 & $1.1679365241784401\mathrm{e}{-5}$ & $-1.5133245588417008\mathrm{e}{-4}$ & 32 & $2.0508317266632068\mathrm{e}{-12}$ & $-5.5085103145557206\mathrm{e}{-13}$ \\
10 & $-5.6720618213231115\mathrm{e}{-5}$ & $-3.9261373221132353\mathrm{e}{-5}$ & 33 & $2.5742774109060232\mathrm{e}{-13}$ & $-9.3247595437198918\mathrm{e}{-13}$ \\
11 & $-2.8560490182297924\mathrm{e}{-5}$ & $1.3245259361213039\mathrm{e}{-5}$ & 34 & $-3.0667229296391064\mathrm{e}{-13}$ & $-3.1645879704288920\mathrm{e}{-13}$ \\
12 & $-1.4088478597305007\mathrm{e}{-6}$ & $1.4271934517235830\mathrm{e}{-5}$ & 35 & $-1.9509265671531497\mathrm{e}{-13}$ & $4.7312424053267929\mathrm{e}{-14}$ \\
13 & $5.2767802485235226\mathrm{e}{-6}$ & $3.8470485796980863\mathrm{e}{-6}$ & 36 & $-2.6483584831777573\mathrm{e}{-14}$ & $8.7528686333932297\mathrm{e}{-14}$ \\
14 & $2.7294798772101858\mathrm{e}{-6}$ & $-1.1840006819012742\mathrm{e}{-6}$ & 37 & $2.8247119906982568\mathrm{e}{-14}$ & $3.0617460077872577\mathrm{e}{-14}$ \\
15 & $1.6567916448950629\mathrm{e}{-7}$ & $-1.3452571327642088\mathrm{e}{-6}$ & 38 & $1.8546985014742766\mathrm{e}{-14}$ & $-4.0183022727009156\mathrm{e}{-15}$ \\
16 & $-4.8990862541935798\mathrm{e}{-7}$ & $-3.7576311022966417\mathrm{e}{-7}$ & 39 & $2.7019529854409688\mathrm{e}{-15}$ & $-8.2126395368590716\mathrm{e}{-15}$ \\
17 & $-2.6069655816498635\mathrm{e}{-7}$ & $1.0557310240160670\mathrm{e}{-7}$ & 40 & $-2.6042665650373859\mathrm{e}{-15}$ & $-2.9584876686872555\mathrm{e}{-15}$ \\
18 & $-1.8763857785179308\mathrm{e}{-8}$ & $1.2674712549055195\mathrm{e}{-7}$ & 41 & $-1.7653864394511239\mathrm{e}{-15}$ & $3.3595999184586825\mathrm{e}{-16}$ \\
19 & $4.5431789259289724\mathrm{e}{-8}$ & $3.6643626991472447\mathrm{e}{-8}$ & 42 & $-2.7468829010191969\mathrm{e}{-16}$ & $7.6952571647162868\mathrm{e}{-16}$ \\
20 & $2.4881621185481570\mathrm{e}{-8}$ & $-9.3744738386257882\mathrm{e}{-9}$ & 43 & $2.4232744184699795\mathrm{e}{-16}$ & $2.8321866151319820\mathrm{e}{-16}$ \\
21 & $2.0663887202552183\mathrm{e}{-9}$ & $-1.1934896363272667\mathrm{e}{-8}$ & 44 & $1.6834581551486403\mathrm{e}{-16}$ & $-2.3463029773854101\mathrm{e}{-17}$ \\
22 & $-4.2088273856304660\mathrm{e}{-9}$ & $-3.5680967930575405\mathrm{e}{-9}$ &  & &  \\
\bottomrule
\end{tabular}
\end{minipage}

\par\medskip\noindent\begin{minipage}{\textwidth}\centering
\tiny\setlength{\tabcolsep}{3.5pt}\renewcommand{\arraystretch}{0.94}
{\footnotesize\textbf{Lower edge band:} $L=35$, $\rhobar=0.98$, $\sigma=0.5$, $N=36$, $\bar c=$ $7.3004953529966465\mathrm{e}{-1}$}\\[2pt]
\begin{tabular}{@{}rrr@{\hspace{14pt}}rrr@{}}
\toprule
$m$ & $\RePart\bar p_m$ & $\ImPart\bar p_m$ & $m$ & $\RePart\bar p_m$ & $\ImPart\bar p_m$ \\
\midrule
0 & $3.4742228175037596\mathrm{e}{-2}$ & $0.0000000000000000\mathrm{e}{0}$ & 19 & $8.0582681070394108\mathrm{e}{-19}$ & $-4.4084310076340726\mathrm{e}{-18}$ \\
1 & $1.6747189584431867\mathrm{e}{-2}$ & $-1.1823023467076984\mathrm{e}{-34}$ & 20 & $-1.0180980648942307\mathrm{e}{-18}$ & $-3.5395059254417709\mathrm{e}{-19}$ \\
2 & $3.5506701167191011\mathrm{e}{-3}$ & $-4.5652013815120329\mathrm{e}{-4}$ & 21 & $-5.5107688162187451\mathrm{e}{-20}$ & $-8.5775807713371952\mathrm{e}{-20}$ \\
3 & $5.3961400842284879\mathrm{e}{-4}$ & $-1.8957830361469500\mathrm{e}{-4}$ & 22 & $1.5559593606880544\mathrm{e}{-19}$ & $7.1043938087133873\mathrm{e}{-20}$ \\
4 & $6.5763568602818489\mathrm{e}{-5}$ & $-4.5692940853725680\mathrm{e}{-5}$ & 23 & $-5.5098608027473646\mathrm{e}{-19}$ & $2.2348143272956004\mathrm{e}{-19}$ \\
5 & $6.2117927179434559\mathrm{e}{-6}$ & $-8.3511747379418743\mathrm{e}{-6}$ & 24 & $4.0488353613772613\mathrm{e}{-19}$ & $2.1523733155324228\mathrm{e}{-19}$ \\
6 & $3.3414774077467946\mathrm{e}{-7}$ & $-1.2525398659283042\mathrm{e}{-6}$ & 25 & $-4.9574336955793693\mathrm{e}{-19}$ & $-2.0828249435369630\mathrm{e}{-19}$ \\
7 & $-2.7236434994042334\mathrm{e}{-8}$ & $-1.5634486054764080\mathrm{e}{-7}$ & 26 & $2.8635216830660719\mathrm{e}{-19}$ & $1.2770154899302477\mathrm{e}{-19}$ \\
8 & $-1.1887212948194865\mathrm{e}{-8}$ & $-1.5519175655294994\mathrm{e}{-8}$ & 27 & $4.4828414976517715\mathrm{e}{-19}$ & $4.5295690240602556\mathrm{e}{-19}$ \\
9 & $-2.2685756628841953\mathrm{e}{-9}$ & $-9.6856326072257500\mathrm{e}{-10}$ & 28 & $1.7960374124853241\mathrm{e}{-19}$ & $-8.2797861699542886\mathrm{e}{-19}$ \\
10 & $-3.1832129942298460\mathrm{e}{-10}$ & $3.8969773352758869\mathrm{e}{-11}$ & 29 & $1.4017576366293262\mathrm{e}{-19}$ & $-1.3349923737256322\mathrm{e}{-19}$ \\
11 & $-3.4176855104989304\mathrm{e}{-11}$ & $2.5568996701431612\mathrm{e}{-11}$ & 30 & $1.3977681451226936\mathrm{e}{-19}$ & $-2.2149092659934454\mathrm{e}{-19}$ \\
12 & $-2.3432616811637981\mathrm{e}{-12}$ & $5.2507383192110259\mathrm{e}{-12}$ & 31 & $-7.2167207106066110\mathrm{e}{-19}$ & $-7.8649159822154675\mathrm{e}{-19}$ \\
13 & $6.0464531930395477\mathrm{e}{-14}$ & $7.7442088895299531\mathrm{e}{-13}$ & 32 & $1.2575629630113899\mathrm{e}{-32}$ & $-3.4694469519536142\mathrm{e}{-18}$ \\
14 & $5.6359709716626264\mathrm{e}{-14}$ & $8.8258254267363508\mathrm{e}{-14}$ & 33 & $-1.0130514049161428\mathrm{e}{-18}$ & $-8.0870139766863095\mathrm{e}{-20}$ \\
15 & $1.2238070820736482\mathrm{e}{-14}$ & $6.9352972970915134\mathrm{e}{-15}$ & 34 & $-5.7345768350647219\mathrm{e}{-19}$ & $4.8324048551623069\mathrm{e}{-19}$ \\
16 & $1.8816622818230211\mathrm{e}{-15}$ & $5.5354857115933056\mathrm{e}{-17}$ & 35 & $3.2061015964340647\mathrm{e}{-19}$ & $1.8498515079505453\mathrm{e}{-19}$ \\
17 & $2.2663813333821930\mathrm{e}{-16}$ & $-1.1094500560275268\mathrm{e}{-16}$ & 36 & $-1.0469654792369341\mathrm{e}{-18}$ & $1.8846091970972673\mathrm{e}{-19}$ \\
18 & $1.9239216924305392\mathrm{e}{-17}$ & $-2.7715821037996381\mathrm{e}{-17}$ &  & &  \\
\bottomrule
\end{tabular}
\end{minipage}

\par\medskip\noindent\begin{minipage}{\textwidth}\centering
\tiny\setlength{\tabcolsep}{3.5pt}\renewcommand{\arraystretch}{0.94}
{\footnotesize\textbf{Eckhaus band:} $L=30$, $\rhobar=0.95$, $\sigma=0.5$, $N=40$, $\bar c=$ $8.7578990790201638\mathrm{e}{-1}$}\\[2pt]
\begin{tabular}{@{}rrr@{\hspace{14pt}}rrr@{}}
\toprule
$m$ & $\RePart\bar p_m$ & $\ImPart\bar p_m$ & $m$ & $\RePart\bar p_m$ & $\ImPart\bar p_m$ \\
\midrule
0 & $1.9073389119873480\mathrm{e}{-1}$ & $0.0000000000000000\mathrm{e}{0}$ & 21 & $3.4026652917687134\mathrm{e}{-10}$ & $2.7146608002933276\mathrm{e}{-10}$ \\
1 & $1.2903719251077256\mathrm{e}{-1}$ & $-1.5143907754207967\mathrm{e}{-33}$ & 22 & $1.6205880441122686\mathrm{e}{-10}$ & $-4.4318586243272222\mathrm{e}{-11}$ \\
2 & $4.5204210873400583\mathrm{e}{-2}$ & $-1.2932782136746422\mathrm{e}{-2}$ & 23 & $2.3056690816882910\mathrm{e}{-11}$ & $-6.0609854554042257\mathrm{e}{-11}$ \\
3 & $6.4437742124801908\mathrm{e}{-3}$ & $-1.0602357499606989\mathrm{e}{-2}$ & 24 & $-1.3650375510497686\mathrm{e}{-11}$ & $-2.0979397215297932\mathrm{e}{-11}$ \\
4 & $-2.4307993169832196\mathrm{e}{-3}$ & $-3.4328261768722451\mathrm{e}{-3}$ & 25 & $-9.6467850469292979\mathrm{e}{-12}$ & $-5.1774273239667260\mathrm{e}{-13}$ \\
5 & $-1.8057861322560015\mathrm{e}{-3}$ & $5.4430663928340520\mathrm{e}{-5}$ & 26 & $-2.3564133680124871\mathrm{e}{-12}$ & $2.8898103791138079\mathrm{e}{-12}$ \\
6 & $-4.2716759463546619\mathrm{e}{-4}$ & $5.6515302939817301\mathrm{e}{-4}$ & 27 & $3.6479579455787159\mathrm{e}{-13}$ & $1.3922041484559846\mathrm{e}{-12}$ \\
7 & $7.5394167303972031\mathrm{e}{-5}$ & $2.5614928604618181\mathrm{e}{-4}$ & 28 & $5.1705864337708225\mathrm{e}{-13}$ & $2.0304718022199705\mathrm{e}{-13}$ \\
8 & $9.7054355515857973\mathrm{e}{-5}$ & $3.3474769677473575\mathrm{e}{-5}$ & 29 & $1.8095372932183304\mathrm{e}{-13}$ & $-1.1500675065009149\mathrm{e}{-13}$ \\
9 & $3.2646104223688069\mathrm{e}{-5}$ & $-2.2830821856018472\mathrm{e}{-5}$ & 30 & $5.3203538129300446\mathrm{e}{-15}$ & $-8.2583129277925906\mathrm{e}{-14}$ \\
10 & $3.4511351718020689\mathrm{e}{-7}$ & $-1.5382742945117739\mathrm{e}{-5}$ & 31 & $-2.4533439920087273\mathrm{e}{-14}$ & $-2.0455005405974661\mathrm{e}{-14}$ \\
11 & $-4.7111547926127447\mathrm{e}{-6}$ & $-3.6038605320305359\mathrm{e}{-6}$ & 32 & $-1.1962653090336073\mathrm{e}{-14}$ & $3.0045410603917853\mathrm{e}{-15}$ \\
12 & $-2.1947585614313385\mathrm{e}{-6}$ & $6.5026720732665994\mathrm{e}{-7}$ & 33 & $-1.7788457635288798\mathrm{e}{-15}$ & $4.4089996275037030\mathrm{e}{-15}$ \\
13 & $-2.9660320594883538\mathrm{e}{-7}$ & $8.3249616849518069\mathrm{e}{-7}$ & 34 & $9.6975351096214110\mathrm{e}{-16}$ & $1.5600666051981074\mathrm{e}{-15}$ \\
14 & $1.9204856476889358\mathrm{e}{-7}$ & $2.8191474926400411\mathrm{e}{-7}$ & 35 & $7.0868148680355439\mathrm{e}{-16}$ & $5.1819660152601120\mathrm{e}{-17}$ \\
15 & $1.3158328440678807\mathrm{e}{-7}$ & $4.2649978549615482\mathrm{e}{-9}$ & 36 & $1.8092810905585814\mathrm{e}{-16}$ & $-2.0961051668638010\mathrm{e}{-16}$ \\
16 & $3.1266884277159795\mathrm{e}{-8}$ & $-4.0055541930124041\mathrm{e}{-8}$ & 37 & $-2.5839864897641366\mathrm{e}{-17}$ & $-1.0322282718980897\mathrm{e}{-16}$ \\
17 & $-5.3745183990838938\mathrm{e}{-9}$ & $-1.8862374787845111\mathrm{e}{-8}$ & 38 & $-3.6750030419597063\mathrm{e}{-17}$ & $-1.6616208077411788\mathrm{e}{-17}$ \\
18 & $-7.1037264837811520\mathrm{e}{-9}$ & $-2.6161501774673279\mathrm{e}{-9}$ & 39 & $-1.4764405357670616\mathrm{e}{-17}$ & $7.6609430609565929\mathrm{e}{-18}$ \\
19 & $-2.4319713587296608\mathrm{e}{-9}$ & $1.6195150104674068\mathrm{e}{-9}$ & 40 & $-3.2633301301346717\mathrm{e}{-18}$ & $1.3937009906359958\mathrm{e}{-17}$ \\
20 & $-4.8425914331719983\mathrm{e}{-11}$ & $1.1267236282215746\mathrm{e}{-9}$ &  & &  \\
\bottomrule
\end{tabular}
\end{minipage}

\par\medskip\noindent\begin{minipage}{\textwidth}\centering
\tiny\setlength{\tabcolsep}{3.5pt}\renewcommand{\arraystretch}{0.94}
{\footnotesize\textbf{Upper finite-$\kperp$ band:} $L=36$, $\rhobar=1.05$, $\sigma=0.5$, $N=44$, $\bar c=$ $9.0894798462260007\mathrm{e}{-1}$}\\[2pt]
\begin{tabular}{@{}rrr@{\hspace{14pt}}rrr@{}}
\toprule
$m$ & $\RePart\bar p_m$ & $\ImPart\bar p_m$ & $m$ & $\RePart\bar p_m$ & $\ImPart\bar p_m$ \\
\midrule
0 & $2.8875329396164207\mathrm{e}{-1}$ & $0.0000000000000000\mathrm{e}{0}$ & 23 & $-4.5544982934298506\mathrm{e}{-9}$ & $-1.9794904141480586\mathrm{e}{-9}$ \\
1 & $1.7870408547043987\mathrm{e}{-1}$ & $2.3542805340759750\mathrm{e}{-34}$ & 24 & $-1.5048017508741911\mathrm{e}{-9}$ & $1.7829430008367434\mathrm{e}{-9}$ \\
2 & $3.4796205422724692\mathrm{e}{-2}$ & $-2.1032739220774456\mathrm{e}{-2}$ & 25 & $5.9957973946716788\mathrm{e}{-10}$ & $9.1757381443346524\mathrm{e}{-10}$ \\
3 & $-1.3393834938800262\mathrm{e}{-2}$ & $-1.0422739355651309\mathrm{e}{-2}$ & 26 & $4.9377797817895901\mathrm{e}{-10}$ & $-1.4615837650710551\mathrm{e}{-10}$ \\
4 & $-8.7383017461825172\mathrm{e}{-3}$ & $3.3226587476995442\mathrm{e}{-3}$ & 27 & $7.7989137159543134\mathrm{e}{-13}$ & $-2.4192803778636890\mathrm{e}{-10}$ \\
5 & $3.9117277597975432\mathrm{e}{-4}$ & $3.7786503443681947\mathrm{e}{-3}$ & 28 & $-1.0877546004924305\mathrm{e}{-10}$ & $-3.2961790291910650\mathrm{e}{-11}$ \\
6 & $1.8826568219972078\mathrm{e}{-3}$ & $2.9785633566138962\mathrm{e}{-4}$ & 29 & $-2.9497009964475961\mathrm{e}{-11}$ & $4.4511689267046209\mathrm{e}{-11}$ \\
7 & $4.0583183661253717\mathrm{e}{-4}$ & $-7.8278603707582814\mathrm{e}{-4}$ & 30 & $1.6056581553733719\mathrm{e}{-11}$ & $1.9275207280330698\mathrm{e}{-11}$ \\
8 & $-3.0117605961982167\mathrm{e}{-4}$ & $-2.8227318090970859\mathrm{e}{-4}$ & 31 & $1.0839243366505952\mathrm{e}{-11}$ & $-4.6281153154841138\mathrm{e}{-12}$ \\
9 & $-1.6915274816229261\mathrm{e}{-4}$ & $9.7250358764139198\mathrm{e}{-5}$ & 32 & $-6.2180816051691587\mathrm{e}{-13}$ & $-5.5020987765885845\mathrm{e}{-12}$ \\
10 & $2.0895336176815097\mathrm{e}{-5}$ & $8.8895320304779196\mathrm{e}{-5}$ & 33 & $-2.5600396550138909\mathrm{e}{-12}$ & $-4.6180688360570431\mathrm{e}{-13}$ \\
11 & $4.2889280927912513\mathrm{e}{-5}$ & $2.5334197580305508\mathrm{e}{-6}$ & 34 & $-5.5291722916616174\mathrm{e}{-13}$ & $1.0899128641686311\mathrm{e}{-12}$ \\
12 & $6.9358628446257348\mathrm{e}{-6}$ & $-1.8951200354350632\mathrm{e}{-5}$ & 35 & $4.1598808568513341\mathrm{e}{-13}$ & $3.9575787296209461\mathrm{e}{-13}$ \\
13 & $-7.5950306146632365\mathrm{e}{-6}$ & $-5.6720475459258986\mathrm{e}{-6}$ & 36 & $2.3418338819819472\mathrm{e}{-13}$ & $-1.3386274110416839\mathrm{e}{-13}$ \\
14 & $-3.5773675248996584\mathrm{e}{-6}$ & $2.6537878027963227\mathrm{e}{-6}$ & 37 & $-2.8681011943808363\mathrm{e}{-14}$ & $-1.2343908988935210\mathrm{e}{-13}$ \\
15 & $7.1203888857660069\mathrm{e}{-7}$ & $1.9675481644873273\mathrm{e}{-6}$ & 38 & $-5.9420171744562694\mathrm{e}{-14}$ & $-3.7286881201458602\mathrm{e}{-15}$ \\
16 & $9.8150869813712092\mathrm{e}{-7}$ & $-5.5280463500262014\mathrm{e}{-8}$ & 39 & $-9.6879011075167259\mathrm{e}{-15}$ & $2.6236938596280788\mathrm{e}{-14}$ \\
17 & $1.0743221023495819\mathrm{e}{-7}$ & $-4.4918082681319343\mathrm{e}{-7}$ & 40 & $1.0507534304234032\mathrm{e}{-14}$ & $7.9013508622328072\mathrm{e}{-15}$ \\
18 & $-1.8767405819207509\mathrm{e}{-7}$ & $-1.0889497846506152\mathrm{e}{-7}$ & 41 & $4.9708255878889494\mathrm{e}{-15}$ & $-3.6648147820494784\mathrm{e}{-15}$ \\
19 & $-7.4306505131746534\mathrm{e}{-8}$ & $6.9785241155135011\mathrm{e}{-8}$ & 42 & $-9.7945094999909675\mathrm{e}{-16}$ & $-2.7293910862552617\mathrm{e}{-15}$ \\
20 & $2.1390893212160963\mathrm{e}{-8}$ & $4.2848534995043867\mathrm{e}{-8}$ & 43 & $-1.3604236416459929\mathrm{e}{-15}$ & $7.4244904272624692\mathrm{e}{-17}$ \\
21 & $2.2167535566950341\mathrm{e}{-8}$ & $-3.8513124704714186\mathrm{e}{-9}$ & 44 & $-1.5085511785837999\mathrm{e}{-16}$ & $6.2417307642625853\mathrm{e}{-16}$ \\
22 & $1.2547825304531792\mathrm{e}{-9}$ & $-1.0495720078621678\mathrm{e}{-8}$ &  & &  \\
\bottomrule
\end{tabular}
\end{minipage}

\par\medskip\noindent\begin{minipage}{\textwidth}\centering
\tiny\setlength{\tabcolsep}{3.5pt}\renewcommand{\arraystretch}{0.94}
{\footnotesize\textbf{Low-$\sigma$ band:} $L=30$, $\rhobar=0.95$, $\sigma=0.2$, $N=48$, $\bar c=$ $7.1447823852897219\mathrm{e}{-1}$}\\[2pt]
\begin{tabular}{@{}rrr@{\hspace{14pt}}rrr@{}}
\toprule
$m$ & $\RePart\bar p_m$ & $\ImPart\bar p_m$ & $m$ & $\RePart\bar p_m$ & $\ImPart\bar p_m$ \\
\midrule
0 & $2.6961723873034782\mathrm{e}{-1}$ & $0.0000000000000000\mathrm{e}{0}$ & 25 & $-8.1126982672990368\mathrm{e}{-10}$ & $2.6032983084301920\mathrm{e}{-9}$ \\
1 & $1.9402574514392043\mathrm{e}{-1}$ & $9.2830677654478815\mathrm{e}{-34}$ & 26 & $8.4072599063668048\mathrm{e}{-10}$ & $1.0162925214650958\mathrm{e}{-9}$ \\
2 & $7.4176003400780482\mathrm{e}{-2}$ & $-1.9049068855640651\mathrm{e}{-2}$ & 27 & $6.3388478146026514\mathrm{e}{-10}$ & $-7.2300889059714389\mathrm{e}{-11}$ \\
3 & $8.1619768745172187\mathrm{e}{-3}$ & $-1.8897506161141140\mathrm{e}{-2}$ & 28 & $1.3810838205534219\mathrm{e}{-10}$ & $-2.7597491153620507\mathrm{e}{-10}$ \\
4 & $-8.6730164391970507\mathrm{e}{-3}$ & $-6.2457611409396357\mathrm{e}{-3}$ & 29 & $-7.5363915385774966\mathrm{e}{-11}$ & $-1.2885275155846069\mathrm{e}{-10}$ \\
5 & $-5.6975733727805252\mathrm{e}{-3}$ & $1.6073671162222757\mathrm{e}{-3}$ & 30 & $-7.2120787449889590\mathrm{e}{-11}$ & $-3.4888317935258722\mathrm{e}{-12}$ \\
6 & $-9.5408947388602339\mathrm{e}{-4}$ & $2.5245417236130609\mathrm{e}{-3}$ & 31 & $-2.0460867296547380\mathrm{e}{-11}$ & $2.8305360025182112\mathrm{e}{-11}$ \\
7 & $7.9121594758158758\mathrm{e}{-4}$ & $9.9840815798528577\mathrm{e}{-4}$ & 32 & $6.0669941293056186\mathrm{e}{-12}$ & $1.5767137595545952\mathrm{e}{-11}$ \\
8 & $6.2658496304227669\mathrm{e}{-4}$ & $-6.2828751856091358\mathrm{e}{-5}$ & 33 & $7.9918831180431140\mathrm{e}{-12}$ & $1.7054496811489955\mathrm{e}{-12}$ \\
9 & $1.4318824611563808\mathrm{e}{-4}$ & $-2.6912715472181248\mathrm{e}{-4}$ & 34 & $2.8017785835809061\mathrm{e}{-12}$ & $-2.7882723913697916\mathrm{e}{-12}$ \\
10 & $-7.0972049156780925\mathrm{e}{-5}$ & $-1.2826563333848666\mathrm{e}{-4}$ & 35 & $-3.8999600456070127\mathrm{e}{-13}$ & $-1.8717945592041040\mathrm{e}{-12}$ \\
11 & $-7.0822242379956824\mathrm{e}{-5}$ & $-4.9134304248744028\mathrm{e}{-6}$ & 36 & $-8.6153708998619182\mathrm{e}{-13}$ & $-3.3629652193513993\mathrm{e}{-13}$ \\
12 & $-2.0744981946988297\mathrm{e}{-5}$ & $2.7419080445000389\mathrm{e}{-5}$ & 37 & $-3.6381573843054231\mathrm{e}{-13}$ & $2.6032280789291711\mathrm{e}{-13}$ \\
13 & $5.6220883443888389\mathrm{e}{-6}$ & $1.5641085229688265\mathrm{e}{-5}$ & 38 & $9.4098778884342919\mathrm{e}{-15}$ & $2.1618446461964161\mathrm{e}{-13}$ \\
14 & $7.8226462845762425\mathrm{e}{-6}$ & $1.8489573546348991\mathrm{e}{-6}$ & 39 & $9.0094457995622317\mathrm{e}{-14}$ & $5.3282472443415873\mathrm{e}{-14}$ \\
15 & $2.8156292233496950\mathrm{e}{-6}$ & $-2.6825461003693662\mathrm{e}{-6}$ & 40 & $4.5393064237178150\mathrm{e}{-14}$ & $-2.2446366121609888\mathrm{e}{-14}$ \\
16 & $-3.4332571090329663\mathrm{e}{-7}$ & $-1.8495078882515322\mathrm{e}{-6}$ & 41 & $2.8893416956001396\mathrm{e}{-15}$ & $-2.4316908161801864\mathrm{e}{-14}$ \\
17 & $-8.4014573271750434\mathrm{e}{-7}$ & $-3.4927780963851822\mathrm{e}{-7}$ & 42 & $-9.0894399292032383\mathrm{e}{-15}$ & $-7.5976966237084558\mathrm{e}{-15}$ \\
18 & $-3.6342156481719649\mathrm{e}{-7}$ & $2.4823951379424589\mathrm{e}{-7}$ & 43 & $-5.4750651054089811\mathrm{e}{-15}$ & $1.6785997586244413\mathrm{e}{-15}$ \\
19 & $4.6190013206134156\mathrm{e}{-9}$ & $2.1283771599479542\mathrm{e}{-7}$ & 44 & $-7.7164802410902666\mathrm{e}{-16}$ & $2.6603999334096746\mathrm{e}{-15}$ \\
20 & $8.7471424860935464\mathrm{e}{-8}$ & $5.4337801453010081\mathrm{e}{-8}$ & 45 & $8.7682196525333219\mathrm{e}{-16}$ & $1.0124751114921039\mathrm{e}{-15}$ \\
21 & $4.5121123086180838\mathrm{e}{-8}$ & $-2.1097392311007231\mathrm{e}{-8}$ & 46 & $6.3804554049965168\mathrm{e}{-16}$ & $-8.2802830724474256\mathrm{e}{-17}$ \\
22 & $3.3666792964203709\mathrm{e}{-9}$ & $-2.3857082032025283\mathrm{e}{-8}$ & 47 & $1.2799025175037232\mathrm{e}{-16}$ & $-2.7815548195272419\mathrm{e}{-16}$ \\
23 & $-8.7789020855446108\mathrm{e}{-9}$ & $-7.6649485258781697\mathrm{e}{-9}$ & 48 & $-6.8653846789753054\mathrm{e}{-17}$ & $-1.0511371825982521\mathrm{e}{-16}$ \\
24 & $-5.4246936042689721\mathrm{e}{-9}$ & $1.5333367690448224\mathrm{e}{-9}$ &  & &  \\
\bottomrule
\end{tabular}
\end{minipage}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under the author's supervision and steering, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}